\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{cite}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{titling}
\usepackage[title]{appendix}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage{xurl}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{booktabs,caption}
\hypersetup{pdftitle={The Osserman (1990) conjecture is fully resolved},
 pdfauthor={Dave Goel},pdfsubject={Primary 53C25; Secondary 53B20, 53C35, 53C40},
 pdfkeywords={Osserman conjecture, Jacobi operator, algebraic curvature tensor, Clifford structure, Cayley plane, rank-one symmetric space, isoparametric hypersurface}}
\newcommand{\R}{\mathbb R}
\newcommand{\OCT}{\mathbb O}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Span}{\operatorname{span}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Jac}{\mathcal J}
\newcommand{\rank}{\operatorname{rank}}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}

\title{The Osserman (1990) conjecture is fully resolved}
\author{Dave Goel}
\date{\footnotesize
\href{https://doi.org/10.5281/zenodo.23744914}{October 28, 2026, 22:38 UTC}\textsuperscript{1}
\textperiodcentered{}
\href{https://mathpreprints.org/OSXKC.IOHMG}{mathpreprints.org/OSXKC.IOHMG}}

\begin{document}
\maketitle
\thispagestyle{empty}
\begin{abstract}
We prove the last remaining case of the Osserman conjecture, in
dimension sixteen. The conjecture says that a Riemannian manifold whose
Jacobi operators have the same eigenvalues for all unit tangent vectors
at all points is flat or locally rank-one symmetric. Chi and
Nikolayevsky proved it in every other dimension, and in dimension
sixteen unless a Jacobi eigenvalue has multiplicity seven or eight.
Nikolayevsky (2009) reduced this last case to an algebraic conjecture:
an Osserman curvature tensor on $\R^{16}$ with such an eigenvalue comes
from a Clifford structure or from the Cayley projective plane. We prove
Nikolayevsky's conjecture. Hence the Osserman conjecture is true in
every dimension, and so is the conformal Osserman conjecture in every
dimension greater than four.\footnotemark[2]
\end{abstract}
\begin{quotation}\small\noindent

\end{quotation}
\footnotetext[1]{Public chronology (UTC):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item 2026-10-23, 19:32 UTC --- expanded version \cite{Gexp}:
\href{https://doi.org/10.5281/zenodo.23603279}{doi:10.5281/zenodo.23603279} $\cdot$
\href{https://hexagonmath.org/2611.00546}{Hexagon 2611.00546}
\item 2026-10-28, 22:38 UTC --- v4:
\href{https://doi.org/10.5281/zenodo.23744914}{doi:10.5281/zenodo.23744914}
(latest \href{https://doi.org/10.5281/zenodo.23744913}{23744913}) $\cdot$
\href{https://github.com/david44hello/papers_supporting_materials/tree/osserman-1990-conjecture-v4.00/osserman-1990-conjecture}{GitHub v4} $\cdot$
\href{https://hexagonmath.org/2611.00544}{Hexagon 2611.00544} $\cdot$
\href{https://mathpreprints.org/OSXKC.IOHMG}{MathPreprints}
\item \detokenize{2026-12-23, 01:35 UTC} --- v5:
\href{https://doi.org/10.5281/zenodo.25548483}{doi:10.5281/zenodo.\detokenize{25548483}} $\cdot$
\href{https://github.com/david44hello/papers_supporting_materials/tree/osserman-1990-conjecture-v5/osserman-1990-conjecture}{GitHub v5}
\end{itemize}}
\footnotetext[2]{Lean~4 source:
\url{https://github.com/david44hello/papers_supporting_materials/tree/osserman-1990-conjecture-v4.00/osserman-1990-conjecture/lean}
(for version~4, with its numbering).
Theorems~\ref{thm:A}, \ref{thm:D} and~\ref{thm:E} and Corollary~\ref{cor:C} are formalized using eight explicitly
declared cited Lean axioms (one in the polynomial form derived in Section~\ref{sec:external}, which is not formalized; the
Brown--Gray formula is taken as the definition of $R_{\rm Cay}$).
Lemmas~\ref{lem:cl-a}, \ref{lem:cl-h}, \ref{lem:cl-b}, \ref{lem:cl-j} and~\ref{lem:sie-local-splitting}
(12.1, 12.4, 12.5, 12.6 and 24.5 in version~4) are proved using
only Lean's standard axioms (the inputs they take from other sections are not formalized).
Theorems~\ref{thm:conjA} and~\ref{thm:extreme} and Corollary~\ref{cor:osserman16} are not formalized.}

\section{Introduction and statements}

\paragraph{The conjecture.}
Let $R$ be the curvature tensor of a Riemannian manifold $M$. For a
tangent vector $x$, the Jacobi operator $\Jac_x y=R(y,x)x$ is a
symmetric operator on $x^\perp$. The manifold is \emph{pointwise
Osserman} if, at each point, the eigenvalues of $\Jac_x$ are the same
for all unit vectors $x$, and \emph{globally Osserman} if they are also
the same at all points. Flat spaces and the rank-one symmetric spaces
(spheres, the complex and quaternionic projective spaces, the Cayley
projective plane, and their noncompact duals) are globally
Osserman. Osserman asked in 1990 whether these are the only examples,
locally \cite{Oss1990}; this is the Osserman (1990) conjecture.

Chi proved the conjecture in dimensions not divisible by four and in
dimension four \cite{Chi1988}. Nikolayevsky proved it in all the
remaining dimensions, and in its pointwise form for every $n\ne2,4$, with
a single exception: dimension sixteen, when a Jacobi eigenvalue has
multiplicity seven or eight \cite{Nik2004,Nik2005},
\cite[Corollary~1.1]{Nik2006}. He reduced this case, and the
corresponding case of the conformal Osserman conjecture, to an
algebraic statement, the Nikolayevsky (2009) conjecture
\cite[Theorem~1 and p.~679]{Nik2012}. For surveys of Osserman
manifolds see \cite{Gilkey2001,GKV2002}. We prove the Nikolayevsky
(2009) conjecture (Theorem~\ref{thm:conjA}); hence the Osserman
conjecture is true in every dimension, and the conformal Osserman
conjecture in every dimension greater than four
(Corollary~\ref{cor:osserman16} and Remark~\ref{rem:osserman-complete}).
Figure~\ref{fig:patterns} shows the cases that were open, and
Table~\ref{tab:compare} compares our results with earlier ones.

\input{fig_patterns}

\begin{center}
\small
\captionof{table}{Our results and what was known before. Clifford
tensors are defined under Notation below, and tensors of Cayley type
after Theorem~\ref{thm:conjA}.}\label{tab:compare}
\vspace{2pt}
\begin{tabular}{@{}p{0.46\textwidth}@{\hspace{0.03\textwidth}}p{0.51\textwidth}@{}}
\toprule
New result & Best result before this paper\\
\midrule
The Nikolayevsky (2009) conjecture (Theorem~\ref{thm:conjA}); hence
the Osserman conjecture in dimension sixteen, pointwise and conformal
(Corollary~\ref{cor:osserman16}).
& Open. All other cases were proved for the Osserman conjecture
\cite{Chi1988,Nik2004,Nik2005,Nik2006} and, for $n>4$, for its
conformal form \cite{Nik2010,Nik2012}.\\
\addlinespace
Two eigenvalues of multiplicities $7$ and $8$: Clifford or of Cayley
type (Theorem~\ref{thm:A}).
& Its manifold form was announced by Nikolayevsky
\cite[Theorem~1.2]{Nik2006}; the proof did
not appear \cite[Section~4]{And2022}. Osserman tensors with two eigenvalues
were classified in dimensions twice an odd number \cite{AndTwoRoot}.\\
\addlinespace
Jacobi-proportional tensors \eqref{eq:JP} on $\R^{16}$ are Clifford or
of Cayley type (Corollary~\ref{cor:C}).
& Reduced to the multiplicity patterns $(8,7)$ and $(7,7,1)$
\cite[Theorem~5]{And2022}.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Notation.}
Let $V$ be a Euclidean vector space and $R$ an algebraic curvature
tensor on $V$. Its Jacobi operator is $\Jac_x y=R(y,x)x$. The tensor
is \emph{Osserman} if the spectrum of $\Jac_x$ on $x^\perp$ is
independent of the unit vector $x$; all multiplicities below refer to
this \emph{reduced} operator on $x^\perp$, as in
\cite[p.~379]{Nik2006}, \cite[proof of Lemma~4]{Nik2012}, and the
\emph{multiplicity pattern} of $R$ is the list of these multiplicities,
such as $(8,7)$ or $(7,7,1)$. Set
\[
 R_1(u,v)w=\ip vw u-\ip uw v,\qquad
 \Pi(x)=\norm{x}^2 I-xx^T ,
\]
so that $\Jac_x(R_1)=\Pi(x)$; here $uv^T$ denotes the map
$z\mapsto\ip vz u$. Our sign convention for $\Jac$ is opposite to that
of \cite{Nik2005,Nik2006,Nik2012}; we note the sign changes where
their formulas are used. For an orthogonal map $T$ we write
$(T^*R)(u,v)w=T^{-1}R(Tu,Tv)Tw$. A \emph{Clifford structure}, or
$\Cl(\nu)$-structure, is a family of skew-symmetric endomorphisms $J_1,\ldots,J_\nu$ with
$J_iJ_j+J_jJ_i=-2\delta_{ij}I$, and $R$ is \emph{Clifford} if
$\Jac_x=\lambda_0\Pi(x)+\sum_i\eta_i(J_ix)(J_ix)^T$ for constants
$\lambda_0,\eta_i$. Such tensors were introduced by Gilkey
\cite{Gilkey1994} and by Gilkey, Swann and Vanhecke \cite{GSV1995}; see
also \cite[Definition~3]{Nik2005}. A \emph{symmetric Clifford system} is a family
$H_0,\ldots,H_m$ of symmetric endomorphisms with
$H_iH_j+H_jH_i=2\delta_{ij}I$. Finally $R_{\rm Cay}$ is the curvature
tensor of the Cayley projective plane, normalized to have sectional
curvatures between $1$ and $4$.

\paragraph{Main results.}
The Nikolayevsky (2009) conjecture is Conjecture~A of
arXiv:0910.1645v1 (p.~2); the published version \cite[p.~679]{Nik2012}
states it without a number.

\begin{mainthm}[The Nikolayevsky conjecture of 2009]\label{thm:conjA}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ one of
whose reduced Jacobi eigenvalues has multiplicity $7$ or $8$. Then $R$
is Clifford, or $R$ has exactly two reduced eigenvalues and
$R=aR_1+b\,T^*R_{\rm Cay}$ for constants $a,b$ and some $T\in O(16)$.
\end{mainthm}

\noindent We say that $R$ is \emph{of Cayley type} if
$R=aR_1+b\,T^*R_{\rm Cay}$ as in Theorem~\ref{thm:conjA}.

\begin{maincor}\label{cor:osserman16}
Let $M$ be a connected smooth Riemannian manifold of dimension $16$.
\begin{enumerate}
\item If $M$ is pointwise Osserman, it is flat or locally isometric to a
 rank-one symmetric space.
\item If $M$ is conformally Osserman (its Weyl tensor is Osserman at
 every point), it is locally conformally
 equivalent to a Euclidean space or to a rank-one symmetric space.
\end{enumerate}
\end{maincor}

\begin{proof}
By \cite[Theorem~1 and the paragraph after it, p.~679]{Nik2012}, both
statements hold once the curvature tensor, respectively the Weyl
tensor, is Clifford or a combination of $R_1$ and an orthogonal
conjugate of $R_{\rm Cay}$ at every point. (In arXiv:0910.1645v1 this
is Theorem~1, ``Assuming Conjecture~A, \dots''; the dimension-sixteen
argument ends in its Section~3.4.) At points where some reduced
eigenvalue has multiplicity $7$ or $8$, this is
Theorem~\ref{thm:conjA}. At the other points, the largest multiplicity of a reduced eigenvalue
is at least~$7$, by Adams' theorem on vector fields on $S^{15}$
\cite[proof of Theorems~1 and~2, pp.~3--4 of arXiv:math/0204258v2]{Nik2005};
hence it is at least~$9$, and the tensor is Clifford by
\cite[Proposition~2.1]{Nik2006} if it is~$9$ and by
\cite[Proposition~1]{Nik2005} if it is at least~$10$, as
summarized in \cite[pp.~678 and 680]{Nik2012}.
\end{proof}

\begin{remark}\label{rem:osserman-complete}
With \cite[Corollary~1.1]{Nik2006}, part~(1) completes the proof of
the Osserman conjecture: every globally Osserman manifold, and every
pointwise Osserman manifold of dimension $n\ne2,4$, is flat or locally
rank-one symmetric. With \cite[Theorem~1]{Nik2010}, part~(2) proves the
conformal Osserman conjecture in every dimension $n>4$.
\end{remark}

The proof starts with the case of two eigenvalues, which also fixes
the normalization of $R_{\rm Cay}$.

\begin{mainthm}\label{thm:A}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ with
exactly two reduced eigenvalues, of multiplicities $7$ and $8$.
There are constants $\mu$ and $\kappa\ne0$ such that
$\Jac_x=\mu\Pi(x)+\kappa A(x)$, where, in suitable orthogonal
coordinates, $A$ has one of the forms
\begin{align}
 A(x)&=\sum_{i=1}^7(J_ix)(J_ix)^T,
       &&\text{for a $\Cl(7)$-structure},\label{eq:Cl7}\\
 A(x)&=\Pi(x)-\sum_{i=1}^8(J_ix)(J_ix)^T,
       &&\text{for a $\Cl(8)$-structure},\label{eq:Cl8}\\
 A(x)&=\frac12\left(\norm{x}^2I+
          \sum_{i=0}^8\ip{H_ix}xH_i\right)-xx^T,
       &&\text{for a symmetric Clifford system $H_0,\ldots,H_8$}.
       \label{eq:Cayley}
\end{align}
The first two cases are Clifford. In the third,
$R=(\mu-\kappa/3)R_1+(\kappa/3)\,T^*R_{\rm Cay}$ for some
$T\in O(16)$.
\end{mainthm}

\noindent We have not found this classification in the literature:
\cite[Lemma~4]{Nik2012} takes it from Conjecture~A, and
\cite{AndTwoRoot} treats dimensions twice an odd number only. Corollary~\ref{cor:osserman16}(1) gives the theorem announced by
Nikolayevsky in 2006 \cite[Theorem~1.2]{Nik2006}: a pointwise Osserman
$16$-manifold with two Jacobi eigenvalues of multiplicities $7$ and $8$
is locally isometric, up to scaling, to the Cayley projective plane or
its noncompact dual. Indeed, such a manifold is flat or locally
isometric to a rank-one symmetric space, and among these only the
Cayley projective plane and its noncompact dual have Jacobi eigenvalues
of multiplicities $7$ and $8$: a flat space or a space of constant
curvature has one Jacobi eigenvalue, and $\mathbb C\mathrm P^8$, $\mathbb H\mathrm P^4$
and their duals have multiplicities $1,14$ and $3,12$.

For an Osserman tensor, \emph{Jacobi-proportionality} means
\begin{equation}\label{eq:JP}
 \norm{x}^2\ip{\pi_i(x)y}y
   =\norm{y}^2\ip{\pi_i(y)x}x
 \quad(x,y\ne0,\ \text{every }i),
\end{equation}
where, if the reduced eigenvalues are
$\varepsilon_1\norm x^2,\ldots,\varepsilon_p\norm x^2$, $\pi_i(x)$ is the
orthogonal projection onto the $\varepsilon_i\norm x^2$-eigenspace of
$\Jac_x$ on $x^\perp$, regarded as an operator on $\R^{16}$ that vanishes on
$\R x$; in particular, if $0$ is a
reduced eigenvalue, its eigenspace does not contain $x$.

\begin{maincor}\label{cor:C}
Every Jacobi-proportional Riemannian Osserman algebraic curvature tensor
on $\R^{16}$ is Clifford or a linear combination of $R_1$ and an
orthogonal conjugate of $R_{\rm Cay}$.
\end{maincor}

\noindent This settles the multiplicity patterns $(8,7)$ and $(7,7,1)$, to which
Andreji\'c reduced the Jacobi-proportional case \cite[Theorem~5]{And2022},
\cite[Theorem~3]{AL2023}. It is proved in Section~\ref{sec:threeroot}
from Theorem~\ref{thm:A} and Theorem~\ref{thm:D} below, and it is used
in the final step of the proof of Theorem~\ref{thm:conjA}.

\begin{mainthm}\label{thm:D}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ with
exactly three reduced eigenvalues. If their multiplicities are
$(7,7,1)$, $(8,6,1)$, $(8,5,2)$ or $(7,6,2)$, then $R$ is Clifford.
\end{mainthm}

\paragraph{Outline of the proof.}
Sections~\ref{sec:quartic}--\ref{sec:Cayley} prove
Theorem~\ref{thm:A}: the Jacobi family defines a Cartan--M\"unzner
quartic on $\R^{32}$, and the classification of isoparametric
hypersurfaces with four principal curvatures of multiplicities
$(7,8)$ \cite{Munzner,FKM,Chi} recovers the eigenspaces.
Section~\ref{sec:threeroot} proves Theorem~\ref{thm:D} and
Corollary~\ref{cor:C} with the polynomial eigenfield method of
\cite{Nik2006}. Section~\ref{sec:smallroots} states
Theorem~\ref{thm:E}, which settles fifteen more multiplicity patterns by
the same method; its proof is in Appendix~\ref{app:patterns}.

Sixteen patterns remain. Section~\ref{sec:extreme} proves
Theorem~\ref{thm:extreme}, the case where the eigenvalue of
multiplicity $7$ or $8$ is the smallest or the largest, with a
sums-of-squares argument. Otherwise we use a rational factorization of
the Jacobi family, the coherent factor (Lemma~\ref{lem:rationalpartner} and
Section~\ref{sec:coherent-transpose}). It depends on the choice of a unit
vector $X$, the anchor. If this factor has no poles, a
topological rigidity lemma for quadratic Gram matrices
(Lemma~\ref{lem:gramrigidity}) makes the tensor Clifford. If it has
poles, we attach to it a linear matrix family, the transpose pencil. We
call this family aligned if each of its nonzero real members has the
same image as $\Jac_X$, and
Section~\ref{sec:m03-closed-kernels} shows that alignment on an open
set of anchors makes the tensor Clifford. Section~\ref{sec:assembly} lists the possible poles in
(L1)--(L8) and proves Theorem~\ref{thm:conjA}. Dimension and degree
bounds, real positivity and homogeneous factorization exclude these
poles or give alignment; the arguments are in
Appendices~\ref{app:poles}--\ref{app:alignment}.

An expanded version of this paper is available \cite{Gexp}.

\section{Normalization and the quartic}\label{sec:quartic}

For a tensor as in Theorem~\ref{thm:A}, we encode the eigenspaces of the
Jacobi operators in one quartic polynomial on $\R^{16}\oplus\R^{16}$. This
quartic satisfies the Cartan--M\"unzner equations
(Lemma~\ref{lem:quartic}), so it belongs to a classified list
(Section~\ref{sec:external}), and we read the eigenspaces off the list
(Section~\ref{sec:recover}).

Let $R$ be as in Theorem~\ref{thm:A}. Write the reduced eigenvalues as $\mu\norm{x}^2$ of multiplicity $8$
and $(\mu+\kappa)\norm{x}^2$ of multiplicity $7$, and put
$A(x)=(\Jac_x-\mu\Pi(x))/\kappa$. Then $A$ is a homogeneous quadratic
symmetric matrix family satisfying
\begin{equation}\label{eq:Aproperties}
 A(x)x=0,\qquad A(x)^2=\norm{x}^2A(x),\qquad
 \tr A(x)=7\norm{x}^2.
\end{equation}
The Jacobi family determines its curvature tensor. In fact, for any
symmetric quadratic family $A$ with $A(x)x=0$, let
$\mathcal B(u,v)=(A(u+v)-A(u)-A(v))/2$. Polarization gives
$\mathcal B(x,y)x=-A(x)y/2$. Since $\mathcal B(x,y)$ is symmetric,
\[
 \ip{A(x)y}y=-2\ip{\mathcal B(x,y)x}y
             =-2\ip{\mathcal B(y,x)y}x=\ip{A(y)x}x.
\]
Jacobi-family reconstruction \cite[Theorem 1]{AL2023} therefore applies;
specializing its defining formula \cite[(12), p.~8468]{AL2023} to a
quadratic family gives the curvature tensor
\begin{equation}\label{eq:reconstruct}
 R_A(u,v)w=\frac23\bigl(\mathcal B(v,w)u-\mathcal B(u,w)v\bigr)
\end{equation}
with Jacobi family $A$. Conversely, if $R$ is an algebraic curvature
tensor with Jacobi family $A$, then
$\mathcal B(v,w)u=\tfrac12\bigl(R(u,v)w+R(u,w)v\bigr)$, and the first
Bianchi identity turns \eqref{eq:reconstruct} into $R_A=R$; so the
Jacobi family determines the tensor.

Set
\[
 Q(x)=A(x)+xx^T,\qquad L(x)=\R x+\operatorname{Im}A(x).
\]
We add the line $\R x$ to the image of $A(x)$ because the resulting
spaces have half the dimension of $\R^{16}$: for $x\ne0$,
$Q(x)=\norm{x}^2\pi_{L(x)}$ and $\dim L(x)=8$. In
particular,
\begin{equation}\label{eq:Qproperties}
 Q(x)^2=\norm{x}^2Q(x),\qquad Q(x)x=\norm{x}^2x,\qquad
 \tr Q(x)=8\norm{x}^2.
\end{equation}
The symmetry $\ip{A(x)y}y=\ip{A(y)x}x$ shown above implies that the
biquadratic form
\begin{equation}\label{eq:b}
 b(x,y)=\ip{Q(x)y}y=\ip{A(x)y}y+\ip xy^2
\end{equation}
is symmetric in $x,y$. It vanishes when $x=0$ or $y=0$ and
satisfies $b(x,x)=\norm{x}^4$.

On $\R^{32}=\R^{16}\oplus\R^{16}$ write $z=(x,y)$,
$s=\norm{x}^2+\norm{y}^2$, and define
\begin{equation}\label{eq:F}
 F(z)=s^2-8b(x,y).
\end{equation}

\begin{lemma}\label{lem:quartic}
The polynomial $F$ satisfies
\[
 \norm{\nabla F}^2=16s^3,\qquad \Delta F=8s.
\]
Its restriction to $S^{31}$ takes both values $1$ and $-1$.
\end{lemma}
\begin{proof}
Symmetry of $b$ gives
$\nabla_yb=2Q(x)y$ and $\nabla_xb=2Q(y)x$. By
\eqref{eq:Qproperties},
\[
 \norm{\nabla b}^2=4sb,\qquad
 \ip z{\nabla b}=4b,\qquad
 \Delta b=2\tr Q(x)+2\tr Q(y)=16s.
\]
Thus
\[
 \norm{\nabla F}^2
 =16s^3-64s\ip z{\nabla b}+64\norm{\nabla b}^2=16s^3.
\]
Since $\Delta s^2=4(32+2)s=136s$, we obtain $\Delta F=8s$.
For unit $x$, $F(x,0)=1$. If $x,y$ are unit and $y\in L(x)$, then
$F((x,y)/\sqrt2)=1-8/4=-1$.
\end{proof}

\Needspace{10\baselineskip}
\section{The classification of isoparametric hypersurfaces}\label{sec:external}

We record the external results that are used. They show that one of
the two identities \eqref{eq:plus} and \eqref{eq:minus} holds; each of them
expresses $b$ through a symmetric Clifford system on $\R^{32}$.

\paragraph{M\"unzner.}
For a homogeneous polynomial of degree $g$ satisfying
$\norm{\nabla F}^2=g^2\norm z^{2g-2}$ and
$\Delta F=c\norm z^{g-2}$ on $\R^{n+1}$, nonconstant on the sphere,
\cite[Satz 3, p.~65]{Munzner} shows that $0$ is a regular value of
$F|S^n$ and that the zero level is an isoparametric hypersurface; by
its proof (p.~66) the same holds for every level in $(-1,1)$. Its Folgerung (corollary) on p.~66 identifies $F$ with the
Cartan polynomial of these hypersurfaces when both $g(n-1)-c$ and
$g(n-1)+c$ are nonzero.
Satz 4(a), p.~67, gives connected level sets. By Lemma~\ref{lem:quartic} these hypotheses hold with $g=4$, $n=31$
and $c=8$, whereas $g(n-1)=120$. The resulting hypersurfaces have
four principal curvatures, and M\"unzner's relations
$g(m_1+m_2)=2(n-1)$ and $c=g^2(m_2-m_1)/2$ \cite[Satz~2, p.~63]{Munzner}
give
\[
 m_1+m_2=15,\qquad 8(m_2-m_1)=8,
\]
so their multiplicities are $(7,8)$.

\paragraph{Chi and Ferus--Karcher--M\"unzner.}
Chi's classification \cite[abstract, p.~225]{Chi}
gives exactly three families with unordered multiplicities $\{7,8\}$.
They are the FKM family with parameter $m=7$ and the two FKM families
with $m=8$. The first is the Ozeki--Takeuchi family, as identified in
\cite[Section 5.9, p.~19]{FKM} (page numbers for FKM refer to its
English translation, arXiv:1112.2780); the two
$(8,7)$ families are distinguished in its Section 6.6, p.~22.
For a symmetric Clifford system $P_0,\ldots,P_m$ on $\R^{32}$ with $m\ge1$,
\cite[Theorem 4.1, p.~8; Section 4.3, p.~11]{FKM} gives
\begin{equation}\label{eq:FKM}
 F_P(z)=\norm z^4-2\sum_{i=0}^m\ip{P_iz}z^2,\qquad
 (m_1,m_2)=(m,15-m).
\end{equation}
By the same Folgerung of M\"unzner,
with $c=\pm8\ne\pm120$, each $F_P$ used here is the Cartan
polynomial of its zero level.

We need congruence of the polynomials, not only of a level hypersurface.
The zero level of $F$ has principal curvatures
$\cot(\pi/8+j\pi/4)$, $0\le j\le3$. A congruent member of the FKM
family must therefore be its zero member, with one of the two choices
of normal. Let $U\in O(32)$ map the zero level of $F$ onto the zero
level of $F_P$. Both zero levels are connected
\cite[Satz~4(a), p.~67]{Munzner}. By \cite[Folgerung~(iii),
p.~66]{Munzner}, $F$ and $F_P\circ U$ are both Cartan polynomials of
this hypersurface. The Cartan polynomial of a connected oriented
isoparametric hypersurface is determined by it, and reversing the
orientation replaces it by its negative \cite[\S4, p.~65]{Munzner};
explicitly $F(rq)=r^4\cos 4t(q)$, where $t(q)\in[0,\pi/4]$ is the
spherical distance from $q\in S^{31}$ to the focal submanifold
$\{F=1\}\cap S^{31}$ \cite[proof of Satz~3, p.~66; Satz~4(c), p.~67]{Munzner}. Hence
$F=\varepsilon F_P\circ U$ with $\varepsilon\in\{1,-1\}$.

Absorb $U$ into the matrices $P_i$. Since
$\Delta F_P=(136-16(m+1))s$, comparison with $\Delta F=8s$ gives
precisely
\begin{align}
 4b(x,y)&=\sum_{i=0}^7\ip{P_iz}z^2, \label{eq:plus}\\
 \text{or}\qquad
 4b(x,y)&=s^2-\sum_{i=0}^8\ip{P_iz}z^2. \label{eq:minus}
\end{align}
These identities hold in the original coordinates $(x,y)$; no
preservation of the two coordinate summands by $U$ has been assumed.

\section{A lemma on quadratic maps between spheres}

The next lemma separates the two geometries of Theorem~\ref{thm:A}. In
Section~\ref{sec:recover} a constant quadratic map leads to a Clifford
structure, and a nonconstant one leads to the Cayley system.
Quadratic maps between spheres have a classical literature
\cite{Wood,Shapiro}. We give the short argument needed
here. Part~(b) below is the quadratic case of \cite[p.~163]{Wood}; we
include its short proof.

\begin{lemma}\label{lem:threshold}
Let $H_0,\ldots,H_m$ be symmetric $n\times n$ matrices and
$h(x)=(\ip{H_ix}x)_{i=0}^m$. Suppose $\norm{h(x)}=\norm x^2$.
For $a\in\R^{m+1}$ put $H(a)=\sum_i a_iH_i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $a\in h(S^{n-1})$, then $I-H(a)\ge0$ and the fibre over $a$
is the unit sphere of $U_a=\ker(I-H(a))$, where $\dim U_a\ge n-m$.
\item If $n>2m$, then $h$ is constant on $S^{n-1}$.
\item If $n=2m$, $m\ge1$, and $h$ is not constant on $S^{n-1}$,
then $H_iH_j+H_jH_i=2\delta_{ij}I$.
\end{enumerate}
\end{lemma}
\begin{proof}
For unit $a,x$,
$\ip{H(a)x}x=\ip a{h(x)}\le1$, with equality exactly when $h(x)=a$.
This proves the fibre description. Fix a unit $x$ in that fibre and
rotate the index space so that $a=e_0$. Then $H_0x=x$. Comparing the
$t^2$ coefficients of $\norm{h(x+ty)}^2=\norm{x+ty}^4$ gives
\[
 2\ip{H_0y}y+4\sum_{i=0}^m\ip{H_ix}y^2
 =2\norm y^2+4\ip xy^2.
\]
The $i=0$ terms cancel, so
\begin{equation}\label{eq:rankidentity}
 I-H_0=2\sum_{i=1}^m(H_ix)(H_ix)^T.
\end{equation}
Its rank is at most $m$, proving (a).

The subspaces $U_a,U_b$ for distinct values $a\ne b$ meet only at zero.
If $n>2m$, two such subspaces would have dimensions summing to more than $n$. This
proves (b).

Suppose $n=2m$ and there is more than one value. For every $a$, comparison
with another fibre gives $\dim U_a=m$. Hence the right side of
\eqref{eq:rankidentity} has rank $m$, and $H_1x,\ldots,H_mx$ are
independent and perpendicular to $x$. On $T_xS^{n-1}=x^\perp$,
\[
 (dh)_x(y)=2(\ip{H_ix}y)_{i=0}^m
\]
has rank $m$. The image of $h$ is open in $S^m$ and is compact; since
$m\ge1$, it is all of $S^m$. In particular $a$ and $-a$ are values.
Their fibres are the $+1$ and $-1$ eigenspaces of $H(a)$ and each has
dimension $m$. Thus $H(a)^2=I$ for every unit $a$. Polarization in $a$
proves (c).
\end{proof}

\section{Recovering the original eigenspaces}\label{sec:recover}

\begin{proposition}\label{prop:plus}
Identity \eqref{eq:plus} implies \eqref{eq:Cl7}.
\end{proposition}
\begin{proof}
Setting $y=0$ in \eqref{eq:plus} shows that the upper-left diagonal block
of each $P_i$ is zero; setting $x=0$ gives the same for the lower-right block.
Hence
\[
 P_i=\begin{pmatrix}0&C_i^T\\ C_i&0\end{pmatrix},
 \qquad Q(x)=\sum_{i=0}^7(C_ix)(C_ix)^T .
\]
The Clifford relations give
\[
 C_i^TC_j+C_j^TC_i=2\delta_{ij}I,\qquad
 C_iC_j^T+C_jC_i^T=2\delta_{ij}I.
\]
Moreover $Q(x)x=\norm x^2x$ implies
$\sum_i\ip{C_ix}x^2=\norm x^4$.
Apply Lemma~\ref{lem:threshold}(b) to the symmetric parts of $C_i$,
with $n=16$ and $m=7$. There is a unit $w\in\R^8$ such that
$(\ip{C_ix}x)_i=\norm x^2w$. Rotating the index space gives $w=e_0$.
Since $C_0$ is orthogonal and $\ip{C_0x}x=\norm x^2$, we have $C_0=I$.
The remaining $C_i$ are skew, and their relations become
$C_iC_j+C_jC_i=-2\delta_{ij}I$. Subtracting $xx^T$ from $Q(x)$ proves
the claim.
\end{proof}

\begin{proposition}\label{prop:minus}
Identity \eqref{eq:minus} implies \eqref{eq:Cl8} or \eqref{eq:Cayley}.
\end{proposition}
\begin{proof}
In the original splitting write
$P_i=\left(\begin{smallmatrix}H_i&B_i^T\\ B_i&D_i\end{smallmatrix}\right)$.
Setting $y=0$ and then $x=0$ in \eqref{eq:minus} gives
\[
 \sum_{i=0}^8\ip{H_ix}x^2=\norm x^4,\qquad
 \sum_{i=0}^8\ip{D_iy}y^2=\norm y^4.
\]
Write $h(x)=(\ip{H_ix}x)_i$ and $d(y)=(\ip{D_iy}y)_i$.

If $h$ is constant on the unit sphere, rotate the index so that
$H_0=I$, $H_i=0$ for $i\ge1$. The upper block of $P_0^2=I$ gives
$B_0=0$. Also $\tr P_0=0$, because $P_0=-P_1P_0P_1$.
Thus $D_0^2=I$ and $\tr D_0=-16$, forcing $D_0=-I$.
Anticommutation with $P_0=\operatorname{diag}(I,-I)$ makes the other
eight matrices off-diagonal. Calling their lower blocks $C_1,\ldots,C_8$
and expanding \eqref{eq:minus} yields
\[
 Q(x)=\norm x^2I-\sum_{i=1}^8(C_ix)(C_ix)^T.
\]
The identity $Q(x)x=\norm x^2x$ gives
$\sum_i\ip{C_ix}x^2=0$. Each $C_i$ is therefore skew, and the
Clifford relations become those of a $\Cl(8)$-structure.
This is \eqref{eq:Cl8}.

If $h$ is not constant, Lemma~\ref{lem:threshold}(c) makes the $H_i$
a symmetric Clifford system. The equation
$H_i^2+B_i^TB_i=I$ forces $B_i=0$. Expanding \eqref{eq:minus} now gives
\[
 b(x,y)=\frac12\left(\norm x^2\norm y^2-\ip{h(x)}{d(y)}\right).
\]
Since $b(x,x)=\norm x^4$ and $\norm{h(x)}=\norm{d(x)}=\norm x^2$,
equality in Cauchy--Schwarz forces $d(x)=-h(x)$. Polarization gives
$D_i=-H_i$. Consequently
\[
 Q(x)=\frac12\left(\norm x^2I+\sum_{i=0}^8\ip{H_ix}xH_i\right),
\]
which proves \eqref{eq:Cayley}.
\end{proof}

\section{Identification of the Cayley tensor}\label{sec:Cayley}

We first prove two identities for an arbitrary symmetric Clifford
system $S_0,\ldots,S_8$ on $\R^{16}$: \eqref{eq:HopfM} below and the norm
identity $\sum_{i=0}^8\ip{S_ix}x^2=\norm x^4$.
For $q=\norm x^2$ put $h_i=\ip{S_ix}x$ and $S_h=\sum_i h_iS_i$.
The products of zero, one, and four distinct generators are symmetric
(a product of $k$ distinct generators is $(-1)^{k(k-1)/2}$ times its
transpose) and trace-orthogonal (the product of two distinct such
monomials is, up to sign, a product of $j$ distinct generators with
$1\le j\le8$, which anticommutes with a generator outside it if $j$ is
odd and with one inside it if $j$ is even, so has trace zero), and their
number is $1+9+126=136$.
They therefore form a basis of the symmetric matrices. If $\mathcal L_k$ is
their span for degree $k$, the operator
$\mathcal T(Y)=\sum_i S_iYS_i$ acts on $\mathcal L_k$ by
$(-1)^k(9-2k)$, namely by $9,-7,1$ for $k=0,1,4$.
These assertions also appear in \cite[Lemma~3, pp.~6--7 of arXiv:0910.1645v1]{Nik2012}.
Expanding
$xx^T=qI/16+S_h/16+Y_4$ therefore gives
\begin{equation}\label{eq:HopfM}
 Z_x:=\sum_i(S_ix)(S_ix)^T
   =xx^T+\frac12(qI-S_h).
\end{equation}
Contraction with $x$ yields
$\norm h^2=q^2+(q^2-\norm h^2)/2$, so $\norm h=q$.

For this system define $Q(x)=(qI+S_h)/2$, so that $A(x)=Q(x)-xx^T$
is the matrix in \eqref{eq:Cayley} with $H_i=S_i$.
For $x\ne0$ set $w=h/q$. Since $S_h=qS_w$, we have
$Q(x)=q(I+S_w)/2$. Also $S_wx=x$, since $S_w$ is an
orthogonal involution and $\ip{S_wx}x=q$. Its two eigenspaces have
dimension eight. For $u\perp w$, $S_ux$ lies in its negative
eigenspace. With \eqref{eq:HopfM} and $S_h=qS_w$,
\[
 Q(x)=\frac q2(I+S_w),\qquad
 Z_x=xx^T+qI-Q(x),\qquad S_h=2Q(x)-qI .
\]

In octonionic coordinates $x=(x_1,x_2)$ the standard system is
\[
 S_0(x_1,x_2)=(x_1,-x_2),\qquad
 S_i(x_1,x_2)=(e_i\overline{x_2},\,\overline{x_1}e_i),\quad1\le i\le8,
\]
where $(e_i)_{i=1}^8$ is an orthonormal basis of $\OCT$.
With $(u\wedge v)z=\ip uz v-\ip vz u$, the Brown--Gray Cayley
curvature formula \cite[Eq.~(6.12)]{BG}, in the form
\cite[equation~(7), p.~6 of arXiv:0910.1645v1]{Nik2012}, is
\[
 R_{\OCT}(u,v)=3u\wedge v+\sum_{i=0}^8 S_iu\wedge S_iv.
\]
In our Jacobi convention this gives
\begin{align*}
 \Jac_x(R_{\OCT})
 &=3(xx^T-qI)+Z_x-S_h\\
 &=4xx^T-qI-3Q(x)=-\Pi(x)-3A(x).
\end{align*}
Therefore $R_{\rm Cay}=-R_{\OCT}$ has Jacobi family
$\Pi(x)+3A(x)$, with reduced eigenvalues $1$ and $4$ of
multiplicities eight and seven.

Let $\Cl_+(9)$ denote the real Clifford algebra on nine generators
with squares $+1$ and pairwise anticommutation.
Then $\Cl_+(9)\cong M_{16}(\R)\oplus M_{16}(\R)$.
Its representations on $\R^{16}$ are equivalent up to orthogonal
conjugacy and the sign of one generator; see \cite[Sections 3.4--3.5,
pp.~6--7]{FKM} and \cite[p.~6 of arXiv:0910.1645v1]{Nik2012}.
Changing a generator's sign leaves $\ip{S_ix}xS_i$ unchanged.
This identifies every family \eqref{eq:Cayley} with the standard
Cayley family, so $3A(x)=\Jac_x(T^*R_{\rm Cay})-\Pi(x)$ for some
$T\in O(16)$ and
$\Jac_x=(\mu-\kappa/3)\Pi(x)+(\kappa/3)\Jac_x(T^*R_{\rm Cay})$. As the
Jacobi family determines the curvature tensor by \eqref{eq:reconstruct},
$R=(\mu-\kappa/3)R_1+(\kappa/3)\,T^*R_{\rm Cay}$. This finishes the
proof of Theorem~\ref{thm:A}: by Lemma~\ref{lem:quartic} and
Section~\ref{sec:external}, $b$ satisfies \eqref{eq:plus} or
\eqref{eq:minus}; Propositions~\ref{prop:plus} and~\ref{prop:minus} give
the forms \eqref{eq:Cl7}--\eqref{eq:Cayley}, of which the first two are
Clifford and the third has just been identified.

\section{Tensors with three eigenvalues, and Jacobi-proportionality}\label{sec:threeroot}

For the standard Cayley family of Section~\ref{sec:Cayley}, that is
\eqref{eq:Cayley} with $H_i=S_i$, let $E(x)=L(x)\cap x^\perp$ and
$N(x)=L(x)^\perp$, of dimensions seven and eight; here
$L(x)=\R x+\operatorname{Im}A(x)$ as in Section~\ref{sec:quartic}.

\begin{lemma}\label{lem:nofield}
There is no nonzero linear map $K$ with $Kx\in E(x)$ for every $x\ne0$.
There is also no nonzero linear map $K$ with $Kx\in N(x)$ for every $x\ne0$.
\end{lemma}
\begin{proof}
After the orthogonal coordinate change
$(x_1,x_2)\mapsto(x_1,\overline{x_2})$, the Cayley lines are
\[
 \mathcal C_\omega=\{(u,\omega u):u\in\OCT\},\quad \omega\in\OCT,\qquad
 \mathcal C_\infty=\{(0,v):v\in\OCT\}.
\]
Here $S_{(w_0,a)}=w_0S_0+\sum_{i=1}^8a_iS_i$ for
$w_0^2+\norm a^2=1$ and $a=\sum_i a_i e_i$.
Its positive eigenspace becomes $\mathcal C_\omega$ with
$\omega=\overline a/(1+w_0)$ when $w_0\ne-1$, and becomes $\mathcal C_\infty$
otherwise. Distinct lines among the $\mathcal C_\omega$ and $\mathcal C_\infty$
meet only in $0$, as $\OCT$ has no zero divisors, and $x\in L(x)$; so for
$x$ in such a line, $L(x)$ is that line.

Suppose first $Kx\in E(x)$. Since $\ip{Kx}x=0$, $K$ is skew.
Preservation of $\mathcal C_0,\mathcal C_\infty,\mathcal C_1$
forces $K=\operatorname{diag}(D,D)$.
Preservation of $\mathcal C_\omega$ gives $D(\omega u)=\omega D(u)$.
Put $c=D(1)$; then $D(u)=uc$ and $(\omega u)c=\omega(uc)$
for all $\omega,u$. Thus $c$ lies in the
right nucleus of $\OCT$, which is $\R$. Hence $K=cI$, and skewness
forces $c=0$.

Suppose next $Kx\in N(x)$. The lines $\mathcal C_0$ and $\mathcal C_\infty$ force
$K=\left(\begin{smallmatrix}0&B\\ C&0\end{smallmatrix}\right)$.
The graph condition for $\mathcal C_\omega^\perp$ is
$B(\omega u)=-\overline\omega C(u)$. Taking $\omega=1$ gives $B=-C$;
taking $u=1$ then gives $C(\omega)=\overline\omega\gamma$, where $\gamma=C(1)$.
Substitution yields
\[
 (ab)\gamma=b(a\gamma)\qquad(a,b\in\OCT).
\]
Choose a quaternion subalgebra containing $\gamma$ and choose
noncommuting $a,b$ in it. Associativity in that subalgebra gives
$(ab-ba)\gamma=0$. Multiplicativity of the octonion norm forces
$\gamma=0$, and therefore $K=0$.
\end{proof}

To prove Theorem~\ref{thm:D}, we show that the smallest eigenspace is
spanned by linear fields $J_ix$. We change its eigenvalue so that two
eigenvalues remain, apply Theorem~\ref{thm:A}, and then restore the
original eigenvalue.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Let $t\in\{1,2\}$ be the smallest multiplicity, with eigenvalue $\tau$.
To apply \cite[Lemma~3.1]{Nik2006}, shift a
different reduced eigenvalue to zero by subtracting a multiple of $R_1$.
In the convention of \cite[p.~379]{Nik2006}, the shifted tensor
has $k=3$ reduced eigenvalues, one of them zero.
Nikolayevsky's \cite[Lemma 3.1(1),(2), p.~383]{Nik2006} gives an
orthonormal frame for the $\tau$-eigenspace by odd homogeneous polynomial
fields of degree at most $k-1=2$. They are therefore linear:
$J_1x,\ldots,J_tx$. Their norm and orthogonality identities make each
$J_i$ skew and orthogonal and make the $J_i$ anticommute.
Return to the original tensor, whose eigenspaces are unchanged by the
shift.

Choose another reduced eigenvalue $\tau'$ so that moving $\tau$ to
$\tau'$ merges the multiplicities as
\[
 (7,7,1)\to(7,8),\quad (8,6,1)\to(8,7),\quad
 (8,5,2)\to(8,7),\quad (7,6,2)\to(7,8).
\]
For a skew orthogonal $J$, let $R_J$ denote the curvature tensor whose
Jacobi family is $(Jx)(Jx)^T$, obtained for example from
\eqref{eq:reconstruct}. Then
\[
 \widetilde R=R-(\tau-\tau')\sum_{i=1}^t R_{J_i}
\]
is Osserman with two distinct eigenvalues of multiplicities seven and
eight.
Apply Theorem~\ref{thm:A}. Its Cayley alternative is impossible:
each $J_ix$ remains an eigenfield in one of the two merged
distributions, contradicting Lemma~\ref{lem:nofield} after conjugating
the field to the standard model: $K=TJ_iT^{-1}$.
Thus $\widetilde R$ is Clifford.

Restore the rank-one terms successively. By
\cite[Lemma 3.2(1), pp.~383--384]{Nik2006}, if $R$ is Osserman,
$J$ is orthogonal and skew, $c\ne0$, and $R-cR_J$ is Osserman
and Clifford, then $R$ is Clifford. Each intermediate tensor here is Osserman: only
the constant eigenvalues on the mutually orthogonal eigenlines
$\R J_ix$ change.
The lemma consequently applies at every step, in the form of
Remark~\ref{rem:lemma32-cl8} whenever $R-cR_J$ has a Clifford structure
with $\nu=8$ (an endpoint of type \eqref{eq:Cl8}, or the intermediate
pattern $(7,7,1)$ reached from $(7,6,2)$). The sign
convention of \cite{Nik2006} is opposite to ours, which changes the sign
of $c$; only $c\ne0$ is used. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:C}]
Andreji\'c \cite[Theorem 5]{And2022}, restated as
\cite[Theorem 3, p.~8470]{AL2023}, proves that a Riemannian
Jacobi-proportional Osserman algebraic curvature tensor on $\R^{16}$ that is
not Clifford has multiplicity pattern $(8,7)$ or $(7,7,1)$. Andreji\'c's hypothesis places no
restriction on the number of eigenvalues. Apply Theorems~\ref{thm:A} and
\ref{thm:D}.
\end{proof}

\section{Further multiplicity reductions}\label{sec:smallroots}

Theorems~\ref{thm:A} and~\ref{thm:D} complete several
polynomial-eigenfield reductions of \cite{Nik2006}.

\begin{mainthm}\label{thm:E}
An Osserman algebraic curvature tensor on $\R^{16}$ is Clifford if its
reduced multiplicity pattern is one of
\[
 (7,6,1,1),\ (8,5,1,1),\ (7,5,2,1),\ (8,4,2,1),\ (7,5,1,1,1),\ (8,4,1,1,1),
\]
or if one eigenvalue has multiplicity seven or eight and every other
eigenvalue has multiplicity at most two (nine further patterns,
fifteen in all).
\end{mainthm}

\noindent We prove Theorem~\ref{thm:E} in Appendix~\ref{app:patterns}.
As in Section~\ref{sec:threeroot}, we find linear eigenfields $Jx$ with
$J$ orthogonal and skew, or constant combinations of eigenfields that
have this form. For the six listed patterns we then subtract suitable
multiples of the tensors $R_J$ to reach a pattern that is already
classified, and we restore the original tensor with
\cite[Lemma~3.2(1)]{Nik2006}. For the nine further patterns all the
eigenfields are linear, and they give the Clifford structure directly.

\section{An extreme Jacobi eigenvalue of multiplicity seven or eight}\label{sec:extreme}

\begin{mainthm}\label{thm:extreme}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$
with at least three distinct reduced Jacobi eigenvalues.
If an eigenvalue of multiplicity seven or eight is the smallest
or the largest reduced eigenvalue, then $R$ is Clifford.
\end{mainthm}

\noindent The hypothesis of three eigenvalues is needed: the Cayley tensor
has two extreme eigenvalues. Throughout this section a reduced eigenvalue
of multiplicity at least seven has been shifted to zero by subtracting a
multiple of $R_1$, so that the reduced Jacobi operator has nonzero rank
$\nu\le8$, and $\Lambda$ is the diagonal matrix of
the nonzero Jacobi eigenvalues for unit vectors, with multiplicities.

\begin{proposition}\label{prop:gramconditional}
Let $R$ be an Osserman algebraic curvature tensor on $\R^{16}$ as above.
\begin{enumerate}
\item If $\Jac_x=M_x\Lambda M_x^T$ has a global linear factor
$M_x:\R^\nu\to\R^{16}$, injective for all $x\ne0$, then $R$ is Clifford.
\item Suppose that $\Jac_z=M_z\Lambda M_z^T$ has a rational
homogeneous factor of degree one with the following coherence property:
there are a real unit vector $X$ and an orthonormal eigenframe $M_X$
such that, for all $Y\perp X$,
\begin{equation}\label{eq:shear}
 M_{sX+Y}=sM_X+M_Y
\end{equation}
as a rational identity. If the \emph{full} Gram matrix
$\Phi(z)=M_z^TM_z$ on $\R^{16}$ is polynomial, then $R$ is
Jacobi-proportional, hence, by Corollary~\ref{cor:C}, Clifford or a
linear combination of $R_1$ and an orthogonal conjugate of
$R_{\rm Cay}$. If $\Lambda$ is nonscalar, it is Clifford.
\end{enumerate}
\end{proposition}

\noindent In part~(2) the full Gram is
$\Phi(sX+Y)=s^2I+s(M_X^TM_Y+M_Y^TM_X)+M_Y^TM_Y$, so its mixed
coefficient must be polynomial as well.

\subsection{Quadratic Gram rigidity}

If a linear factor satisfies $M_x^TM_x=\norm x^2I$, then its columns are
$J_ix$ with anticommuting orthogonal complex structures $J_i$, and $R$ is
Clifford. The next lemma shows that the spectrum of the Jacobi operators
forces this identity once it holds at one unit vector.

\begin{lemma}\label{lem:gramrigidity}
Let $\Lambda$ be invertible symmetric of size $\nu\le8$.
Suppose $\Phi(x)$ is a symmetric $\nu\times\nu$ matrix, homogeneous
quadratic in $x\in\R^{16}$,
positive definite for $x\ne0$, and $\Lambda\Phi(x)$ has the spectrum
of $\norm x^2\Lambda$, with multiplicities.
If $\Phi(x_0)=I$ at a unit vector $x_0$, then
$\Phi(x)=\norm x^2I$ for every $x$.
\end{lemma}
\noindent The proof is in Appendix~\ref{sec:rigidity-proof}. Its idea is as
follows. Take an eigenvalue $\lambda$ of $\Lambda$, of multiplicity $m$,
whose reciprocal is extremal. The matrices
$Q_\lambda(x)=\lambda\norm x^2\Lambda^{-1}-\Phi(x)$ are then semidefinite
with kernels of dimension $m$ for all $x\ne0$. For most pairs $(\nu,m)$ a
dimension count shows that this kernel is constant. In the other pairs, if it moved
with $x$, the unit pairs $(x,u)$ with $Q_\lambda(x)u=0$ would form a
sphere bundle over $S^{15}$ that maps onto a compact real algebraic set
$Z$ with fibres of dimension larger than $\dim Z$, and
$H^{\dim Z}(Z;\mathbb F_2)$ would vanish, which is impossible. We split
off the constant kernel and use induction on $\nu$.

\subsection{Proof of Proposition~\ref{prop:gramconditional}}

\begin{proof}[Proof of part~(1)]
A constant coefficient change $M_x\mapsto M_xG_0$ normalizes
$M_{x_0}^TM_{x_0}=I$ at one unit vector and replaces $\Lambda$ by
$G_0^{-1}\Lambda G_0^{-T}$; this replaces $\Lambda\Phi(x)$ by the similar
matrix $G_0^{-1}\Lambda\Phi(x)G_0$, and at $x_0$ the new $\Lambda$ has the
spectrum of the old one, so the hypotheses of
Lemma~\ref{lem:gramrigidity} are kept. For a global
linear factor, $\Phi(x)=M_x^TM_x$ is homogeneous quadratic and positive
definite, and the nonzero spectrum of $\Jac_x$ is that of
$\Lambda\Phi(x)$, so Lemma~\ref{lem:gramrigidity} gives $M_x^TM_x=qI$.
For a coefficient basis vector $e_i$ write $J_ix=M_xe_i$. Since $\Jac_xx=0$, $M_x$ is injective and $\Lambda$
is invertible, $M_x^Tx=0$, so each $J_i$ is skew; the Gram identity
makes the $J_i$ orthogonal with $J_iJ_j+J_jJ_i=-2\delta_{ij}I$ by
polarization. Diagonalizing $\Lambda$ gives the Clifford formula (with
no columns, $R$ has constant curvature).
\end{proof}

\begin{proof}[Proof of part~(2)]
On the real regular locus $\Phi=M^TM$ is positive definite, and the
nonzero spectrum gives $\det\Phi(z)=q(z)^\nu$. If $\Phi$ is polynomial,
it is positive semidefinite everywhere by continuity and positive
definite for $z\ne0$ by the determinant. By \eqref{eq:shear} and homogeneity,
$M_{X+tY}=M_X+tM_Y$ for generic $Y\perp X$ and $t\ne0$, and continuity
at $t=0$ gives $\Phi(X)=I$. Lemma~\ref{lem:gramrigidity} yields
$\Phi(z)=q(z)I$.

For a nonzero eigenvalue $\lambda_j$ let $I_j$ be its coefficient projector
and $\pi_j(z)$ the corresponding reduced Jacobi projector. Then
$C_j(z):=M_zI_jM_z^T=q(z)\pi_j(z)$ on the regular locus, hence as a
rational identity. In coordinates $z=sX+Y$ the left side has a
denominator dividing a power of a polynomial $D(Y)$ independent of $s$,
by \eqref{eq:shear}, while the right side has only powers of
$q(z)=s^2+\norm Y^2$ as possible denominators: by Lagrange interpolation
over the distinct nonzero eigenvalues $\lambda_1,\ldots,\lambda_p$,
$\pi_j(z)=\Jac_z\prod_{k\ne j}(\Jac_z-\lambda_kq(z)I)\big/
\bigl(\lambda_j\prod_{k\ne j}(\lambda_j-\lambda_k)\,q(z)^p\bigr)$. The polynomial $q(z)$ is
irreducible over $\mathbb C$ in sixteen variables and coprime to every nonzero $D(Y)$, so
unique factorization shows that $C_j$ is polynomial, and homogeneity
makes it quadratic; so is the reduced zero-eigenvalue family
$C_0(z)=q(z)I-zz^T-\sum_jC_j(z)$. Each $C_j$ is symmetric with
$C_j(z)z=0$, and the polarization argument of
Section~\ref{sec:quartic} gives $\ip{C_j(x)y}y=\ip{C_j(y)x}x$. So $R$
is Jacobi-proportional, and Corollary~\ref{cor:C} applies. If $\Lambda$
is nonscalar, the zero eigenvalue and at least two distinct nonzero eigenvalues
give three reduced eigenvalues, which excludes the Cayley alternative.
\end{proof}

\subsection{The coherent partner}

\begin{lemma}\label{lem:rationalpartner}
For the shifted tensor above, with $\nu\le8$, there are a real unit
anchor $X$, an orthonormal eigenframe $M_X$, and a rational homogeneous
partner $M_Y$ on $X^\perp$ with
\[
 \Jac_{sX+Y}=(sM_X+M_Y)\Lambda(sM_X+M_Y)^T.
\]
\end{lemma}
\begin{proof}
We use two results of \cite[Section~4]{Nik2005}, both stated for
$n\ge2\nu$, hence valid for $n=16$, $\nu\le8$. By \cite[Lemma~2(1) and its
proof, p.~7 of arXiv:math/0204258v2]{Nik2005}, for every unit $X$ the
unit vectors $Y\perp X$ with
$\operatorname{Im}\Jac_X\cap\operatorname{Im}\Jac_Y=0$ form an open dense
subset of the unit sphere of $X^\perp$. By \cite[Lemma~3, p.~8 of
arXiv:math/0204258v2]{Nik2005}, for every such orthonormal pair $(X,Y)$
and every $M_X$ with $\Jac_X=M_X\Lambda M_X^T$ there is a unique $M_Y$
with $\Jac_{sX+tY}=(sM_X+tM_Y)\Lambda(sM_X+tM_Y)^T$ for all real $s,t$.
Fix a unit $X$ and an orthonormal eigenframe $M_X$, and put
$M_{cY}=cM_Y$ for $c\ne0$; uniqueness makes this consistent. Write $M_Y=M_XF(Y)+K_XP(Y)$, where $K_X$ is an
orthonormal frame of $\ker\Jac_X$, and
$2\mathcal B(X,Y)=\Jac_{X+Y}-\Jac_X-\Jac_Y$. The mixed coefficient gives
$P(Y)=K_X^T\,2\mathcal B(X,Y)M_X\Lambda^{-1}$, which is linear, of full
column rank on the generic-pair locus since the images of $\Jac_X$ and
$\Jac_Y$ meet only in $0$. The lower-upper block of $\Jac_Y$ gives
$P\Lambda F^T=K_X^T\Jac_YM_X$, and the rational left inverse
$(P^TP)^{-1}P^T$ shows that $F$, hence $M_Y$, is rational homogeneous
of degree one. The two-plane identities hold rationally by continuation,
and defining $M_{sX+Y}=sM_X+M_Y$ gives the required coherent factor.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:extreme}}

\begin{proof}
Shift the extreme eigenvalue of multiplicity seven or eight to zero; then
$\nu=7$ or $8$ and $\Lambda$ is definite. Use
Lemma~\ref{lem:rationalpartner} with coordinates
$Y=(y_1,\ldots,y_{15})$ on $X^\perp$, and put
$\mathbb F=\R(y_1,\ldots,y_{15})$, $d=\sum_iy_i^2$, $G(s)=s^2I+s\Phi_1+\Phi_0$, where
$\Phi_1=M_X^TM_Y+M_Y^TM_X$ and $\Phi_0=M_Y^TM_Y$ have entries in
$\mathbb F$; thus $G(s)=\Phi(sX+Y)$ is the full Gram of
Proposition~\ref{prop:gramconditional}. Equality
of the nonzero Jacobi spectra gives
\begin{equation}\label{eq:spectralpencil}
 \det(tI-\Lambda G(s))=\prod_{i=1}^{\nu}\bigl(t-(s^2+d)\mu_i\bigr)
 \quad\text{in }\mathbb F[s,t],
\end{equation}
where the $\mu_i$ are the nonzero eigenvalues with multiplicities.

Let $\mathbb E=\mathbb F(\alpha)$ with $\alpha^2=-d$; as $\mathbb F$ is formally real,
$[\mathbb E:\mathbb F]=2$, and $\mathbb E$ is the fraction field of
$\R[s,y_1,\ldots,y_{15}]/(s^2+y_1^2+\cdots+y_{15}^2)$. By
\cite[Lemma~3.11 and its proof, p.~398]{Nik2006}, a sum of at most
eight squares in $\mathbb E$ vanishes only when every term vanishes, so every
constant definite real quadratic form of dimension at most eight is
anisotropic over $\mathbb E$. At $s=\alpha$, \eqref{eq:spectralpencil} shows
that $N=\Lambda G(\alpha)$ is nilpotent, and it is self-adjoint for the
anisotropic form $\langle v,w\rangle_{\Lambda^{-1}}=v^T\Lambda^{-1}w$,
since $\Lambda^{-1}N=G(\alpha)$ is symmetric. Such an $N$ is zero: if its
nilpotency index were $e\ge2$, then $w=N^{e-1}v\ne0$ for some $v$ and
$\langle w,w\rangle_{\Lambda^{-1}}=\langle v,N^{2e-2}v\rangle_{\Lambda^{-1}}=0$,
contradicting anisotropy. As
$\Lambda$ is invertible, $\Phi_0-dI+\alpha\Phi_1=0$, and the independence of
$1,\alpha$ over $\mathbb F$ gives $\Phi_1=0$ and $\Phi_0=dI$. So the full Gram is
$G(s)=(s^2+d)I$, polynomial on $\R^{16}$, and
Proposition~\ref{prop:gramconditional}(2) makes $R$ Clifford (there are
at least three reduced eigenvalues).
\end{proof}

\section{The coherent factor and its transpose pencil}
\label{sec:coherent-transpose}

By Proposition~\ref{prop:gramconditional}(1), a coherent factor without
poles makes the tensor Clifford (Lemma~\ref{lem:cp-pole-free}). The poles are therefore the only
obstruction, and this section prepares their study.

In this section, in Section~\ref{sec:m03-closed-kernels} and in
Appendices~\ref{app:poles}--\ref{app:alignment}, $R$ is an
Osserman algebraic curvature tensor on $\R^{16}$ with a reduced
eigenvalue $\mu$ of multiplicity seven or eight that is neither the
smallest nor the largest reduced eigenvalue (the extreme case is
Theorem~\ref{thm:extreme}). Shift $\mu$ to zero; the shifted Jacobi
operators then have rank $\nu\in\{7,8\}$; put $k=16-\nu$. Let $\Lambda$ be
the diagonal matrix of the nonzero eigenvalues, with multiplicities; it
is indefinite because $\mu$ is neither the smallest nor the largest
reduced eigenvalue. Put $H=\Lambda^{-1}$ and
$\mathcal B(X,Y)=\tfrac12(\Jac_{X+Y}-\Jac_X-\Jac_Y)$. For a real unit
anchor $X$ choose orthonormal frames
$M_X:\R^\nu\to E_X=\operatorname{Im}\Jac_X$ and
$K_X:\R^k\to\ker\Jac_X$, with $\Jac_X=M_X\Lambda M_X^T$. A
\emph{regular anchor} is a point of the nonempty Euclidean-open set
$U_0$ constructed in Section~\ref{sec:assembly}: the generic-pair
construction below applies there, and $U_0$ avoids the proper algebraic
exceptional loci named in the appendices.
Section~\ref{sec:assembly} partitions $U_0$ into finitely many
semialgebraic sets $\mathcal U_j$ on which all pole invariants are
constant (Lemma~\ref{lem:asm-partition}); we call them \emph{branches}.
It also lists the cases, (L1)--(L8), and names the results that settle
them; a first reading may start there.

\subsection{Construction and normalization}

Take $X$ in the nonempty open set of anchors where the generic-pair
construction of Lemma~\ref{lem:rationalpartner} applies (only the
two-plane result of \cite[Section~4]{Nik2005} is used, not its
three-plane construction, whose dimension hypothesis fails here). As in
that proof, $M_Y=M_XF(Y)+K_XP(Y)$ with
\begin{equation}\label{eq:cp-lower}
 P(Y)=K_X^T\,2\mathcal B(X,Y)M_X\Lambda^{-1}
\end{equation}
linear, $F$ rational and homogeneous of degree one, and the block
identities
\begin{align}
 F\Lambda+\Lambda F^T&=M_X^T\,2\mathcal B(X,Y)M_X,\label{eq:cp-mixed}\\
 P\Lambda F^T&=K_X^T\Jac_Y M_X,\label{eq:cp-cross}\\
 F\Lambda F^T&=M_X^T\Jac_Y M_X,\qquad
 P\Lambda P^T=K_X^T\Jac_Y K_X\label{eq:cp-diagonal}
\end{align}
hold as rational identities; $P$, which we call the \emph{lower pencil},
is injective for generic $Y$. Thus
\begin{equation}\label{eq:cp-global-factor}
 M_{sX+Y}=sM_X+M_XF(Y)+K_XP(Y),\qquad
 \Jac_{sX+Y}=M_{sX+Y}\Lambda M_{sX+Y}^T.
\end{equation}

\begin{lemma}\label{lem:cp-pole-free}
If $F$ has no pole along any complex hypersurface in $X^\perp$, then
\eqref{eq:cp-global-factor} is a global linear factor, and the tensor
is Clifford.
\end{lemma}
\begin{proof}
In the polynomial ring on $X^\perp$, a rational function with no
divisorial pole is polynomial; by homogeneity $F$ is linear, and
\eqref{eq:cp-global-factor} is a polynomial identity in all sixteen
variables. Its factor is injective at every nonzero real vector, as the
Jacobi operator has rank $\nu$, so
Proposition~\ref{prop:gramconditional}(1) applies.
\end{proof}

\subsection{Kernel directions give Jacobi factors}

Extend $P$ linearly to $V=\R^{16}$ by $P(X)=0$. For $g\in\R^k$ define
$N_g:\R^\nu\to V$ by
\begin{equation}\label{eq:cp-N}
 N_g^T Y=P(Y)^Tg\qquad(Y\in V),
\end{equation}
linear in $g$, and for $a\in\R^\nu$ define the \emph{transpose pencil}
$B(a):\R^k\to V$ by $B(a)g=N_ga$.

\begin{lemma}\label{lem:cp-L20}
For every real $g$,
\begin{equation}\label{eq:cp-kernel-factor}
 \Jac_{K_Xg}=N_g\Lambda N_g^T.
\end{equation}
If $g\ne0$, then $N_g$ is injective. If $a\ne0$ is real, then $B(a)$ is
injective; equivalently $Y\mapsto P(Y)a$ is onto $\R^k$. There are no
nonzero fixed real coefficient space $U$ and proper fixed real subspace
$T\subset\R^k$ with $P(Y)U\subset T$ for all $Y$.
\end{lemma}
\begin{proof}
For $z=K_Xg$ and $v=sX+Y$ with $Y\perp X$, the relations $M_X^Tz=0$
and $P(X)=0$ give $M_v^Tz=P(Y)^Tg=N_g^Tv$ for every real $s$. So the
coherent factor and the symmetry
$\langle\Jac_vz,z\rangle=\langle\Jac_zv,v\rangle$ give
\[
 \langle\Jac_zv,v\rangle=(N_g^Tv)^T\Lambda(N_g^Tv)\qquad(v\in\R^{16});
\]
polarizing in $v$ proves \eqref{eq:cp-kernel-factor}. Its left side has
rank $\nu$ for real $g\ne0$, so $N_g$ is injective, and $N_ga=0$ with
$a\ne0$ forces $g=0$; transposition gives surjectivity. Finally, for
nonzero $g\perp T$ the containment would make $N_g$ vanish on $U$.
\end{proof}

Let $g_X$ be the unit vector with $K_Xg_X=X$. Then
\begin{equation}\label{eq:cp-radial-skew}
 B(a)g_X=-M_Xa,\qquad K_X^TB(a)\text{ is skew-symmetric},
 \qquad\operatorname{Im}B(a)\subset X^\perp.
\end{equation}
Indeed, injectivity of the coherent factor and $\Jac_zz=0$ give
$M_z^Tz=0$; the coefficient of $s$ for $z=sX+Y$ gives
$P(Y)^Tg_X=-M_X^TY$, the first identity. The last follows from
$P(X)=0$. For the middle one, \eqref{eq:cp-kernel-factor} and
$\Jac_{K_Xg}K_Xg=0$ give $N_g^TK_Xg=0$, so
$\langle g,K_X^TB(a)g\rangle=0$ for all real $g,a$; polarize in $g$.
We call the first identity in \eqref{eq:cp-radial-skew}, in either form,
the \emph{radial identity}; $B(a)g_X=-M_Xa$ is the \emph{radial column}
and $g_X^TP(Y)=-Y^TM_X$ the \emph{radial row}.
For $\nu=8$ (so $k=\nu$) we say that the transpose pencil is
\emph{aligned} at $X$ if
$\operatorname{Im}B(a)=E_X$ for every real $a\ne0$.

\begin{lemma}\label{lem:cp-complex-ranks}
For every nonzero complex coefficient $a$, the kernel of $B(a)$ is
totally isotropic in $\mathbb C^k$ for the standard bilinear form, and
$s(a)=\rank B(a)$ satisfies $s(a)\ge\lceil k/2\rceil$ and
$\rank(B(a)B(a)^T)=2s(a)-k$.
\end{lemma}
\begin{proof}
If $0\ne g\in\ker B(a)$ with $g^Tg\ne0$, the Osserman characteristic and
minimal-polynomial identities, continued to complex $g$, make
$\Jac_{K_Xg}$ diagonalizable of rank $\nu$, so by
\eqref{eq:cp-kernel-factor}, continued polynomially in $g$, $N_g$ has
rank $\nu$, contrary to $N_ga=0$.
So $L=\ker B(a)$ consists of null vectors, is totally isotropic by
polarization, and has dimension at most $\lfloor k/2\rfloor$. As
$\operatorname{Im}B(a)^T=L^\perp\supset L$, the image of $B(a)B(a)^T$
has dimension $\dim L^\perp-\dim L=2s(a)-k$.
\end{proof}

\subsection{The local pole budget}

Put $F_0=M_X^T\mathcal B(X,Y)M_X\Lambda^{-1}$, linear in $Y$, and $\Omega=(F-F_0)\Lambda$, a
skew-symmetric matrix, homogeneous of degree one. Since
$\Omega$ is skew and $\Lambda$ symmetric,
$P\Omega=-P\Omega^T=-P\Lambda F^T+P\Lambda F_0^T$, which is polynomial by
\eqref{eq:cp-cross}, as $P$ and $F_0$ are linear;
and, as $F=F_0+\Omega H$ and $H\Lambda=I$, the first identity in
\eqref{eq:cp-diagonal} makes
$\Omega H\Omega^T+\Omega F_0^T+F_0\Omega^T=F\Lambda F^T-F_0\Lambda F_0^T$
polynomial; so the negative-order terms of $\Omega H\Omega^T$ are
cancelled only by terms whose pole order is at most that of $\Omega$.

\begin{lemma}\label{lem:cp-dvr-budget}
Let $f$ be an irreducible polynomial, real or complex, defining a pole of $\Omega$ of
order $d>0$. Every maximal $\nu$-minor of $P$ is divisible by $f^{2d}$;
if $d=1$ and the residue has rank $r$, every such minor is divisible by
$f^r$. Let the \emph{reduced common denominator} $D$ of $\Omega$ be the
least common multiple of the denominators of its entries, each entry
written in lowest terms; a pole of order $d$ along $f$ contributes $f^d$,
so $D$ need not be squarefree. Then $D^2$ divides every maximal minor of
$P$, and $2\deg D\le\nu$.
\end{lemma}
\begin{proof}
Localize the polynomial ring at $(f)$, a discrete valuation ring with
uniformizer $\pi=f$. An alternating matrix over its fraction field is
unimodularly congruent to two-by-two blocks
$a_j\left[\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right]$ and a
zero block (pivot on an entry of least valuation and clear its two rows
and columns; all coefficients are integral). Let the negative block
valuations be $-d_j$. As $P\Omega$ is integral, the corresponding two
columns of the transformed $P$ are divisible by $\pi^{d_j}$, so every
maximal minor has valuation at least $2\sum_jd_j\ge2d$, since the largest
$d_j$ is the pole order $d$. At a simple
pole the residue rank is twice the number of negative blocks. Unimodular
column changes preserve the maximal-minor ideal, and distinct
irreducible factors multiply, which gives the claim for $D$. Some
maximal minor is nonzero, of degree $\nu$, since $P$ is generically
injective.
\end{proof}

If $\Omega$ has a pole of order $d>0$ along an irreducible $f$, call
$W=(f^d\Omega)\bmod f$, a matrix over the residue field of $(f)$, the
\emph{leading Laurent coefficient} of $\Omega$ at $f$. The leading terms
of the same identities give, over the residue field,
\begin{equation}\label{eq:cp-residue}
 PW=0,\qquad W^T=-W,\qquad WHW^T=0;
\end{equation}
the last because the order-$2d$ term of the upper-block identity has no
other possible cancellation. So the rank of $W$ is even and its image
is $H$-isotropic. For $\nu=8$ the budget reads $D^2\mid\det P$ and
$\deg D\le4$.

\section{From aligned images to a Clifford structure}
\label{sec:m03-closed-kernels}

Suppose that $\Lambda$ is nonscalar and that the transpose pencil is
aligned at every anchor of a nonempty open set. The two lemmas of this
section and Proposition~\ref{prop:gramconditional}(2) then show that $R$
is Clifford.

Throughout this section $\Jac_x$ is the Jacobi family of a shifted
Osserman algebraic curvature tensor of rank eight on $V=\R^{16}$,
$q(x)=\langle x,x\rangle$, polynomial identities are extended complex
linearly, and the distinct nonzero reduced eigenvalues are
$\lambda_1q(x),\ldots,\lambda_mq(x)$. For a real anchor $x\ne0$ put
$E_x=\operatorname{Im}\Jac_x$ and $\mathcal K_x=\ker\Jac_x$. At a regular real
unit anchor $e$ (written $X$ in the other sections), in orthonormal image and kernel frames $M_e,K_e$, the
coherent factor at $z=te+Y$, $Y\perp e$, is
\begin{equation}\label{eq:m03-partner}
 M_z=\begin{bmatrix}tI+F(Y)\\P(Y)\end{bmatrix},\qquad
 \Jac_z=M_z\Lambda M_z^T,
\end{equation}
with $\Lambda$ invertible constant diagonal, $F$ rational, and $P$ a
generically invertible linear $8\times8$ matrix.

\begin{lemma}[Closed-kernel criterion]\label{lem:m03-closed-kernel}
Suppose that, on a nonempty Euclidean-open set of real anchors $x$,
\begin{equation}\label{eq:m03-ck}
 \Jac_y z=0\qquad\text{for every }y,z\in\mathcal K_x.
\end{equation}
Then $\Jac_x^2=0$ for every complex $x$ with $q(x)=0$, and at every
regular real anchor $e$ the full coherent-partner Gram matrix is radial:
$M_{te+Y}^TM_{te+Y}=(t^2+q(Y))I$ as a rational identity.
\end{lemma}

\begin{proof}
Over $\mathbb C(Y)$ adjoin $\alpha$ with $\alpha^2=-q(Y)$; as $q(Y)$ has
rank fifteen it is not a square up to sign there. The lower block
$P(Y)$ stays invertible, so $M_{\alpha e+Y}$ is injective and its
transpose surjective, and, $\Lambda$ being invertible,
$\Jac_{\alpha e+Y}=M_{\alpha e+Y}\Lambda M_{\alpha e+Y}^T$ has rank eight. Hence the complex null quadric
contains a dense set of rank-eight Jacobi operators.

Every nine-minor of $\Jac_x$ vanishes identically. On the rank-eight
locus choose a rational kernel basis using a nonzero eight-minor;
substituting linear combinations of it for $y,z$ in \eqref{eq:m03-ck}
gives finitely many rational identities in $x$, which vanish on a
nonempty real open set and hence identically. These minor charts cover
the generic null locus, so \eqref{eq:m03-ck} holds at its generic
complex points.

Fix such a null point $x$ and set $\mathcal K=\ker\Jac_x$, so
$\dim\mathcal K=8$ and
$\Jac_x$ is nilpotent by the Osserman characteristic polynomial. If
$q|_{\mathcal K}\ne0$, choose $y\in\mathcal K$ with $q(y)\ne0$. Then \eqref{eq:m03-ck},
continued above, gives $\Jac_y\mathcal K=0$, and
$\Jac_y\prod_{j=1}^m(\Jac_y-\lambda_jq(y)I)=0$ holds over $\mathbb C$
by continuation; its roots are distinct because $q(y)\ne0$, so $\Jac_y$
is diagonalizable; its characteristic polynomial gives rank eight,
whence $\mathcal K=\ker\Jac_y$. The kernel of a self-adjoint diagonalizable
operator on a nondegenerate bilinear space is nondegenerate, so $\mathcal K$ is
nondegenerate, and self-adjointness of $\Jac_x$ gives
$\operatorname{Im}\Jac_x=\mathcal K^\perp$ with $\Jac_x$ invertible on
$\mathcal K^\perp$, contradicting nilpotency. Therefore $q|_{\mathcal K}=0$; by
polarization $\mathcal K$ is totally isotropic, and $\dim\mathcal K=8$ gives
$\mathcal K=\mathcal K^\perp$, so $\operatorname{Im}\Jac_x=\mathcal K^\perp=\ker\Jac_x$ and
$\Jac_x^2=0$. The null quadric is irreducible, so this extends to all
its points, including those of smaller Jacobi rank.

Put $\Phi(z)=M_z^TM_z$. At $z=\alpha e+Y$,
$0=\Jac_z^2=M_z\Lambda\Phi(z)\Lambda M_z^T$ gives $\Phi(z)=0$ by left and
right inverses. With $\Phi(te+Y)=t^2I+tS(Y)+\Phi(Y)$ this reads
$\alpha S(Y)+\Phi(Y)-q(Y)I=0$, and independence of $1,\alpha$ over
$\mathbb C(Y)$ gives $S=0$ and $\Phi(Y)=q(Y)I$.
\end{proof}

\begin{lemma}\label{rem:m03-scope}
Let $e$ be a real anchor with transpose pencil $B(a)g=N_ga$ as in
\eqref{eq:cp-N}. If $\operatorname{Im}B(a)\subset E_e$ for every real
$a$, then \eqref{eq:m03-ck} holds at $e$.
\end{lemma}
\begin{proof}
By \eqref{eq:cp-kernel-factor}, $\Jac_{K_eg}=N_g\Lambda N_g^T$, and
$\operatorname{Im}N_g\subset E_e$ by hypothesis, so $\Jac_{K_eg}$ annihilates
$E_e^\perp=\mathcal K_e$ for every $g$.
\end{proof}

\providecommand{\C}{\mathbb C}
\section{Assembly of the proof of Theorem~A}\label{sec:assembly}

\subsection{The anchor set and the pole alternative}

Fix $R$ as in Theorem~\ref{thm:conjA}. If $R$ has two reduced
eigenvalues, Theorem~\ref{thm:A} applies. Theorems~\ref{thm:A},
\ref{thm:D} and~\ref{thm:E} classify twenty of the thirty-six multiplicity patterns on $\R^{16}$ that
contain a multiplicity $7$ or $8$ (the two-eigenvalue pattern
$(8,7)$ and nineteen with three or more eigenvalues), leaving exactly
sixteen:
\[
 \begin{gathered}
 (8,4,3),\ (8,3,3,1),\ (8,3,2,2),\ (8,3,2,1,1),\ (8,3,1^4);\\
 (7,5,3),\ (7,4,4),\ (7,4,3,1),\ (7,4,2,2),\ (7,4,2,1,1),\ (7,4,1^4),\\
 (7,3,3,2),\ (7,3,3,1,1),\ (7,3,2,2,1),\ (7,3,2,1^3),\ (7,3,1^5).
 \end{gathered}
\]
Shift the eigenvalue of multiplicity $8$ or $7$ to zero. The shifted family
has constant rank $\nu=7$ or $\nu=8$ on $\R^{16}\setminus0$, and its
nonzero spectral matrix $\Lambda$ is nonscalar. If $\Lambda$ is
definite, Theorem~\ref{thm:extreme} shows that $R$ is Clifford; from
now on $\Lambda$ is indefinite.

The construction of Lemma~\ref{lem:rationalpartner} applies at an anchor
$x$ whenever the generic-pair conditions of \cite[Section~4,
Lemmas~2(1) and~3, pp.~7--9 of arXiv:math/0204258v2]{Nik2005} hold for
$(x,y)$ with $y$ in a dense subset of $x^\perp$; the condition
$\operatorname{Im}\Jac_x\cap\operatorname{Im}\Jac_y=0$ is the
nonvanishing of the sum of squares of the $2\nu$-minors of the
$16\times32$ matrix $[\Jac_x\ \Jac_y]$, that is,
$\rank[\Jac_x\ \Jac_y]=2\nu$, a polynomial condition $g(x,y)\ne0$. Substituting
$y=(\norm{x}^2I-xx^T)z$ and expanding in $z$, the anchors at which
$g(x,\cdot)$ vanishes identically form a real algebraic set, proper
because a good generic pair exists. Remove it, together with the
proper algebraic exceptional loci used in the appendices: the
non-generic anchors of Lemma~\ref{lem:rp-generic-triples} and
Propositions~\ref{prop:rp-denominator-types}
and~\ref{prop:rp-intrinsic-denominator} (a semialgebraic set of
dimension less than sixteen, hence inside a proper algebraic set) and
the loci used for spreading out geometric factors
(Remark~\ref{rem:asm-galois}). The result is a nonempty Euclidean-open
cone $U_0\subset\R^{16}\setminus0$; its points are the \emph{regular
anchors} of Section~\ref{sec:coherent-transpose} (the construction at
$x$ is understood after normalizing to $x/\norm x$). For $x\in U_0$ we
write $F_x$ for the rational upper block and $P_x$ for the linear lower
block, of size $(16-\nu)\times\nu$.

By Lemma~\ref{lem:cp-pole-free}, if $F_x$ has no pole for one
$x\in U_0$, then $R$ is Clifford. So we may assume that $F_x$ has a pole
for every $x\in U_0$; the rest of the proof shows that this again leads
to a Clifford tensor.

\subsection{A finite semialgebraic case partition}\label{sec:pole-invariants}

At each $x\in U_0$ the pole data of $F_x$ consist of finitely many
discrete invariants: the real factorization type of the reduced
denominator and its pole orders; the ranks of the skew residues; the
real residue support $d$; the residue-variety dimension $\alpha$ and the
generic transpose rank $s$; the number, degrees and dimensions of the
complex spans of the residue images; the relative multiplicities of the
coefficient pencil and the signatures involved; and whether the
transpose Gram vanishes on the singular stratum. For a simple
pole with residue $W$, the real support is the smallest real subspace of
$\R^\nu$ whose complexification contains the images of $W$, and $d$ is its
dimension. The residue
image of a complex pole component is the closure in $\mathbb P^{\nu-1}$
of the union of the projective spaces $\mathbb P(\operatorname{Im}W)$ over the component;
$\alpha$ is its dimension, and $s$ is the generic rank of $B(a)$ on it
(Appendix~\ref{sec:si-support-incidence}). The transpose Gram matrix is
$G(a)=B(a)B(a)^T$, and $h(a)=a^THa$ is the coefficient form. For residue
images of type $(\alpha,s)=(5,5)$ we compare $h$ with a positive definite form $q$
(Appendices~\ref{sec:db} and~\ref{sec:positive-factorial}); the relative
multiplicities are those of the eigenvalues of $h$ relative to $q$. The
singular strata are defined in Appendix~\ref{sec:sie-extraction} and, as
$\Sigma$, in Appendix~\ref{sec:m6-preliminary}. The invariants do not depend on
the choice of orthonormal eigenframes at $x$: two choices differ by
constant orthogonal block transformations commuting with $\Lambda$,
which preserve every rank, dimension, support, degree and image
inclusion.

\begin{lemma}[Real-open branch]\label{lem:asm-partition}
There is a finite partition $U_0=\mathcal U_1\sqcup\cdots\sqcup\mathcal U_N$ into
semialgebraic sets on each of which every invariant above is constant.
At least one $\mathcal U_j$ has nonempty Euclidean interior.
\end{lemma}

\noindent Lemma~\ref{lem:asm-partition} is proved in
Appendix~\ref{sec:partition-proof}. The branches need not be Zariski open, and signature
boundaries may form lower-dimensional strata; the proof of
Theorem~\ref{thm:conjA} never uses them.

\subsection{The cases of the partition}

Every branch is covered by one of the results below. Each either
classifies $R$ directly, contradicts the branch, or gives \emph{full
transpose alignment} throughout the real-open region of the branch: the
full transpose pencil has image $E_x=\operatorname{Im}\Jac_x$ for every
real coefficient $a\ne0$, at every anchor $x$ of the region.

In rank seven there are no poles (L1). In rank eight, we first reduce
every pole to a simple one with residue rank two and full real support
(L2)--(L4). In the remaining cases (L5)--(L8) the matrix $G(a)$
has rank zero or two on the residue images, although it has rank eight at
nonzero real points. This leaves few possibilities for its quadratic
entries, and degree bounds and positivity at real points then exclude the
pole or give alignment.
\begin{enumerate}[label=(L\arabic*),leftmargin=*]
\item $\nu=7$: there is no pole at any anchor
 (Proposition~\ref{prop:nu7-no-poles}).
\item $\nu=8$, pole orders. The reduced denominator $D$ satisfies
 $D^2\mid\det P_x$ and has no real linear or odd-degree factor, so it is
 a quadratic $Q$, its square, a product $Q_1Q_2$ of distinct quadratics,
 or a real-irreducible quartic $f$
 (Proposition~\ref{prop:rp-denominator-types}). Double quadratic poles
 are excluded (Proposition~\ref{prop:dq-exclusion}), as is a simple
 quadratic pole with residue rank four
 (Proposition~\ref{prop:sr4-exclusion}). A quartic residue has rank two
 by Lemma~\ref{lem:cp-dvr-budget}, and for $Q_1Q_2$ the same lemma,
 $Q_1^{r_1}Q_2^{r_2}\mid\det P_x$, gives $r_1=r_2=2$. So every remaining
 pole is simple, with residue rank two.
\item Proper real support $d\le7$. For a quadratic component, $Q^2$
 divides the maximal $d$-minors, so $d\ge4$; $d=4,5$ are excluded
 componentwise (Lemma~\ref{lem:si-small-support}). For a sole
 quadratic, $d=6$ is excluded by Proposition~\ref{prop:ps-six-exclusion},
 and both $d=7$ alternatives, $s=4$ and $s=5$, by
 Proposition~\ref{prop:ps-seven-sole}. For two quadratics, a component
 with $d=6$ is excluded by Proposition~\ref{prop:ps-six-exclusion}, and
 $d=7$ by Proposition~\ref{prop:ps-two-seven}. A real-irreducible
 quartic pole always has $d=8$ (Lemma~\ref{lem:si-quartic-support}).
\item Full support. Lemma~\ref{lem:si-incidence} gives $4\le s\le\alpha\le5$; the pair
 $(\alpha,s)=(5,4)$ gives full transpose alignment
 (Proposition~\ref{prop:si-five-four}). In the remaining cases
 $\alpha=s$, and
 Lemma~\ref{lem:si-saturated-fibres} makes distinct pole components
 have distinct residue images.
\item Two quadratic poles. Proposition~\ref{prop:aq-two-structure}
 leaves two geometric quadratics or four geometric lines in one Galois
 orbit, so all geometric components have one type $(\alpha,s)$
 (Remark~\ref{rem:asm-galois}). Type $(5,5)$ is excluded by the divisor
 budget (Proposition~\ref{prop:db-twoQ}), and type $(4,4)$ is aligned by
 Proposition~\ref{prop:u4-degree-budget}, whose hypotheses hold by
 Remark~\ref{rem:r4-generic-finish}.
\item A single real pole of type $(4,4)$. By Remark~\ref{rem:r4-generic-finish},
 $G$ vanishes on every image of type $(4,4)$, and full real support gives
 full complex span. A real geometrically integral image
 of full span has degree $4$, $6$ or $8$, and each is treated in
 Proposition~\ref{prop:r4-real-image}. A conjugate pair of images
 aligns (Proposition~\ref{prop:u4-conjugate-pair}).
\item A single real pole of type $(5,5)$ with one real integral image
 $V(h,q)$, where $q$ is positive and the maximal relative multiplicity of
 the pencil $(h,q)$ is at most five (Propositions~\ref{prop:db-single}
 and~\ref{prop:pf-positive-model}). The maximal multiplicity is at most
 three (Propositions~\ref{prop:pf-factorial-cone}
 and~\ref{prop:pf-factorial-normal-form}), four
 (Propositions~\ref{prop:zs-vanishing} and~\ref{prop:sie-extraction},
 using Lemmas~\ref{lem:sie-four} and~\ref{lem:sie-four-four}), or five
 (Propositions~\ref{prop:zs-vanishing} and~\ref{prop:sie-extraction},
 using Lemma~\ref{lem:sie-five}). The
 normal forms produced there align: unbalanced forms by
 Proposition~\ref{prop:zs-unbalanced}, balanced forms by
 Proposition~\ref{prop:balanced-spectral-applications}, which covers
 every relative multiplicity at most five; the extraction uses
 Lemma~\ref{lem:cl-c},
 Proposition~\ref{prop:zs-vanishing} and Lemma~\ref{lem:sie-node}.
\item A single real pole of type $(5,5)$ with a conjugate pair of images
 $V(h,\ell)$, $V(h,\overline\ell)$ (Proposition~\ref{prop:db-single},
 Lemma~\ref{lem:db-definite} and Proposition~\ref{prop:db-positive-model}).
 A transpose Gram vanishing on $\Sigma=V(h,\ell)\cap V(h,\overline\ell)$ gives
 alignment (Proposition~\ref{prop:m6-zero-intersection}), and so does a
 constant column (Proposition~\ref{prop:m6-constant-column}, using
 Lemma~\ref{lem:m03-ten-space}). Otherwise
 Proposition~\ref{prop:m6-linear-extraction} supplies complex linear
 columns, and Proposition~\ref{prop:cg-real-gluing} gives a global real
 balanced form, which aligns by
 Proposition~\ref{prop:balanced-spectral-applications}.
\end{enumerate}
The list is exhaustive. Items (L2)--(L4) reduce every pole at $\nu=8$
to simple poles with rank-two residues, full real support, and type
$(\alpha,s)=(4,4)$ or $(5,5)$. The denominator has one real pole
component ($Q$ or $f$) or two ($Q_1Q_2$), the latter being (L5). A
single real pole component is geometrically irreducible or splits over
$\C$ into one conjugate pair, so it has one geometrically integral real
image or a conjugate pair of images; the two conjugate components of a
split real pole have the same $(\alpha,s)$, since $B$ is real. With the
two types this gives four alternatives: the two of (L6), and (L7) and
(L8); in (L7)
the maximal relative multiplicity takes one of the three listed values.

\subsection{Proof of Theorem~\ref{thm:conjA}}

\begin{proof}
By the reductions above we may assume that $\Lambda$ is indefinite.
Suppose that $R$ is not Clifford. Then $F_x$ has a pole at every
$x\in U_0$, and $\nu=8$ by (L1); the cases that conclude ``Clifford''
now give contradictions. By Lemma~\ref{lem:asm-partition} some branch
$\mathcal U_j$ contains a nonempty open set $\mathcal U'$ of anchors. If the result of
(L1)--(L8) covering $\mathcal U_j$ shows that $R$ is Clifford, or that no
anchor has the invariants of $\mathcal U_j$, we have a contradiction.
Otherwise it gives full transpose alignment: at every $x\in\mathcal U'$
the full transpose pencil has image $E_x$ for every real $a\ne0$. By
Lemma~\ref{rem:m03-scope}, this gives $\Jac_y z=0$ for all
$y,z\in\ker\Jac_x$, $x\in\mathcal U'$. Lemma~\ref{lem:m03-closed-kernel} applies
on the open set $\mathcal U'$ and makes the full Gram matrix of the coherent
partner radial, hence polynomial. Since $\Lambda$ is nonscalar,
Proposition~\ref{prop:gramconditional}(2) shows that $R$ is Clifford, a
contradiction.
\end{proof}

\begin{appendices}

\section{Proofs of Theorem~\ref{thm:E} and Lemma~\ref{lem:gramrigidity}}\label{app:patterns}
\subsection{Restoring a rank-one term}

The proofs of Theorems~\ref{thm:D} and~\ref{thm:E} use a lemma of
Nikolayevsky: if $R$ is Osserman, $J$ is orthogonal and skew, $c\ne0$,
and $R-cR_J$ is Osserman and Clifford, then $R$ is Clifford. Here $R_J$
is the tensor of Section~\ref{sec:threeroot} with Jacobi family
$(Jx)(Jx)^T$.

\begin{remark}\label{rem:lemma32-cl8}
We recall the proof of \cite[Lemma~3.2(1), pp.~383--384]{Nik2006} in the
form used here. The proof in \cite{Nik2006} shifts the eigenvalue of
largest multiplicity of $R-cR_J$ to zero; the version below shifts
instead the base constant $\lambda_0$ of a Clifford structure of
$R-cR_J$. The two choices differ only when $\nu=8$ and another
eigenvalue also has multiplicity at least seven, that is, at an endpoint
of type \eqref{eq:Cl8} or at the pattern $(7,7,1)$. Indeed, with the
generators of zero coefficient dropped, $\lambda_0$ has multiplicity
$15-\nu$; for $\nu\le7$ it is the unique eigenvalue of largest
multiplicity, for $\nu=8$ it has multiplicity seven, and at $(7,7,1)$
every Clifford structure has $\nu=8$. Let
$\Jac_x(R-cR_J)=\lambda_0\Pi(x)+\sum_{\alpha=1}^{\nu}\mu_\alpha(J_\alpha x)(J_\alpha x)^T$
with $\mu_\alpha\ne0$; subtracting $\lambda_0R_1$ from $R$ we may take
$\lambda_0=0$. Let $\lambda_1,\ldots,\lambda_p$ be the distinct values of
the $\mu_\alpha$, and $\lambda_0=0$. For unit $x$ the eigenspaces of
$\Jac_x(R-cR_J)$ on $x^\perp$ are
$E_i(x)=\Span\{J_\alpha x:\mu_\alpha=\lambda_i\}$ for $i\ge1$ and
$E_0(x)=x^\perp\cap\bigl(\sum_\alpha\R J_\alpha x\bigr)^\perp$; let $\pi_i$
be the orthogonal projections onto them. As
$\Jac_x(R)=\Jac_x(R-cR_J)+c(Jx)(Jx)^T$ and $Jx\perp x$,
\[
 \frac{\det\bigl(tI-\Jac_x(R)\bigr)}{\det\bigl(tI-\Jac_x(R-cR_J)\bigr)}
 =1-c\sum_{i=0}^{p}\frac{\norm{\pi_i(Jx)}^2}{t-\lambda_i}
\]
on $x^\perp$, so, both tensors being Osserman, partial fractions make
each $\norm{\pi_i(Jx)}=c_i$ constant on the unit sphere. For $i\ge1$,
$\sum_{\mu_\alpha=\lambda_i}\ip{J_\alpha x}{Jx}^2=c_i^2\norm x^4$ is a sum of
at most eight squares divisible by $\norm x^2$, so by
\cite[Lemma~3.11]{Nik2006} each $\ip{J_\alpha x}{Jx}$ (a quadratic form) is
a constant multiple of $\norm x^2$; after an orthogonal change of the
$J_\alpha$ with $\mu_\alpha=\lambda_i$ we get $\pi_i(Jx)=c_iJ^{(i)}x$ for
one of them, $J^{(i)}$. Then
$J_{\nu+1}x:=\pi_0(Jx)=Jx-\sum_{i\ge1}c_iJ^{(i)}x$ is linear and skew,
anticommutes with every $J_\alpha$ (as $J_{\nu+1}x\perp J_\alpha x$), and
$\norm{J_{\nu+1}x}^2=c_0^2\norm x^2$ with $c_0^2=1-\sum_{i\ge1}c_i^2$. If
$\nu=8$, then $c_0=0$: otherwise $c_0^{-1}J_9$ would be a ninth orthogonal
complex structure on $\R^{16}$ anticommuting with $J_1,\ldots,J_8$, and
$\R^{16}$ carries at most eight (Hurwitz--Radon). Finally, write
$Jx=\sum_{i\ge1}c_iJ^{(i)}x+c_0\bigl(c_0^{-1}J_{\nu+1}x\bigr)$, omitting the
last term if $c_0=0$. An orthogonal change of $J^{(1)},\ldots,J^{(p)}$ (and
of $c_0^{-1}J_{\nu+1}$ if $c_0\ne0$) that diagonalizes
$\operatorname{diag}(\lambda_1,\ldots,\lambda_p,0)+c\,\gamma\gamma^T$,
$\gamma=(c_1,\ldots,c_p,c_0)^T$ (without the last row and column if
$c_0=0$), gives a Clifford structure for $R$.
\end{remark}

\subsection{Constant projections onto Cayley eigenspaces}

\begin{lemma}\label{lem:constantprojection}
Let $E(x),N(x)$ be the two Cayley distributions of
Lemma~\ref{lem:nofield}. If a skew-symmetric linear map $K$ satisfies
$\norm{\pi_{N(x)}Kx}^2=c\norm x^2$ for all $x\ne0$ and a constant $c$,
then $K=0$. In particular an orthogonal skew map cannot have constant
normalized projection lengths onto the two Cayley eigenspaces.
\end{lemma}
\begin{proof}
Use the symmetric Clifford system of Section~\ref{sec:Cayley},
written here $H_0,\ldots,H_8$ (there $S_0,\ldots,S_8$), and put $q=\norm x^2$,
$h_i(x)=\ip{H_ix}x$, $a_i(x)=\ip{H_ix}{Kx}$. The Clifford relations give
$\ip{H_ix}{H_jx}=\delta_{ij}q$. The identity
$\sum_i(H_ix)(H_ix)^T=Z_x=xx^T+qI-Q(x)$ of Section~\ref{sec:Cayley} (with
$H_i=S_i$) and $Q(x)=q\,\pi_{L(x)}$ (Section~\ref{sec:quartic}), with
$x\in L(x)$, give $\sum_i(H_ix)(H_ix)^T=xx^T+q\,\pi_{N(x)}=q\,\pi_{\R x+N(x)}$.
So the nine orthogonal vectors $H_ix$, of norm $\sqrt q$, span
$\R x+N(x)$, and, $K$ being skew,
$\sum_i a_i^2=cq^2$ and $\sum_i h_i^2=q^2$; differentiating the latter
along $Kx$ gives $\sum_i h_ia_i=0$. The matrix of $a_i$ is the
symmetric trace-free $A_i=(H_iK-KH_i)/2$.

If $c>0$, put $H_i(t)=\cos t\,H_i+c^{-1/2}\sin t\,A_i$. Then
$\sum_i\ip{H_i(t)x}x^2=q^2$ for every $t$, and this quadratic map is not
constant on the unit sphere (otherwise $H_i(t)=b_iI$ with $b$ a unit
vector, but all its matrices are trace-free). By
Lemma~\ref{lem:threshold}(c) the $H_i(t)$ form a symmetric Clifford
system, so $\Omega(t)=H_0(t)\cdots H_8(t)$ is a symmetric involution, and
$\tr\Omega(t)$ is continuous and integer-valued, hence constant. But $\Omega(0)=\pm I$ on $\R^{16}$ (as nine is odd, $\Omega(0)$
commutes with every $H_i$, and, by Section~\ref{sec:Cayley}, the products
of the $H_i$ span the symmetric matrices, so a matrix commuting with
every $H_i$ is scalar) and
$\Omega(\pi)=-\Omega(0)$, a contradiction. If $c=0$, then $Kx\in L(x)$,
and skewness gives $Kx\in E(x)$, so $K=0$ by Lemma~\ref{lem:nofield}.
\end{proof}

\subsection{Polynomial tools and a three-column reduction}

From here to the end of the proof of Theorem~\ref{thm:E}, $A(x)$ denotes the Jacobi operator
$\Jac_x$ after one reduced eigenvalue has been shifted to zero (not the
normalized family of Section~\ref{sec:quartic}), $q=\norm x^2$,
$\mathcal O=\R[x_1,\ldots,x_{16}]/(q)$, and
$\pi\colon\R[x_1,\ldots,x_{16}]\to\mathcal O$ is the projection. As $q$
is irreducible, it is a prime element of $\R[x_1,\ldots,x_{16}]$. We use
two results of \cite{Nik2006}: $\mathcal O$ is a UFD
\cite[Theorem~3.1, p.~397]{Nik2006}; and if $q$ divides a sum of at most
eight real polynomial squares, it divides every polynomial being squared
\cite[Lemma~3.11, p.~398]{Nik2006}. A polynomial eigenvector field of a
simple eigenvalue is a \emph{simple eigenfield}. The simple eigenfields
of \cite[Lemma~3.1(1), p.~383]{Nik2006} satisfy
\begin{equation}\label{eq:cubicidentities}
 \ip{P(x)}x=0,\quad \norm{P(x)}^2=q^3,\quad P(P(x))=-q^4x,
\end{equation}
after multiplication by $q$ if they are linear: equation~(7) of that
lemma states them for unit $x$, and homogeneity gives them for all $x$.
We also use
\cite[Lemma~3.5, pp.~388--390]{Nik2006}. It is stated there under the
standing hypothesis of \cite[Subsection~3.1]{Nik2006}, a Jacobi
eigenvalue of multiplicity nine, and for an eigenvector field $P$; its
proof uses neither. We state it in the form used here, with that proof.

\begin{lemma}\label{lem:cubic-gcd}
Let $P\colon\R^{16}\to\R^{16}$ have homogeneous cubic components that
satisfy \eqref{eq:cubicidentities}. If the images in $\mathcal O$ of the sixteen
components of $P$ have a nonunit common divisor, then $P(x)=qJx$ for an
orthogonal skew map $J$.
\end{lemma}

\begin{proof}
We follow \cite[pp.~389--390]{Nik2006}. If every component of $P$ is
divisible by $q$, then $P(x)=qJx$ with $J$ linear, and
\eqref{eq:cubicidentities} gives $\ip{Jx}x=0$ and $\norm{Jx}^2=q$, so
$J$ is skew and orthogonal. Otherwise the common divisor is homogeneous, as a divisor of a nonzero
homogeneous element of the graded domain $\mathcal O$; its degree $r$ is
positive, since the units of $\mathcal O$ are the nonzero constants, and
$r\le3$, since it divides a nonzero cubic. Lifting to
$\R[x_1,\ldots,x_{16}]$, we get $P(x)=\varphi(x)\Psi(x)+qCx$ with $\varphi$ homogeneous
of degree $r$ and not divisible by $q$, the components of $\Psi$
homogeneous of degree $3-r$, and $C$ linear. It suffices to show that
every component of $\Psi$ is divisible by $q$.

If $r=3$, then $\Psi$ is constant and $\varphi\ip \Psi x=-q\ip{Cx}x$. As $q$ is
prime and does not divide $\varphi$, it divides the linear form $\ip \Psi x$, so
$\Psi=0$.

If $r=2$, then $\Psi(x)=Bx$ with $B$ linear. Modulo $q$,
$\norm{P(x)}^2\equiv \varphi(x)^2\norm{Bx}^2$, so $q$ divides $\norm{Bx}^2$,
and $B=cU$ with $U$ orthogonal and $c\ge0$. Since
$\norm{P(x)}^2=q^3$ and $P(x)\equiv \varphi(x)Bx$ modulo $q$, we get
\[
 0\equiv P(P(x))\equiv \varphi(P(x))\,BP(x)\equiv \varphi(x)^3\varphi(Bx)\,B^2x
 \pmod q.
\]
If $c\ne0$, then $B^2$ is invertible, so $q$ divides $\varphi(Bx)$, and the
substitution $x=B^{-1}y$ shows that $c^{-2}\norm y^2$ divides $\varphi(y)$,
which is false. So $c=0$ and $\Psi=0$.

If $r=1$, then $\varphi$ is a nonzero linear form, and $\varphi\ip \Psi x=-q\ip{Cx}x$
shows that $\varphi$ divides $\ip{Cx}x$, say $\ip{Cx}x=\varphi(x)\ip ax$ with
$a\in\R^{16}$. Replacing $C$ by $\tilde Cx=Cx-\varphi(x)a$ and $\Psi$ by
$\tilde \Psi=\Psi+qa$ keeps $P=\varphi\tilde \Psi+q\tilde Cx$ and makes $\tilde C$
skew. Modulo $\varphi$, the identity $\norm{P(x)}^2=q^3$ shows that $\varphi$
divides $q-\norm{\tilde Cx}^2=x^T(I+\tilde C^2)x$. A quadratic form
divisible by a linear form has rank at most two and vanishes at a
nonzero vector of every plane, so it is definite on no plane; as every
eigenvalue of the symmetric matrix $I+\tilde C^2$ has even
multiplicity, $I+\tilde C^2=0$, and $\tilde C$ is orthogonal. The third
identity in \eqref{eq:cubicidentities} now reads
$\varphi(P(x))\tilde \Psi(P(x))=-q^3\varphi(x)\tilde C\tilde \Psi(x)$. On the hyperplane
$\varphi=0$ we have $P(x)=q\tilde Cx$, so $\varphi(\tilde Cx)\tilde \Psi(\tilde Cx)$
vanishes there. Writing $\varphi(x)=\ip fx$, the form
$\varphi(\tilde Cx)=-\ip{\tilde Cf}x$ does not vanish identically on
$f^\perp$, since $\tilde Cf\ne0$ is orthogonal to $f$. Hence $\varphi$ divides
every component of $\tilde \Psi(\tilde Cx)$, and, as $\tilde C^{-1}=-\tilde
C$, we get $\tilde \Psi(x)=\varphi(\tilde Cx)B'x$ with $B'$ linear. Then
$P(x)=\varphi(x)\varphi(\tilde Cx)\,B'x+q\tilde Cx$, where $\varphi(x)\varphi(\tilde Cx)$ is a
quadratic form not divisible by $q$, and the case $r=2$ applies: $B'=0$,
so $\tilde \Psi=0$, and $\Psi=-qa$ is divisible by $q$.
\end{proof}

The three-column step of \cite[pp.~387--389]{Nik2006} reads as
follows. Let $P_1,P_2,P_3$ be mutually orthogonal cubic eigenfields of
squared norm $q^3$ satisfying $\sum_{i=1}^3w_iP_iP_i^T\equiv0$ modulo $q$, with
$w_1,w_2>0>w_3$ (identities of this kind come from the spectral
projectors, as in \eqref{eq:twocolumn} below). After rescaling the columns by
nonzero constants, their images $p_i\in\mathcal O^{16}$ satisfy
\begin{equation}\label{eq:rankoneK}
 p_1p_1^T+p_2p_2^T=p_3p_3^T.
\end{equation}
The right side of \eqref{eq:rankoneK} has rank at most one, so every
$2\times2$ minor of the left side vanishes; by Lagrange's identity its
principal minor in rows and columns $a,b$ is
$(p_{1a}p_{2b}-p_{2a}p_{1b})^2$, so, $\mathcal O$ being a domain, all the
minors $p_{1a}p_{2b}-p_{2a}p_{1b}$ of $[p_1\ p_2]$ vanish. If some $p_i=0$, then $P_i$ is $q$ times a linear
eigenfield. Otherwise unique factorization gives a primitive $v$ with $p_1=u_1v$,
$p_2=u_2v$; then \eqref{eq:rankoneK} gives $p_3=u_3v$ and
$u_1^2+u_2^2=u_3^2$: a nonzero component of $v$ gives a square root of
$u_1^2+u_2^2$ in the fraction field, integral over the integrally closed
ring $\mathcal O$, hence in $\mathcal O$; cross entries fix one sign in
all components. Suppose the negative column comes from a simple
eigenvalue. If $u_3$ is a nonunit, Lemma~\ref{lem:cubic-gcd} makes
$P_3/q$ linear. If $u_3$ is a unit, homogeneity makes $p_1,p_2$ constant
multiples of $p_3$, and a constant combination of the original fields
satisfies
\begin{equation}\label{eq:linearcombination}
 c_1P_1(x)+c_2P_2(x)=qJx,\qquad c_1^2+c_2^2=1,
\end{equation}
with $J$ orthogonal and skew (by norm and tangency). If $P_1,P_2$ have
the same eigenvalue, this is a linear eigenfield. Otherwise $Jx$ has
constant coordinates in their moving orthonormal frame on the unit
sphere, so subtracting $CR_J$, for any constant $C$, leaves an Osserman
tensor.

\subsection{Two simple eigenvalues}\label{subsec:twosimple}

Consider $(M,N,1,1)$ with $(M,N)=(7,6)$ or $(8,5)$. Shift the eigenvalue of multiplicity $M$ to
zero; let $\lambda$ be the eigenvalue of multiplicity $N$ and $\mu,\sigma$ the simple eigenvalues
(distinct and nonzero). By \cite[Lemma~3.1]{Nik2006} there are cubic
normalized eigenfields $P_1,P_2$ (linear ones homogenized by $q$), and
the spectral projectors give
\begin{equation}\label{eq:twocolumn}
 \mu(\mu-\lambda)P_1P_1^T+\sigma(\sigma-\lambda)P_2P_2^T=qA(A-\lambda qI).
\end{equation}
If the two coefficients have the same sign, the sum-of-squares lemma on
the diagonal makes both fields $q$ times linear ones. Moving one simple
eigenvalue into each large eigenvalue gives the pattern $(M+1,N+1)$, that is
$(8,7)$ or $(9,6)$: the first is classified by Theorem~\ref{thm:A},
with Cayley excluded by Lemma~\ref{lem:nofield}; the second is
Clifford by \cite[Proposition~2.1, p.~382]{Nik2006}. Restore the two
rank-one terms with \cite[Lemma~3.2(1)]{Nik2006}, first the one moved
into $\lambda$ and then the one moved into $0$. A Clifford structure
with $\nu=8$ (the $J_i$ of $\eta_i=0$ dropped) gives its base eigenvalue
multiplicity exactly $15-\nu=7$, the dimension of
$x^\perp\cap(\sum_i\R J_ix)^\perp$. The intermediate pattern $(M+1,N,1)$,
that is $(8,6,1)$ or $(9,5,1)$, has no eigenvalue of multiplicity seven,
so its Clifford structures have $\nu\le7$, and
Remark~\ref{rem:lemma32-cl8} is needed only at an endpoint of
type \eqref{eq:Cl8}. This proves the claim.

Otherwise, after interchanging $\mu,\sigma$, put $a^2=\mu(\mu-\lambda)>0$
and $b^2=-\sigma(\sigma-\lambda)>0$, and let $p_i$ be the image of the
unscaled $P_i$ in $\mathcal O^{16}$. Modulo $q$, \eqref{eq:twocolumn}
gives $(ap_1)(ap_1)^T=(bp_2)(bp_2)^T$, so $ap_1=\pm bp_2$ (compare a
nonzero component, then every cross entry). If both vanish, the
linear-field argument above applies. Otherwise, after changing the
sign of $P_2$,
\[
 aP_1-bP_2=\sqrt{a^2+b^2}\,qJx
\]
with $J$ orthogonal and skew. Put $C=\mu+\sigma-\lambda$; it is nonzero
since $a^2+b^2=(\mu-\sigma)C$. On the unit sphere, subtracting
$C(Jx)(Jx)^T$ turns the two-dimensional block into a fixed symmetric
matrix of trace $\lambda$ and determinant
$\mu\sigma-C(\sigma a^2+\mu b^2)/(a^2+b^2)=0$, since
$\sigma a^2+\mu b^2=\mu\sigma(\mu-\sigma)$. The new eigenvalues are $0,\lambda$, so the
pattern is $(M+1,N+1)$, and the projection lengths of $Jx$ onto the new
eigenspaces are constant, because the changed block is a constant matrix
in the frame $(P_1,P_2)$. Lemma~\ref{lem:constantprojection} excludes
a Cayley endpoint (for $(M,N)=(8,5)$ the endpoint $(9,6)$ is Clifford by
\cite[Proposition~2.1]{Nik2006}). So the endpoint is Clifford, and
\cite[Lemma~3.2(1)]{Nik2006}, with Remark~\ref{rem:lemma32-cl8} at an
endpoint of type \eqref{eq:Cl8}, restores the original tensor.

\subsection{A double and a simple eigenvalue}

Consider $(M,N,2,1)$ with $(M,N)=(7,5)$ or $(8,4)$. Shift $M$ to zero and
call the other eigenvalues $\lambda,\mu,\sigma$, with $\mu$ double and $\sigma$
simple. There are cubic normalized fields $P_1,P_2$ for $\mu$ and $P_3$
for $\sigma$ with
\[
 \mu(\mu-\lambda)(P_1P_1^T+P_2P_2^T)+\sigma(\sigma-\lambda)P_3P_3^T
 =qA(A-\lambda qI).
\]
For equal coefficient signs all fields are linear after division by
$q$. For opposite signs, after multiplying by $-1$ if necessary, the
two double-eigenvalue columns have positive coefficients and the simple
column the negative one, and the three-column reduction applies: its
nonunit case gives a linear simple-eigenvalue field, its unit case a linear
double-eigenvalue field \eqref{eq:linearcombination}, and a column vanishing
modulo $q$ is already a linear field. Moving that field into the zero
eigenvalue gives the endpoints
\[
\begin{array}{c|cc}
 \text{initial}&\text{field from simple eigenvalue}&\text{field from double eigenvalue}\\ \hline
 (7,5,2,1)&(8,5,2)&(8,5,1,1)\\
 (8,4,2,1)&(9,4,2)&(9,4,1,1)
\end{array}
\]
which are Clifford by Theorem~\ref{thm:D}, Subsection~\ref{subsec:twosimple}
or \cite[Proposition~2.1, p.~382]{Nik2006}. Restore the rank-one term
by \cite[Lemma~3.2(1)]{Nik2006}; no endpoint in the table has an
eigenvalue of multiplicity seven, so their Clifford structures have
$\nu\le7$ and Remark~\ref{rem:lemma32-cl8} is not needed.

\subsection{Three simple eigenvalues}

Consider $(M,N,1,1,1)$ with $(M,N)=(7,5)$ or $(8,4)$. After shifting $M$
to zero there are five reduced eigenvalues, so \cite[Lemma~3.1]{Nik2006} gives
fields of odd degree at most three. Let $\lambda$ be the eigenvalue of multiplicity $N$ and
$\mu_1,\mu_2,\mu_3$ the simple eigenvalues; the cubic spectral identity has
weights $w_i=\mu_i(\mu_i-\lambda)$. If all signs agree, every field is
linear after division by $q$, and any one of them serves as the linear
eigenfield below. Otherwise choose the sign and order so
that two weights are positive and the third, a simple column, is
negative; the three-column reduction applies.

If we have a linear eigenfield, moving it into the zero eigenvalue gives
$(8,5,1,1)$ or $(9,4,1,1)$, Clifford by
Subsection~\ref{subsec:twosimple} and \cite[Proposition~2.1]{Nik2006};
restore by \cite[Lemma~3.2(1)]{Nik2006}. Otherwise
\eqref{eq:linearcombination} mixes $\mu_1,\mu_2$. Put
$d=\mu_1c_2^2+\mu_2c_1^2$. After subtracting $C(Jx)(Jx)^T$ the
characteristic equation of the block is
$(\mu_1-z)(\mu_2-z)-C(d-z)=0$. Choose $z\in\{0,\lambda\}$ with
$d\ne z$ (possible since $\lambda\ne0$) and $C=(\mu_1-z)(\mu_2-z)/(d-z)$,
which is nonzero. The other eigenvalue is $\theta=\mu_1+\mu_2-C-z$, and
$0,\lambda,\mu_3$ survive unchanged and distinct, so there is no two-eigenvalue
endpoint. The complete list of endpoints, including coincidences, is as
follows, where \emph{other large} means
$\theta=\lambda$ if $z=0$ and $\theta=0$ if $z=\lambda$:
\begin{center}
\small
\begin{tabular}{cc|cccc}
 $(M,N)$&$z$&$\theta$ new&$\theta=\mu_3$&$\theta$ other large&$\theta=z$\\ \hline
 $(7,5)$&$0$&$(8,5,1,1)$&$(8,5,2)$&$(8,6,1)$&$(9,5,1)$\\
 $(7,5)$&$\lambda$&$(7,6,1,1)$&$(7,6,2)$&$(8,6,1)$&$(7,7,1)$\\
 $(8,4)$&$0$&$(9,4,1,1)$&$(9,4,2)$&$(9,5,1)$&$(10,4,1)$\\
 $(8,4)$&$\lambda$&$(8,5,1,1)$&$(8,5,2)$&$(9,5,1)$&$(8,6,1)$
\end{tabular}
\end{center}
Each is Clifford by the preceding subsections, Theorem~\ref{thm:D},
\cite[Proposition~2.1]{Nik2006} (an eigenvalue of multiplicity $9$), or
\cite[Proposition~1]{Nik2005} for $(10,4,1)$ (in the notation of \cite[Proposition~1]{Nik2005},
$m=10$ and $\nu=5$ satisfy $16\ge3\nu$ and $16>(\nu+1)^2/4$). Each update has constant
eigenvalues, so \cite[Lemma~3.2(1)]{Nik2006}, in the form of
Remark~\ref{rem:lemma32-cl8} at the endpoint $(7,7,1)$, restores the
original tensor.

\subsection{The remaining patterns with multiplicities at most two}

Shift the eigenvalue of multiplicity $M\in\{7,8\}$ to zero and let
$r=15-M\le8$. By \cite[Lemma~3.1, p.~383]{Nik2006}, which applies because
every nonzero eigenvalue has multiplicity one or two, there are $r$
orthogonal normalized fields for the nonzero eigenvalues. Divide each by the largest
possible power of $q$ and homogenize all to the largest remaining odd
degree $d$; then a component of a field of maximal degree is not
divisible by $q$. With $P$ the $16\times r$ matrix of fields and
$\Lambda$ the diagonal matrix of their eigenvalues,
\[
 P^TP=q^dI,\qquad P\Lambda P^T=q^{d-1}A,\qquad P\Lambda^2P^T=q^{d-2}A^2.
\]
If $d\ge3$, each diagonal entry of $P\Lambda^2P^T$ is a sum of $r\le8$
squares divisible by $q$, and \cite[Lemma~3.11]{Nik2006} makes every
field component divisible by $q$, a contradiction. So $d=1$, the fields
are $J_ix$ with orthogonal skew, pairwise anticommuting $J_i$, and the
Jacobi formula is Clifford. (This is the proof of
\cite[Lemma~3.3]{Nik2006} with at most eight columns instead of six.)
This proves Theorem~\ref{thm:E}.

\subsection{Proof of Lemma~\ref{lem:gramrigidity}}\label{sec:rigidity-proof}

\begin{proof}
This refines \cite[Section~5, Lemmas~5--8, pp.~11--15 of
arXiv:math/0204258v2]{Nik2005}, whose hypothesis $n>(\nu+1)^2/4$ fails for $n=16$,
$\nu=7,8$; the remaining pairs are settled by a topological count.
Diagonalize $\Lambda$ orthogonally, choose an eigenvalue $\lambda$ of
multiplicity $m$ whose reciprocal is extremal, and set $q=\norm x^2$,
$Q_\lambda(x)=\lambda q\Lambda^{-1}-\Phi(x)$. For unit $x$ the matrix
$\Phi(x)^{1/2}\Lambda\Phi(x)^{1/2}$ is symmetric with the spectrum of
$\Lambda$; write it as $O\Lambda O^T$ with $O$ orthogonal. Then
$C=O^T\Phi(x)^{1/2}$ satisfies
$C\Lambda C^T=\Lambda$, $\Phi=C^TC$ and
$Q_\lambda(x)=C^T(\lambda\Lambda^{-1}-I)C$, so $Q_\lambda(x)$ has kernel
dimension $m$ for all $x$ and is semidefinite of a fixed sign.

For $u\in\R^\nu$ let $H_\lambda(u)$ be the symmetric $16\times16$ matrix
with $x^TH_\lambda(u)x=u^TQ_\lambda(x)u$; it is quadratic in $u$ and
semidefinite, so $L_u:=\{x:Q_\lambda(x)u=0\}=\ker H_\lambda(u)$ is a
linear subspace, of dimension $d(u)$. Choose independent
$u_1,\ldots,u_m$ maximizing $\sum_i d(u_i)$ and put
$S=\Span(u_1,\ldots,u_m)$. For $u\notin S$ and each $i$, the vectors
$u$ and $u_j$ ($j\ne i$) are independent, so $d(u)\le d(u_i)$. For any
$m+1$ independent coefficient vectors $v_0,\ldots,v_m$ one has
$L_{v_0}\cap\cdots\cap L_{v_m}=0$
(otherwise $\ker Q_\lambda(x)$ would have dimension at least $m+1$ at
some $x\ne0$), and the subspace intersection inequality
$0=\dim(L_u\cap L_{u_1}\cap\cdots\cap L_{u_m})\ge d(u)+\sum_id(u_i)-16m$, with
$d(u)\le d(u_i)$ for each $i$, gives
$(m+1)d(u)\le d(u)+\sum_id(u_i)\le16m$, that is,
\begin{equation}\label{eq:unrounded}
 d(u)\le h:=\left\lfloor\frac{16m}{m+1}\right\rfloor
 \qquad(u\notin S).
\end{equation}
The incidence space $\mathcal I=\{(x,u):x\ne0,\ Q_\lambda(x)u=0\}$ is a
connected real-analytic rank-$m$ vector bundle over
$\R^{16}\setminus\{0\}$, of dimension $16+m$, and its open subset
$\mathcal I_{\rm out}$ where $u\notin S$ has semialgebraic dimension at
most $\nu+h$. If $\nu+h<16+m$, then $\mathcal I_{\rm out}$ is empty and
$\ker Q_\lambda(x)=S$ for every $x$. The scalar case $m=\nu$ is
immediate, and for $\nu\le8$ the only remaining nonscalar pairs are
\[
\begin{array}{c|rr}
(\nu,m)&h&\nu+h\\ \hline
(7,3)&12&19\\
(8,2)&10&18\\
(8,3)&12&20\\
(8,4)&12&20\\
(8,5)&13&21
\end{array}
\]

Suppose $\mathcal I_{\rm out}\ne\varnothing$ in one of these cases and
put $\ell=16+m-\nu$. The coefficient strata with $d(u)\le\ell-1$ have
incidence dimension at most $\nu+\ell-1=15+m$, so the locus with $d(u)\ge\ell$
contains a relatively open subset of $\mathcal I$. All
$(17-\ell)$-minors of $H_\lambda(u)$ vanish there; their pullbacks to
$\mathcal I$ are real analytic, so by connectedness they vanish on
$\mathcal I$, and every nonempty coefficient fibre has $d(u)\ge\ell$.
Normalize both variables:
\[
 \mathcal E=\{(x,u)\in S^{15}\times S^{\nu-1}:Q_\lambda(x)u=0\},
 \qquad
 Z=\{u\in S^{\nu-1}:\det H_\lambda(u)=0\}.
\]
The first projection makes $\mathcal E$ an $S^{m-1}$-bundle over
$S^{15}$, so $\dim\mathcal E=14+m$. The second projection is a proper
surjection onto the compact real algebraic set $Z$, with fibres the
unit spheres $S(L_u)$ of $L_u$, of dimension at least $\ell-1$, and at most $h-1$ outside $S$
by \eqref{eq:unrounded}. As $\mathcal E_{\rm out}$ is nonempty and open,
\[
 15+m-h\ \le\ z:=\dim Z\ \le\ 15+m-\ell=\nu-1 ,
\]
which gives
\[
\begin{array}{c|rcc}
(\nu,m)&\ell&\text{possible }z&\text{minimum sphere-fibre dimension}\\ \hline
(7,3)&12&6&11\\
(8,2)&10&7&9\\
(8,3)&11&6\text{ or }7&10\\
(8,4)&12&7&11\\
(8,5)&13&7&12
\end{array}
\]
In every row $z<\ell-1$, so the finite-degree Vietoris--Begle theorem
\cite[Theorem~1.1 (Begle), p.~383]{Kryszewski}, with mod-two
coefficients, gives $H^z(Z;\mathbb F_2)\cong H^z(\mathcal E;\mathbb F_2)$
(all spaces are compact semialgebraic and triangulable, so \v Cech and
singular cohomology agree). The latter group vanishes by the Gysin
sequence of the $S^{m-1}$-bundle over $S^{15}$: the base groups in
degrees $z$ and $z-m+1$ vanish in every row. But a nonempty compact
real algebraic set of dimension $z$ has a nonzero top mod-two homology
class \cite[Theorem~1.1, p.~22]{BochnakKucharz}, hence
$H^z(Z;\mathbb F_2)\ne0$, a contradiction.

Hence $\ker Q_\lambda(x)=S$ for all $x\ne0$; at $x_0$ this is the
$\lambda$-eigenspace of $\Lambda$, so $\Phi(x)u=\lambda q\Lambda^{-1}u=qu$
for $u\in S$. Symmetry removes the cross blocks, and restricting
$\Phi,\Lambda$ to the orthogonal complement preserves all hypotheses.
Induction on $\nu$ proves $\Phi=qI$.
\end{proof}

\section{Pole types and the first exclusions}\label{app:poles}

We prove Lemma~\ref{lem:asm-partition} and the results used in (L1) and (L2) of Section~\ref{sec:assembly}.

\subsection{Proof of Lemma~\ref{lem:asm-partition} and Galois arguments}\label{sec:partition-proof}

\begin{proof}
All objects have bounded degree in $(x,y)$, where $x$ is the anchor and
$y\perp x$, so each invariant listed in Section~\ref{sec:pole-invariants}
takes only finitely many values. The geometric invariants (number,
degrees, dimensions and spans of the residue images, $\alpha$ and $s$)
are constructible functions of $x$ \cite[\S9.7]{EGAIV3}, as in
Remark~\ref{rem:asm-galois}, and a constructible set defined over $\R$
has a semialgebraic set of real points. Include the image and
kernel frames at $x$ as auxiliary real variables, constrained by the
polynomial orthonormality and spectral equations; by frame
independence, existential and universal quantification over the frames
give the same predicate. Ranks and signatures are sign conditions on
minors; a factorization of bounded degree is a system of coefficient
equations with auxiliary real and imaginary coefficients; the absence
of real points, the positive pencil member and its relative
multiplicities are quantified polynomial conditions. So each value of
each invariant is a first-order formula over $\R$ in $x$, and by
Tarski--Seidenberg elimination \cite[Chapter~2]{BCR1998}
each such set is semialgebraic and the common refinement is finite.
Outside the union of the zero sets of the finitely many nonzero
polynomials in quantifier-free descriptions of the $\mathcal U_j$, membership in
each $\mathcal U_j$ is locally constant; a finite union of proper real zero sets
contains no nonempty open set, so some point of $U_0$ has a
neighbourhood inside one $\mathcal U_j$.
\end{proof}

\begin{remark}[Galois arguments]\label{rem:asm-galois}
Several branch results use the action of a Galois group on the
geometric factors of the pole data over $\R(x)$. Irreducibility over
$\R(x)$, or a particular orbit, need not survive at a real anchor
($y^2-x_1$ is irreducible over $\R(x)$ but splits over $\R$ when
$x_1>0$). What persists, after a finite algebraic cover and the removal
of a proper algebraic subset, are the geometric components and their
algebraic invariants (ranks, degrees, spans and $(\alpha,s)$): the
number of geometric irreducible components of the fibres of a morphism
of finite type, and these invariants of the components, are
constructible functions on the base \cite[\S9.7]{EGAIV3}. So if
Galois transitivity forces such an invariant to be equal on all
conjugate geometric factors, the equality persists at the specialized
anchors, even where real conjugation orbits split; real splittings and
signatures are recorded by Lemma~\ref{lem:asm-partition}. This is the
only form in which Galois transitivity is used.
\end{remark}

\subsection{Real pole types and the intrinsic denominator}
\label{sec:real-pole-types}

We keep the notation of Section~\ref{sec:coherent-transpose}: real
nonzero Jacobi operators have rank $\nu\in\{7,8\}$ and $k=16-\nu$. The
first lemma extends the dimension counts of \cite[Lemma~3.8]{Nik2006}
to both ranks. We use Raki\'c duality \cite[\S\S1--2]{NR2013}; it
applies to the full kernel after an eigenvalue is shifted to zero, including
the radial direction: for $a=cX+b$ with $b\perp X$ in the
$\mu\norm X^2$-eigenspace of the unshifted $\Jac_X$, duality and the curvature symmetries give
for the unshifted tensor
$\Jac_aX=-c\mu\norm X^2b+\mu\norm b^2X=\mu(\norm a^2X-\ip aX\,a)$,
so $\Jac_aX=0$ after subtracting $\mu\Pi(a)$. Exchanging the vectors gives
the converse, so $a\in\ker\Jac_X$ if and only if $X\in\ker\Jac_a$.

\subsubsection{Generic triples and real pole types}

\begin{lemma}\label{lem:rp-generic-triples}
There is an open dense set of real orthonormal triples $(X,Y,Z)$ with
\[
 \dim\bigl(\operatorname{Im}\Jac_X\cap
       \operatorname{Im}\Jac_{sY+tZ}\bigr)\le1
       \qquad((s,t)\ne(0,0)),
\]
on which, in addition, the three pairwise Jacobi-image intersections
are zero and the three Jacobi kernels have zero common intersection.
\end{lemma}
\begin{proof}
Fix an orthonormal pair $(Y,Z)$ and let $w$ run over its unit circle.
The triples $(w,a,X)$ with $\norm a=\norm X=1$, $a\in\ker\Jac_w$ and
$X\in\ker\Jac_a$ form a compact smooth iterated sphere bundle (the
kernel bundles have constant rank) of dimension $1+2(k-1)=2k-1$.
By Sard's theorem and compactness the regular values of its projection
to $X\in S^{15}$ form an open dense set (values outside the image are
regular, with empty fibre). By duality the fibre at $X$ is the set of
pairs $(w,a)$ with $a\in\ker\Jac_X\cap\ker\Jac_w$, of dimension
$2k-16=16-2\nu$ when nonempty and regular. For fixed $w$ the unit
sphere of an intersection of dimension $d>0$ embeds in it, so
$d-1\le16-2\nu$ and
$\dim(\operatorname{Im}\Jac_X\cap\operatorname{Im}\Jac_w)=2\nu-16+d\le1$
(if $d=0$, including an empty fibre, then $\nu=8$, since for $\nu=7$
the two nine-dimensional kernels meet nontrivially, and this dimension
is $0$).
Failure of this bound is a closed condition (a matrix-rank condition at
some point of a compact circle), so the good set is open, and, by the
regular-value argument, dense for each fixed $(Y,Z)$, hence on the
independent-triple domain.

Orthogonalization preserves the bound: by duality,
$a\in\bigcap_i\ker\Jac_{v_i}$ if and only if
$\operatorname{span}\{v_i\}\subset\ker\Jac_a$, so common kernels depend
only on spans; projecting the plane of $Y,Z$ along $X$ to $X^\perp$
keeps each $\operatorname{span}(X,w)$, so the common kernels, and
therefore the image-intersection dimensions, agree; the Gram--Schmidt map
is a surjective submersion onto orthonormal triples and sends the open
dense good set to an open dense set of orthonormal triples. The generic-pair theorem
\cite[Section~4, Lemma~2(1)]{Nik2005} gives the three pairwise conditions (an intersection of three open dense
sets). Finally, triples with a common unit kernel vector form the image
of a compact bundle with fibre $V_3(\R^k)$ over that vector, of dimension
$15+3k-6\in\{33,36\}$, less than $\dim V_3(\R^{16})=42$; this closed
image has measure zero.
\end{proof}

\begin{lemma}\label{lem:rp-no-real-binary-poles}
Let $X$ be a regular anchor and $(X,Y,Z)$ a triple as in
Lemma~\ref{lem:rp-generic-triples} such that $\operatorname{span}(Y,Z)$
is not contained in the polar hypersurface of $F$. Then $F(sY+tZ)$ has
no pole at any nonzero real direction.
\end{lemma}
\begin{proof}
With $\Omega=(F-F_0)\Lambda$ as in Section~\ref{sec:coherent-transpose},
the leading Laurent coefficient $W$ at a real pole is a nonzero real
skew matrix, of rank at least two, and the leading coefficient of the
coherent factor $M_XF+K_XP$ is $M_XW\Lambda^{-1}$, with image of that
rank in $E_X$. Away from the pole the columns of the factor lie in
$\operatorname{Im}\Jac_{sY+tZ}$, real spaces of constant dimension that
vary continuously through the pole; rescaling by a power of a local
parameter and passing to the limit puts the leading coefficient in the
limiting Jacobi image. Its intersection with $E_X$ then has dimension
at least two, a contradiction.
\end{proof}

\begin{proposition}\label{prop:rp-denominator-types}
At a generic regular real anchor, let $D_X$ be the reduced common
denominator of $F$ on $X^\perp$. If $\nu=7$, it is constant or a
single positive semidefinite quadratic, irreducible over $\R$. If
$\nu=8$, up to nonzero real constants it is one of
\[
 1,\qquad Q,\qquad Q^2,\qquad Q_1Q_2,\qquad f,
\]
where the $Q_i$ are distinct real irreducible positive semidefinite
quadrics of rank at least two and $f$ is real irreducible of degree
four. A rank-two quadric may split into conjugate linear factors over
$\mathbb C$, and a real irreducible quartic into two conjugate quadrics.
\end{proposition}
\begin{proof}
The complement of the good set of Lemma~\ref{lem:rp-generic-triples}
is a closed semialgebraic subset of $V_3(\R^{16})$ of dimension at most
$41$, with fibre over $X$ in $V_2(X^\perp)$, of dimension $27$; the
anchors with a $27$-dimensional fibre form a set of dimension at most
$14$. Outside its closure the good planes are open dense in $X^\perp$;
we call an anchor \emph{generic} if it lies outside this set and outside
the proper algebraic set of anchors excluded in the proof of
Proposition~\ref{prop:rp-intrinsic-denominator}, where specialization of
the intrinsic denominator could create a common factor. That set is defined
from the intrinsic denominator alone; the present proof does not use the
second exclusion, which is made here so that both propositions use one
notion of genericity. A generic real two-plane of $X^\perp$
preserves the degree of the homogeneous $D_X$ and its pole orders:
write all entries over the least common denominator; on each
irreducible component some numerator is not divisible by its defining
factor, the common zero locus of these numerators on the component has
complex codimension at least two, and a generic projective line avoids
it and meets each reduced component transversally at smooth points
(likewise for the entries of highest order at a repeated component).

A real homogeneous factor of odd degree vanishes somewhere on every real
projective line on which it is not identically zero, which would give a
real pole on a generic line, contrary to
Lemma~\ref{lem:rp-no-real-binary-poles}; so every irreducible real
factor has even degree. A real indefinite quadratic has real zeros on an
open set of two-planes, among which a generic one can be chosen, so it
is excluded too: an irreducible real quadratic factor is semidefinite,
of rank at least two, and we take it positive.
Lemma~\ref{lem:cp-dvr-budget} gives $2\deg D_X\le\nu$, leaving degree
$0$ or $2$ for $\nu=7$ and $0$, $2$ or $4$ for $\nu=8$, with the listed
factorizations. A polynomial irreducible over $\R$ stays irreducible
over $\mathbb C$ or splits into two conjugate factors of equal degree.
\end{proof}

\subsubsection{A frame-independent polar divisor}

\begin{proposition}\label{prop:rp-intrinsic-denominator}
On the open set of pairs with nonzero norms and
$\operatorname{Im}\Jac_X\cap\operatorname{Im}\Jac_Y=0$
there is a unique rational matrix $T(X,Y)$, regular there, with
\[
 \operatorname{Im}T\subset\operatorname{Im}\Jac_Y,\qquad
 \operatorname{Im}T^T\subset\operatorname{Im}\Jac_X,\qquad
 T+T^T=2\mathcal B(X,Y).
\]
Its reduced common denominator $D(X,Y)$ can be chosen real and
bihomogeneous of bidegree $(d,d)$, with $d\in\{0,2\}$ for $\nu=7$ and
$d\in\{0,2,4\}$ for $\nu=8$; it has no nonconstant factor depending on
one slot only, and $D(Y,X)=D(X,Y)=D(X,Y+aX)$. For a generic anchor its
fibre is $D_X$ up to a nonzero constant. If $d=2$, one global choice of
sign makes $D(X,Y)\ge0$ on real pairs, and $D(X,Y)=\langle A_XY,Y\rangle$
is the sectional form of an algebraic curvature tensor.
\end{proposition}
\begin{proof}
The coherent two-plane factors give $T=M_Y\Lambda M_X^T$. The difference
of two solutions is skew with image in both Jacobi images, which meet only in $0$, so
it is zero. Writing the image conditions with the rational spectral
projections ($T=\pi_YT\pi_X$) gives a uniquely solvable linear system
over $\R(X,Y)$, so $T$ is rational, and uniqueness gives
$T(Y,X)=T(X,Y)^T$, $T(tX,sY)=tsT(X,Y)$ and $T(X,Y+aX)=T(X,Y)+a\Jac_X$
(first from the coherent factor, then as a rational identity), and by
exchange the other shear.

Take the least common multiple of the reduced denominators of the
entries of $T$; separate homogeneity gives a bihomogeneous generator,
and exchange makes the bidegrees equal. Each shear is a polynomial
automorphism adding only a polynomial matrix to $T$, so it preserves
the polar divisor with its orders and changes $D$ by a constant factor;
the part of $D(X,Y+aX)$ of top degree in $Y$ is $D(X,Y)$, so this factor
is $1$. A one-slot factor would have
infinitely many distinct irreducible transforms under the other shear,
which is impossible for the finitely many polar components.

For generic unit real $X$, $M_Y=T(X,Y)M_X\Lambda^{-1}$ and
$T=M_Y\Lambda M_X^T$ have the same poles, those of $F$ (the lower block
is polynomial). For each irreducible denominator factor $g$ choose a
numerator $N$ not divisible by $g$; $V(g,N)$ has codimension at least
two in the pair space, so outside a proper algebraic set of anchors its
fibres have codimension at least two and contain no component of the
specialized denominator. So generic specialization creates no common
factor, the shear removes the radial coordinate of $Y$, the fibre
degree is $d$, and Proposition~\ref{prop:rp-denominator-types} gives
its values.

The elementary shears generate $\operatorname{SL}_2$ on the two slots,
so $D(Y,-X)=D(X,Y)$, and the even degree gives symmetry. For $d=2$,
$D(X,aX)=D(X,0)=0$; writing $D(X,Y)=\langle A_XY,Y\rangle$, shear
invariance gives $A_XX=0$, and \eqref{eq:reconstruct} gives the
curvature tensor. For generic real $X$ the form $D(X,\cdot)$ is
semidefinite by Proposition~\ref{prop:rp-denominator-types}, hence for
all $X$ by continuity. Orient a nonzero fibre positively at $X_0$; for
$Y$ outside its kernel, $D(Y,X_0)=D(X_0,Y)>0$, so $D(Y,\cdot)$ is
positive semidefinite, and density and continuity give the global sign.
\end{proof}

\noindent The intrinsic divisor is used only at generic anchors, where it
specializes to the polar divisor of $F$.

\subsection{The rank-seven indefinite case}
\label{sec:nu7-no-poles}

This subsection treats the five patterns left open by
Theorems~\ref{thm:A}, \ref{thm:D} and~\ref{thm:E} in which a reduced
Jacobi eigenvalue has multiplicity eight, namely $(8,4,3)$,
$(8,3,3,1)$, $(8,3,2,2)$, $(8,3,2,1,1)$ and $(8,3,1^4)$, in the case where that eigenvalue is neither the
smallest nor the largest.

\begin{proposition}\label{prop:nu7-no-poles}
Suppose the nonzero Jacobi rank is seven and $\Lambda$ is indefinite.
At a regular anchor the rational matrix $F$ of
\eqref{eq:cp-global-factor} has no divisorial pole.
Consequently the tensor is Clifford.
\end{proposition}
\begin{proof}
Here $\nu=7$ and $k=9$, so $P$ is $9\times7$. For $0\ne a\in\mathbb C^7$ let $s(a)=\rank B(a)$
(Section~\ref{sec:coherent-transpose}); Lemma~\ref{lem:cp-complex-ranks}
gives $s(a)\ge5$, and Lemma~\ref{lem:cp-L20} gives $s(a)=9$ for real
$a\ne0$. Suppose there is a pole, and let $Q$ be an irreducible complex
component of its hypersurface in $X^\perp_{\mathbb C}\cong\mathbb C^{15}$,
of dimension fourteen (the argument is componentwise, so a quadratic
that splits over $\mathbb C$ is no exception). The leading Laurent
coefficient $W$ is nonzero and skew over its function field, of rank
$r\ge2$. The closure of the incidence
\[
 \mathcal I=\overline{\{(Y,[a]):Y\text{ generic in }Q,
                         \ [a]\in\mathbb P(\operatorname{Im}W(Y))\}}
 \subset\mathbb C^{15}\times\mathbb P^6
\]
is irreducible of dimension $14+r-1\ge15$; let $\mathcal Z$ be the Zariski
closure of its projection to $\mathbb P^6$ and $\alpha=\dim\mathcal Z$. By
$PW=0$ in \eqref{eq:cp-residue}, $P(Y)a=0$ on $\mathcal I$; for fixed
$[a]$ this is a linear space in $Y$ of dimension $15-s(a)$ (its
annihilator is $\operatorname{Im}B(a)$). The fibre dimension theorem
gives $15-\alpha\le\dim\mathcal I-\alpha\le15-s(a)$, so
$5\le s(a)\le\alpha$ at a generic point of $\mathcal Z$.

By $WHW^T=0$, $\mathcal Z$ lies in the smooth irreducible five-dimensional quadric
$\mathcal N_H=\{[a]\in\mathbb P^6:a^THa=0\}$, $H=\Lambda^{-1}$. So
$\alpha=5$ and $\mathcal Z=\mathcal N_H$. The Zariski-closed locus
$\{s(a)\le5\}$ contains a dense subset of $\mathcal Z$, hence all of $\mathcal Z$; it has
no real point, since the real rank is nine. So $\mathcal N_H$ has no
real point, which contradicts the indefiniteness and nondegeneracy of
$H$. There is therefore no pole, and Lemma~\ref{lem:cp-pole-free} makes
the tensor Clifford.
\end{proof}

\subsection{Exclusion of a simple quadratic pole of residue rank four}
\label{sec:sr4-exclusion}

We use the rank-eight construction of Section~\ref{sec:coherent-transpose}
with $\Lambda$ indefinite, so $H=\Lambda^{-1}$ is a nondegenerate
indefinite form on $\R^8$. The lower pencil $P(Y)$ is a generically
invertible linear $8\times8$ matrix, $\Omega$ is skew with $P\Omega$
polynomial, and the leading Laurent coefficient $W$ at a pole satisfies $PW=0$ and
$WHW^T=0$ by \eqref{eq:cp-residue}. By
Proposition~\ref{prop:rp-denominator-types}, a real irreducible
quadratic pole factor $Q$ is, up to sign, positive semidefinite of rank
$r_Q\ge2$.

\begin{proposition}\label{prop:sr4-exclusion}
Let $\nu=8$ with $H$ indefinite, and let $X$ be a regular real anchor
at which Proposition~\ref{prop:rp-denominator-types} applies. A simple
pole of $\Omega$ along a real irreducible positive semidefinite
quadratic $Q$ cannot have skew residue rank four over the fraction
field of $\R[Y]/(Q)$.
\end{proposition}

\begin{proof}
\emph{A linear companion.}
By Lemma~\ref{lem:cp-dvr-budget}, $Q^4$ divides $\det P$; both have
degree eight, so $\det P=cQ^4$ with $c\ne0$. At the prime $(Q)$ the
four-dimensional residue image lies in $\ker P$, so at least four Smith
exponents are positive; their sum is four ($\det P=cQ^4$), so they are
four ones and four zeros, and every seven-minor is divisible by
$Q^3$. Hence $P^\sharp=\operatorname{adj}P/(cQ^3)$ is a real linear
matrix with $PP^\sharp=P^\sharp P=QI$, and modulo $Q$ it has rank four
and $\operatorname{Im}P^\sharp=\ker P=\operatorname{Im}W$. As $W$ is
skew, $WHW^T=0$ says that this image is $H$-isotropic, so
$(P^\sharp)^THP^\sharp=QH_0$ with $H_0$ constant. (These arguments take
place over the real prime $(Q)$; they also apply when a rank-two $Q$
splits over $\mathbb C$.) Choose $e$ with $Q(e)=1$
and replace $P,P^\sharp$ by $P(e)^{-1}P,\ P^\sharp P(e)$; this does not
change $H$, both matrices are now $I$ at $e$, and evaluating
$(P^\sharp)^THP^\sharp=QH_0$ at $e$ gives $H_0=H$:
\begin{equation}\label{eq:sr4-normalized}
 PP^\sharp=P^\sharp P=QI,\qquad (P^\sharp)^THP^\sharp=QH,\qquad P(e)=P^\sharp(e)=I.
\end{equation}
In coordinates with $Q=x_0^2+y_1^2+\cdots+y_{r_Q-1}^2$, $e$ the first
basis vector and $z_j$ spanning the radical of $Q$,
\eqref{eq:sr4-normalized} gives
\[
 P=x_0I+\sum_{i=1}^{r_Q-1}y_iC_i+\sum_jz_jD_j,\qquad
 P^\sharp=x_0I-\sum_{i=1}^{r_Q-1}y_iC_i-\sum_jz_jD_j,
\]
where the $C_i$ are $H$-skew, square to $-I$ and anticommute, and every
$D\in\mathcal D=\operatorname{span}_\R\{D_j\}$ is $H$-skew, satisfies
$D^2=0$, and anticommutes with every $C_i$ and every member of
$\mathcal D$.

\emph{A dimension bound.}
Let $g_X$ be the unit vector with $K_Xg_X=X$
(Section~\ref{sec:coherent-transpose}). The radial identity
\eqref{eq:cp-radial-skew} reads $g_X^TP(Y)=-Y^TM_X$, whose values fill
$\R^8$ as $Y$ ranges over $X^\perp$, since $M_X$ is an orthonormal
frame. This survives the row change, so the coefficient matrices of
$P$ span at least eight dimensions:
\begin{equation}\label{eq:sr4-radical-lower-bound}
 8\le r_Q+\dim\mathcal D.
\end{equation}

\emph{Signatures.}
Averaging a positive metric over the signed monomials in the $C_i$
gives an invariant metric, for which the operator representing $H$
commutes with the $C_i$; its eigenspaces are therefore modules. A single
generator makes their dimensions even, two generators make them
multiples of four, and four make them multiples of eight ($C_1C_2C_3$ is an
involution commuting with $C_1,C_2,C_3$ and anticommuting with $C_4$; its
two eigenspaces are quaternionic under $C_1,C_2$ and exchanged by $C_4$). As $H$ is indefinite on $\R^8$,
$r_Q\le4$, and up to sign either $H$ has signature $(2,6)$ and
$r_Q=2$, or $H$ has signature $(4,4)$ and $r_Q\in\{2,3,4\}$.

\emph{Antilinear skew maps.}
Identify $\R^8=\mathbb C^4$ by $J=C_1$. Then $H$ is the real part of a
Hermitian form whose signature is half the real signature; in a complex
basis its matrix $S_H$ may be chosen real diagonal or real hyperbolic. A map
anticommuting with $J$ is $D(v)=\Theta\overline v$, and $H$-skewness reads
$S_H\Theta+\Theta^TS_H=0$, so $S_H\Theta$ is a complex alternating matrix; its rank is even,
and the real rank of $D$ is twice the complex rank of $\Theta$, hence a
multiple of four. Since $D^2=0$ and $D$ is $H$-skew, the image of $D$ is
totally $H$-isotropic, so its rank is at most the real Witt index of $H$.

\emph{Signature $(2,6)$.}
The Witt index is $2$, so every $D\in\mathcal D$ is zero; $\mathcal D=0$
contradicts \eqref{eq:sr4-radical-lower-bound} with $r_Q=2$.

\emph{Signature $(4,4)$, $r_Q=2$.}
Let $0\ne D_0\in\mathcal D$ (if $\mathcal D=0$,
\eqref{eq:sr4-radical-lower-bound} already fails). By the paragraph on antilinear skew maps, $D_0$ has real rank four, so
$L=\operatorname{Im}D_0=\ker D_0$ is a $J$-invariant maximal isotropic
subspace. In a hyperbolic basis adapted to $L$ and an isotropic
complement, the invertible upper-right block of $\Theta_0$ is alternating,
and a change of basis of $L$ (with the dual change on the complement)
gives
\[
 S_H=\begin{bmatrix}0&I_2\\I_2&0\end{bmatrix},\quad
 \Theta_0=\begin{bmatrix}0&J_2\\0&0\end{bmatrix},\quad
 J_2=\begin{bmatrix}0&1\\-1&0\end{bmatrix}.
\]
Every $D\in\mathcal D$ preserves $L$, by $DD_0=-D_0D$; skewness gives
$\Theta=\left[\begin{smallmatrix}\Theta_{11}&\Theta_{12}\\0&-\Theta_{11}^T\end{smallmatrix}\right]$ with
$\Theta_{12}^T=-\Theta_{12}$, and $DD_0=-D_0D$ gives
$\Theta_{11}J_2=J_2\overline{\Theta}_{11}^{\,T}$, whose solutions are
$\Theta_{11}=\left[\begin{smallmatrix}a&ib\\ic&\overline a\end{smallmatrix}\right]$
with $a\in\mathbb C$, $b,c\in\R$. The block
$\Theta_{11}\overline{\Theta}_{11}=(|a|^2+bc)I_2$
of $D^2$ vanishes; the form $|a|^2+bc$ has signature $(3,1)$, so the
image of the real linear map $D\mapsto\Theta_{11}$ is a linear subspace of its null
cone, hence has dimension at most one, and its kernel, where $\Theta_{11}=0$ and
$\Theta_{12}=fJ_2$ with $f\in\mathbb C$, has dimension at most two. Thus $r_Q+\dim\mathcal D\le5$, a
contradiction.

\emph{Signature $(4,4)$, $r_Q\in\{3,4\}$.}
Put $J'=C_1C_2$ and $T=-J'D$ for $D\in\mathcal D$. As $J'$ and $D$ are
$H$-skew, $D$ commutes with $J'$, and both anticommute with $C_1,C_2$,
the map $T$ is $H$-self-adjoint, satisfies $T^2=0$ and commutes with
$C_1,C_2$, so it is quaternionic-linear. The form $H$ is the real part of
a quaternionic Hermitian form of signature $(1,1)$, and in a quaternionic
basis with that form diagonal,
$T=\left[\begin{smallmatrix}a&b\\-\overline b&d\end{smallmatrix}\right]$
with $a,d\in\R$, $b\in\mathbb H$. Nilpotence gives zero real trace,
$4(a+d)=0$, so $d=-a$ and $T^2=(a^2-|b|^2)I_2$. The real linear image of
$\mathcal D$ lies in the null cone of this form of signature $(1,4)$ and
hence has dimension at most one; the map $D\mapsto-J'D$ is injective, so
$\dim\mathcal D\le1$ and $r_Q+\dim\mathcal D\le5$, a contradiction.
\end{proof}

\subsection{Exclusion of a double quadratic pole}
\label{sec:dq-exclusion}

We work in the indefinite case $\nu=8$ with the notation of
Section~\ref{sec:coherent-transpose} and Appendix~\ref{sec:real-pole-types}:
at a regular anchor $X$, for $Y\perp X$,
\[
 M_Y=M_XF(Y)+K_XP(Y),\qquad F=F_0+\Omega H,\qquad \Omega^T=-\Omega,
 \qquad H=\Lambda^{-1},
\]
where $F_0,P$ are linear, $P$ is generically invertible, and $P\Omega$
is polynomial, because the lower--upper Jacobi block $P\Lambda F^T$ is.

\begin{proposition}\label{prop:dq-exclusion}
There is no nonempty open set of regular anchors $X$ at which the
reduced common denominator of $F$ on $X^\perp$ is $Q_X^2$ for an
irreducible real positive semidefinite quadratic $Q_X$ (in particular,
no branch $\mathcal U_j$ of Lemma~\ref{lem:asm-partition} with nonempty
interior is of this type).
\end{proposition}

\subsubsection{A degree bound for an entire skew block}

\begin{lemma}\label{lem:dq-block-degree}
Let $P_0$ be a real polynomial $m\times b$ matrix with linear entries
and generic column rank $b$. Let $\Omega_0$ be a skew rational
$b\times b$ matrix such that $P_0\Omega_0$ is polynomial. If
$\Omega_0$ has pole order $e$ at a real irreducible quadratic $Q$,
then every maximal $b$-minor of $P_0$ is divisible by $Q^{2e}$.
In particular, $b\ge4e$.
\end{lemma}
\begin{proof}
Over the discrete valuation ring at $Q$ take a Smith form
$P_0=U\left[\begin{smallmatrix}\operatorname{diag}(Q^{a_1},\ldots,Q^{a_b})\\0\end{smallmatrix}\right]V$
with $U,V$ invertible over that ring. The congruent skew matrix
$\widehat\Omega=V\Omega_0V^T$ still has pole order $e$; choose an
off-diagonal entry $\widehat\Omega_{ij}$ of valuation $-e$.
Polynomiality of $P_0\Omega_0$ makes
$\operatorname{diag}(Q^{a_1},\ldots,Q^{a_b})\,\widehat\Omega$ integral;
its rows $i$ and $j$, which contain the entries $\pm\widehat\Omega_{ij}$,
force $a_i,a_j\ge e$, so every maximal minor has valuation at least $2e$. Some maximal
minor is nonzero, of degree at most $b$, whereas $\deg Q^{2e}=4e$.
\end{proof}

Under the double-pole hypothesis this lemma, applied to $P,\Omega$,
gives by degree eight
\begin{equation}\label{eq:dq-determinant}
 \det P=c_XQ_X^4,\qquad c_X\ne0.
\end{equation}
Let $g_X$ be the unit vector with $K_Xg_X=X$
(Section~\ref{sec:coherent-transpose}). The radial row
$g_X^TP(Y)=-Y^TM_X$ vanishes for $Y$ in the reduced zero eigenspace
$E_0(X)=\ker\Jac_X\cap X^\perp$, so \eqref{eq:dq-determinant} gives $Q_X(Y)=0$ there, and
semidefiniteness puts these vectors in the radical of $Q_X$. With the
shear invariance of the intrinsic denominator
(Proposition~\ref{prop:rp-intrinsic-denominator}), the quadratic pole
form annihilates the full kernel of
$\Jac_X$ and has rank at most eight.

\subsubsection{The auxiliary quadratic family}

Let $D(X,Y)$ be the intrinsic reduced denominator of
Proposition~\ref{prop:rp-intrinsic-denominator}. Its fibre at a generic anchor of the open
set in Proposition~\ref{prop:dq-exclusion} is $Q_X^2$, so by
Proposition~\ref{prop:rp-intrinsic-denominator} it has bidegree
$(4,4)$ and no factor in one slot only, so each irreducible
factor of $D$ in $\R[X,Y]$ is primitive in $Y$, and Gauss's lemma
identifies the factorization with the one over $\R(X)[Y]$. Distinct
irreducible factors are coprime over $\R(X)$ and squarefree over its
algebraic closure, the characteristic being zero; after a generic linear
change of the $Y$-coordinates their resultants and discriminants in one
coordinate are nonzero polynomials, which stay nonzero off a proper
algebraic set of anchors. On the nonempty Zariski-open set of anchors
where these resultants and discriminants are nonzero and the fibre of
$D$ is the reduced denominator
(Proposition~\ref{prop:rp-intrinsic-denominator}), a set that meets that
open set, each factor fibre divides $Q_X^2$ and is squarefree, hence is
proportional to the irreducible quadratic $Q_X$, and coprimeness leaves
one factor, with exponent two. Hence
\begin{equation}\label{eq:dq-global-square}
 D=c\,\mathcal Q(X,Y)^2
\end{equation}
with $\mathcal Q$ real of bidegree $(2,2)$ and $c\ne0$. The two shear
identities of $D$ pass to $\mathcal Q$: their squares agree in the
polynomial ring with the shear parameter, the domain property gives a
common sign, and parameter zero makes it positive. The shears generate
$(X,Y)\mapsto(Y,-X)$, and the even bidegrees give
$\mathcal Q(Y,X)=\mathcal Q(X,Y)$, $\mathcal Q(X,Y+tX)=\mathcal Q(X,Y)$
and $\mathcal Q(X,X)=0$. Write $\mathcal Q(X,Y)=\langle A_XY,Y\rangle$;
then $A_X$ is a symmetric quadratic family with $A_XX=0$.

Anchors at which Proposition~\ref{prop:rp-denominator-types} applies
and the fibre of $D$ is $D_X$ are dense. At each of them
$c\,\mathcal Q(X,\cdot)^2=D_X$, and among the factor types of
Proposition~\ref{prop:rp-denominator-types} the only square is the
square of an irreducible quadratic, so $\mathcal Q(X,\cdot)$ is an
irreducible positive semidefinite quadratic with a double pole and the
argument after \eqref{eq:dq-determinant} applies at $X$.
Semidefiniteness persists by continuity. Fix one such anchor $X_0$ and
the sign of $\mathcal Q$ so that $\mathcal Q(X_0,\cdot)\succeq0$;
symmetry gives $\mathcal Q(Y,X_0)=\mathcal Q(X_0,Y)>0$ for $Y$ outside
its kernel, so $A_Y\succeq0$ on a dense set and then everywhere. The
argument after \eqref{eq:dq-determinant} and continuity of the kernel
projector give
\begin{equation}\label{eq:dq-aligned-family}
 \ker\Jac_X\subset\ker A_X,\qquad A_X\succeq0.
\end{equation}

\begin{lemma}\label{lem:dq-common-coefficient}
Let $A_z$ be a symmetric quadratic family with
$\operatorname{Im}A_z\subset\operatorname{Im}\Jac_z$ for all real
$z\ne0$. For the anchor $X$ and, as a rational identity, for
$Y\in X^\perp$,
\[
 A_{sX+Y}=(sM_X+M_Y)C(sM_X+M_Y)^T,\qquad C=M_X^TA_XM_X,
\]
with $C$ constant, $C\succeq0$ if $A\succeq0$, and
\begin{equation}\label{eq:dq-commutator}
 \Omega HC-CH\Omega\quad\text{polynomial}.
\end{equation}
\end{lemma}
\begin{proof}
For a generic partner $Y$ the matrix $\widehat M=[M_X,M_Y]$ is
injective, and $A_{sX+tY}=\widehat M\mathcal M(s,t)\widehat M^T$ for a unique
symmetric quadratic block matrix $\mathcal M$. Its values at the axes give
\[
 \mathcal M=\begin{bmatrix}s^2C+st\Theta_{11}&st\Theta_{12}\\st\Theta_{12}^T&t^2C_1+st\Theta_{22}\end{bmatrix}.
\]
Since $\operatorname{Im}A_{sX+tY}\subset\operatorname{Im}\widehat M[sI,tI]^T$,
we get $[-tI,sI]\mathcal M=0$ for generic real $s,t$, hence identically, and
comparing coefficients gives $\Theta_{11}=\Theta_{22}=0$ and
$\Theta_{12}=C_1=C$. This holds on the generic pair locus and then rationally.
The mixed coefficient of $A_{sX+Y}$ makes $FC+CF^T$ polynomial, and
$F=F_0+\Omega H$ gives \eqref{eq:dq-commutator}.
\end{proof}

By \eqref{eq:dq-aligned-family} the lemma applies here, with
$\rank C=\rank Q_X$, since the fibre defining $A_X$ is proportional to
$Q_X$.

\subsubsection{The polar part and total isotropy}

\begin{lemma}\label{lem:dq-block-normal-form}
Let $C\succeq0$ have rank $r$, put $r'=8-r$, and let $\Omega$ be skew
rational with $P\Omega$ and $\Omega HC-CH\Omega$ polynomial. After
subtracting a polynomial skew matrix from $\Omega$,
\begin{equation}\label{eq:dq-exact-kernel}
 \Omega HC=CH\Omega,\qquad P\Omega\ \text{polynomial}.
\end{equation}
After a constant change $S$ of coefficient coordinates,
$C'=S^{-1}CS^{-T}$, $H'=S^THS$, $\Omega'=S^{-1}\Omega S^{-T}$, $P'=PS$
(this keeps skewness, \eqref{eq:dq-exact-kernel}, generic injectivity
of column subpencils, and the lower output frame), on spaces
$U_1,U_2,U_3,U_4$ of dimensions $d,n_0,n_0,\ell$ with $d=r-n_0$,
$\ell=r'-n_0$, $n_0\le\min(r,r')$,
\begin{equation}\label{eq:dq-form-normalization}
 C=\operatorname{diag}(I_d,I_{n_0},0_{n_0},0_\ell),\qquad
 H=\begin{bmatrix}
 H_0&0&0&0\\0&0&I_{n_0}&0\\0&I_{n_0}&0&0\\0&0&0&H_1
 \end{bmatrix},
\end{equation}
\begin{equation}\label{eq:dq-whole-blocks}
 \Omega=\begin{bmatrix}
 Z&0&0&0\\
 0&B_0&\Psi&T_0\\
 0&\Psi&0&0\\
 0&-T_0^T&0&V_0
 \end{bmatrix},\qquad ZH_0=H_0Z,
\end{equation}
with $H_0,H_1$ nondegenerate, $Z,B_0,\Psi,V_0$ skew, and empty blocks
allowed.
\end{lemma}
\begin{proof}
The constant linear map $\mathcal L(\Omega_1)=\Omega_1HC-CH\Omega_1$ on
skew matrices is injective on a constant complement of its kernel, so
the component of $\Omega$ in that complement is polynomial; subtracting
it gives \eqref{eq:dq-exact-kernel}. Normalize
$C=\operatorname{diag}(I_r,0_{r'})$ and let $n_0$ be the nullity of $H$
on the first $r$-space; split that space orthogonally into its
nondegenerate part and radical. The radical pairs with the last
$r'$-space with row rank $n_0$, since $H$ is nondegenerate, so
$n_0\le r'$.
Changes $\left[\begin{smallmatrix}O&T\\0&N\end{smallmatrix}\right]$
with $O$ orthogonal and $N$ invertible preserve $C$: the first $d$ rows
of $T$ remove the cross terms of $H_0$, $N$ normalizes the radical
pairing to $[I_{n_0},0]$, and the remaining rows of $T$ remove the terms
on the paired $n_0$-space. This gives \eqref{eq:dq-form-normalization}, and
nondegeneracy of $H$ gives that of $H_1$; comparing blocks in
$\Omega HC=CH\Omega$ gives \eqref{eq:dq-whole-blocks}; the two copies of
$\Psi$ have the same sign because $\Psi^T=-\Psi$.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{prop:dq-exclusion}]
Apply Lemma~\ref{lem:dq-block-normal-form} with $r=\rank Q_X$; the
subtracted matrix is polynomial, so $\Omega$ keeps its double pole.
Diagonalize $H_0$ orthogonally. Since $ZH_0=H_0Z$ by
\eqref{eq:dq-whole-blocks}, $Z$ splits into skew blocks on the
nonzero eigenspaces of $H_0$, each definite for the indefinite form $H$
and so of dimension at most seven; the skew block on the last three
spaces of \eqref{eq:dq-whole-blocks} has dimension $r'+n_0=8-d$, also at
most seven if $d>0$. These are exact constant block decompositions, so
the corresponding columns of $P\Omega$ are polynomial products of
linear, generically injective column subpencils with the blocks, and
Lemma~\ref{lem:dq-block-degree} excludes a double pole in every block
of dimension at most seven. If $d>0$, every block has dimension at most
seven, so none carries the double pole of $\Omega$; hence $d=0$, that is
\begin{equation}\label{eq:dq-isotropic-range}
 CHC=0,
\end{equation}
so the range of $C$ is totally $H$-isotropic and $r$ is at most the
Witt index of $H$; hence $r\le4$.

\emph{Ranks two and three.} Since $Q_X$ is real irreducible and
semidefinite, $r\ge2$. With $d=0$ we have $n_0=r$, $\ell=8-2r$ and
\[
 \Omega=\begin{bmatrix}B_0&\Psi&T_0\\ \Psi&0&0\\ -T_0^T&0&V_0\end{bmatrix}.
\]
Write $P=[P_2,P_3,P_4]$ by the column blocks on $U_2,U_3,U_4$; the
middle columns of $P\Omega$ are $P_2\Psi$. For $r=2,3$ a pole of the
skew block $\Psi$, even a simple one, would need $r\ge4$ by
Lemma~\ref{lem:dq-block-degree}, and all its denominators divide
$Q_X^2$, so $\Psi$ is polynomial. Subtracting
it leaves the double pole on the first and last spaces, of total
dimension $8-r<8$, which the same lemma excludes.

\emph{Rank four.} Now $H$ has signature $(4,4)$ and the normalization
gives
\[
 H'=\Lambda'=\begin{bmatrix}0&I_4\\I_4&0\end{bmatrix},\quad
 C'=\begin{bmatrix}I_4&0\\0&0\end{bmatrix},\quad
 \Omega'=\begin{bmatrix}B_0&\Psi\\\Psi&0\end{bmatrix},\quad
 P'=[P_2,P_3].
\]
Polynomiality of the four columns $P_2\Psi$ excludes a double pole of
$\Psi$; if $\Psi$ were polynomial, subtracting it would leave a double
pole in a four-dimensional block, again excluded. Thus $\Psi$ has a
simple $Q_X$-pole, so every maximal four-minor of $P_2$ is divisible by
$Q_X^2$. These minors have degree four, so they are constant multiples
of $Q_X^2$, not all zero; their Pl\"ucker vector gives one fixed real
four-space $T$ with $\operatorname{Im}P_2(Y)\subset T$, first
generically and then for all $Y$ by polynomial continuation.

Choose $0\ne\eta\in T^\perp$ in the original Euclidean lower output
coordinates and put $z=K_X\eta$. Only coefficient coordinates were
changed, so $\eta^TP'(Y)=(0,b(Y)^T)$ and $P'\Lambda'P'^T=P\Lambda P^T$.
The hyperbolic $\Lambda'$ gives
$\langle\Jac_{tX+Y}z,z\rangle=\eta^TP'(Y)\Lambda'P'(Y)^T\eta=0$ for all
real $t,Y$; these are polynomial identities, so no direction is lost at
the frame singularities. The symmetry
$\langle\Jac_zV,V\rangle=\langle\Jac_Vz,z\rangle$ of the curvature
tensor gives $\langle\Jac_zV,V\rangle=0$ for every real $V$, and
polarization gives $\Jac_z=0$, contradicting rank eight at $z\ne0$.
So each of the ranks $r=2,3,4$ is excluded, which proves
Proposition~\ref{prop:dq-exclusion}.
\end{proof}

\section{Residue images and proper supports}\label{app:supports}

We prove the results used in (L3) and (L4) of Section~\ref{sec:assembly}, and the structure of two
quadratic poles used in (L5).

\subsection{Auxiliary lemmas on the transpose pencil}
\label{sec:common-lemmas}

This subsection collects arguments used in several of the later case
exclusions. Throughout, $\nu=8$, the anchor is regular, and the
transpose pencil of Section~\ref{sec:coherent-transpose} is written
$B(a)$, with Gram matrix $G(a)=B(a)B(a)^T$. By Lemma~\ref{lem:cp-L20}
and \eqref{eq:cp-radial-skew} it satisfies the following conditions.

\medskip\noindent\textbf{Setting (T).}
$V=\R^{16}=E\oplus E^\perp$ with $\dim E=8$; the map
$B:\R^8\to\operatorname{Hom}(\R^8,V)$ is real linear and
$\rank B(a)=8$ for every real $a\ne0$; there are a linear isomorphism
$L:\R^8\to E$, an isometry $K:\R^8\to E^\perp$ and a vector
$g_0\ne0$ such that
\begin{equation}\label{eq:cl-setting}
 B(a)g_0=-La,\qquad K^TB(a)\ \text{is skew-symmetric}\qquad(a\in\R^8).
\end{equation}
At a regular anchor $X$ one takes $E=E_X$, $L=M_X$, $K=K_X$ and
$g_0=g_X$. A real linear change of the coefficient variable $a$
preserves (T), with $L$ replaced by its composite with the change;
$L$ need not stay an isometry. On coefficient subspaces we write $|x|^2$
for a Euclidean quadratic form and also for its complex-bilinear
extension to complex vectors.

\subsubsection{Positive semidefinite pencils}

\begin{lemma}\label{lem:cl-a}
Let $D_0,D_1$ be real symmetric matrices and let $I\subset\R$ be an
interval with nonempty interior such that $D(t)=D_1+tD_0\succeq0$ for
all $t\in I$. Then $\ker D(t)=\ker D_0\cap\ker D_1$ for every interior
point $t$ of $I$. Hence $D(t)$ has one image
$\mathcal F=\operatorname{Im}D_0+\operatorname{Im}D_1$ for all interior $t$.
If $\rank D(t)=\rank D(t')$ for an endpoint $t$ and an interior point
$t'$, then $\ker D(t)=\ker D_0\cap\ker D_1$ as well.
\end{lemma}
\begin{proof}
The kernel of a sum of two positive semidefinite matrices is the
intersection of their kernels. An interior point $t$ is a strict convex combination of two points
$t_1<t<t_2$ of $I$, and $D$ is affine in $t$, so
$\ker D(t)=\ker D(t_1)\cap\ker D(t_2)$. A vector killed by $D(t_1)$
and $D(t_2)$ with $t_1\ne t_2$ is killed by $D_0$ and $D_1$; the
converse inclusion is clear. For symmetric matrices
$(\ker D_0\cap\ker D_1)^\perp=\operatorname{Im}D_0+\operatorname{Im}D_1$.
At an endpoint $\ker D(t)\supseteq\ker D_0\cap\ker D_1$, and equal
ranks give equality.
\end{proof}

\begin{lemma}\label{lem:scalar-span-fixed-image}
Let $C(a)$, $a\in\R^n$, be a real symmetric matrix of any size whose
entries are quadratic forms in $a$, positive semidefinite of one fixed
positive rank for every $a\ne0$. Suppose that its scalar quadratic entries span a real vector
space of dimension at most three and $n\ge3$, or of dimension at most
two and $n\ge2$. Then $\operatorname{Im}C(a)$ is independent of $a\ne0$.
\end{lemma}
\begin{proof}
The form $q(a)=\tr C(a)$ is positive definite and lies in the
scalar-entry span; choose quadratic forms $p,r$, possibly zero, such
that $q,p,r$ span a space containing that span, and write
$C=qD_0+pD_1+rD_2$ with constant symmetric $D_i$. After a real change
of coordinates $q(a)=\norm a^2$. If the span has dimension at most
three and $n\ge3$, the joint range of $(p,r)$ on the unit sphere is
convex by Brickman's theorem \cite[Theorem~1.1]{MartinezLegaz2005}, so
$\{C(a):q(a)=1\}$ is convex. If the span has dimension at most two
(so $r=0$) and $n\ge2$, the range of $p$ on the connected unit sphere
is an interval, with the same consequence.
The midpoint of two members of this convex family is a member of the
same rank, so the two members have the same kernel, as in the proof of
Lemma~\ref{lem:cl-a}. Symmetry gives a common image, and homogeneity
extends it to all $a\ne0$.
\end{proof}

\begin{remark}\label{rem:scalar-span-radial}
If $C=G$ for a pencil in Setting~(T), the fixed image in
Lemma~\ref{lem:scalar-span-fixed-image} is $E$, by
Lemma~\ref{lem:cl-b}(1) with $U=\R^8$; over the reals
$\operatorname{Im}G(a)=\operatorname{Im}B(a)$.
\end{remark}

\subsubsection{Fixed images and the Jacobi image}

\begin{lemma}\label{lem:cl-h}
The Pfaffian $A_{12}A_{34}-A_{13}A_{24}+A_{14}A_{23}$ of real skew
$4\times4$ matrices is a quadratic form of signature $(3,3)$. Hence no
four-dimensional real space of skew $4\times4$ matrices consists, apart
from $0$, of invertible matrices.
\end{lemma}
\begin{proof}
Each of the three products is a hyperbolic plane in its two variables,
so the form has signature $(3,3)$. A four-dimensional space whose nonzero
members are invertible carries a nowhere-vanishing restriction of the
Pfaffian, which would then be definite on a four-dimensional subspace;
a form of signature $(3,3)$ has none.
\end{proof}

\begin{lemma}\label{lem:cl-b}
Let $B$ be as in Setting~(T) and let $U\subset\R^8$ be a real subspace.
\begin{enumerate}
\item If $\operatorname{Im}B(a)=V_1$ for all $a\in U\setminus\{0\}$, with
 $V_1$ fixed, and $\dim U\ge4$, then $V_1=E$.
\item If $\operatorname{Im}B(a)\subset V_1$ for all $a\in U\setminus\{0\}$,
 with $V_1$ fixed, $\dim V_1\le9$ and $\dim U\ge7$, then
 $\operatorname{Im}B(a)=E$ for every $a\in U\setminus\{0\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
In both parts the radial identity in \eqref{eq:cl-setting} gives
$L(U)\subset V_1\cap E$. Put $\mathcal W=K^TV_1$; then
$\dim\mathcal W=\dim V_1-\dim(V_1\cap E)\le\dim V_1-\dim U$, and the skew map
$K^TB(a)$ has image in $\mathcal W$ for $a\in U$.

(1) Here $\dim\mathcal W\le4$, and $K^TB(a)$ has image exactly
$\mathcal W$ for every nonzero $a\in U$. A skew map with image
$\mathcal W$ vanishes on $\mathcal W^\perp$ and is invertible on
$\mathcal W$, so $r=\dim\mathcal W\in\{0,2,4\}$. If $r=2$, the linear
map $a\mapsto K^TB(a)$ sends $U$ into the one-dimensional space of skew
maps supported on $\mathcal W$, so it has a nonzero kernel,
contradicting rank two. If $r=4$, then $\dim U=4$ and
$a\mapsto K^TB(a)|_{\mathcal W}$ embeds $U$ as a four-dimensional space
of invertible skew maps of $\mathcal W$, which
Lemma~\ref{lem:cl-h} excludes. Hence $r=0$, so $V_1\subset E$, and
$\dim V_1=8$ gives $V_1=E$.

(2) Here $\dim\mathcal W\le2$, so every $K^TB(a)$ with $a\in U$ lies in a
space of skew maps of dimension at most one. Since $\dim U\ge2$, some
$a_0\ne0$ in $U$ has $K^TB(a_0)=0$; then $\operatorname{Im}B(a_0)=E$
by rank eight, so $E\subset V_1$ and $\dim\mathcal W\le1$. A skew map with image
of dimension at most one is zero, so $K^TB(a)=0$ on $U$, and rank eight
gives the assertion.
\end{proof}

\begin{lemma}\label{lem:cl-j}
A linear space of matrices over a field, all of rank at most one, either
has all images in one fixed line or has all rows in one fixed line.
\end{lemma}
\begin{proof}
Write two nonzero members as $w_1e_1^*$ and $w_2e_2^*$. If $w_1,w_2$
are independent, rank at most one of the sum forces $e_1,e_2$ to be
proportional; a third member $w_3e_3^*$ has $w_3$ independent of $w_1$
or of $w_2$, so the same argument makes $e_3$ proportional to $e_1$ or to
$e_2$, hence to both. If no such pair exists, the image line is common.
\end{proof}

\subsubsection{Isotropic lines of a rank-two Gram matrix}

\begin{lemma}\label{lem:cl-k}
Let $A\subset\mathbb P^7_{\mathbb C}$ be an irreducible variety in the
coefficient space on which $G$ has generic rank two, and let $\Bbbk$ be
its function field (or that of its affine cone). Then
$K_0=\ker B$ over $\Bbbk$ is a totally isotropic three-space for the
standard bilinear form on $\Bbbk^8$, and $B$ induces an isometry from
$K_0^\perp/K_0$ onto $\operatorname{Im}G$ with the pairing
$\langle Gx,Gx'\rangle=x^TGx'$. This binary pairing has determinant
class $-1$ and is hyperbolic over $\Bbbk$. If $A$ is real-defined, the
same holds over its real function field; then its two isotropic lines
are individually defined over the reals.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:cp-complex-ranks} gives $\rank G=2\rank B-8$, so
$\rank B=5$ and $K_0$ has dimension three; it is totally isotropic by
the same lemma. Since $\operatorname{Im}B^T=K_0^\perp$, we have
$\operatorname{Im}G=B(K_0^\perp)$ and
$x^TGx'=(B^Tx)^T(B^Tx')$, which is the stated isometry. The standard
form on $\Bbbk^8$ is the orthogonal sum of three hyperbolic planes
containing $K_0$ and of $K_0^\perp/K_0$; its determinant class is $1$,
so that of $K_0^\perp/K_0$ is $-1$. A nondegenerate binary form of
determinant class $-1$ is hyperbolic. For a real-defined $A$ the same
computation runs over the real function field.
\end{proof}

\begin{lemma}\label{lem:cl-c}
Let $S$ be a normal standard graded domain over $\mathbb C$ with
degree-zero part $\mathbb C$, and let $C$ be a symmetric $N\times N$
matrix of homogeneous quadratic elements of $S$ with generic rank two,
whose induced pairing $\langle Cx,Cx'\rangle=x^TCx'$ on its image is
hyperbolic over $\operatorname{Frac}(S)$. Suppose
that the saturated rank-one submodules of $S^N$ along its two isotropic
lines are principal. Then
\begin{equation}\label{eq:cl-extracted}
 C=t\,(pr^T+rp^T)
\end{equation}
with homogeneous $t\in S$ and homogeneous vectors $p,r$ of degrees
$d_p,d_r\ge0$, and $\deg t+d_p+d_r=2$. If moreover
$S=S_\R\otimes_\R\mathbb C$ for a geometrically integral normal
standard graded real domain $S_\R$, the entries of $C$ lie in $S_\R$,
and the pairing is hyperbolic over $\operatorname{Frac}(S_\R)$, then
$p,r,t$ may be taken real, and over $S_\R$
\begin{equation}\label{eq:cl-real-forms}
 C=uu^T-vv^T\qquad\text{or}\qquad C=cb^T+bc^T,
\end{equation}
with $u,v$ homogeneous linear, or $c$ a nonzero constant vector and $b$
homogeneous quadratic.
\end{lemma}
\begin{proof}
The scaling $\sigma_\tau:a\mapsto\tau a$, $\tau\in\mathbb C^*$,
multiplies $C$ by $\tau^2$ and so permutes the two isotropic lines.
The stabilizer of a line has index at most two, and the divisible group
$\mathbb C^*$ has no subgroup of index two, so each saturated module is
$\sigma_\tau$-stable and therefore graded. A principal graded rank-one
module has a homogeneous generator (graded Nakayama at $S_{>0}$); call
the two generators $p,r$. Over the fraction field,
$\operatorname{Im}C$ is spanned by $p,r$, so $C=[p\ r]\,M\,[p\ r]^T$
with $M$ symmetric and invertible; in the basis $(p,r)$ the induced
pairing has Gram matrix $M^{-1}$, and isotropy of $p$ and $r$ makes
$M^{-1}$, hence $M$, antidiagonal: $C=t(pr^T+rp^T)$ with
$0\ne t\in\operatorname{Frac}(S)$. At each
height-one prime both generators are primitive, so their reductions are
nonzero, and $pr^T+rp^T$ has a nonzero reduction in characteristic
zero (if $u\ne0$ and $uv^T+vu^T=0$, a nonzero coordinate of $u$, its
diagonal entry and its row force $v=0$). Hence some entry of
$pr^T+rp^T$ is a local unit, $t$ has no negative height-one valuation,
and normality gives $t\in S$. Homogeneity gives the degree identity.

In the real case the two lines are individually real-defined, so
conjugation preserves each saturated module and changes its generator
by a unit of $S$, a nonzero constant; conjugating twice shows it has
modulus one, and a constant phase makes the generator real. Then $t$ is
real. If $d_p,d_r>0$, both equal one and $t$ is a real constant;
with $u=(tp+r)/\sqrt2$ and $v=(tp-r)/\sqrt2$ one has
$t(pr^T+rp^T)=uu^T-vv^T$. Otherwise one generator is a constant $c$
and the other, multiplied by $t$, is a quadratic $b$.
\end{proof}

\subsubsection{Complex arcs through a quadric stratum}

\begin{lemma}\label{lem:cl-g}
Let $B$ be as in Setting~(T). Split the coefficient space as
$\R^8=W\oplus Z$, $a=(x,z)$, with $w=\dim W\ge4$, put
$q(x,z)=|x|^2+|z|^2$ for Euclidean norms on $W$ and $Z$, and let $\rho$
be a real quadratic form on $Z$. Extend $|\cdot|^2$ complex bilinearly,
and suppose:
\begin{enumerate}
\item[(i)] $G$ vanishes on $\Sigma=\{(x,0):|x|^2=0\}\subset W_{\mathbb C}$;
\item[(ii)] $\rank G\le2$ at every point of
 $V(q,\rho)\subset(W\oplus Z)_{\mathbb C}$.
\end{enumerate}
Then the following hold.
\begin{enumerate}
\item $\operatorname{Im}B(x,0)=E$ for every real $x\in W\setminus\{0\}$,
 and $K^TB(x,z)=T(z)$ for a real linear map $T$ from $Z$ to skew
 matrices. For a real unit $x_*\in W$ the matrix $S=B(x_*,0)$ maps
 $\R^8$ onto $E$, and $\Xi(x)=S^{-1}B(x,0)$ satisfies
 $\Xi(x)^T\Xi(x)=\Xi(x)\Xi(x)^T=|x|^2I$ and $\Xi(x_*)=I$; the operators
 $\Gamma_y=\Xi(y)$, $y\in W$, $y\perp x_*$, satisfy $\Gamma_y^T=-\Gamma_y$
 and $\Gamma_y\Gamma_{y'}+\Gamma_{y'}\Gamma_y=-2\langle y,y'\rangle I$.
\item For every nonzero complex $z_0\in Z_{\mathbb C}$ with $\rho(z_0)=0$,
 either $T(z_0)=0$, or $U=\operatorname{Im}T(z_0)^T\subset\mathbb C^8$ has
 dimension two, is invariant under every $\Gamma_y$, and
 $\tr(\Gamma_y|_U)=0$.
\item If $w\ge5$, $\dim Z\ge2$ and $\rho$ is nondegenerate, then $T=0$
 and $\operatorname{Im}B(a)=E$ for every real $a\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The quadric $|x|^2=0$ in $W_{\mathbb C}$ is irreducible, so by (i)
every entry of $G(x,0)$ is a multiple of $|x|^2$:
$G(x,0)=|x|^2D$ with $D$ real symmetric, positive semidefinite of rank
eight. All real $x\ne0$ in $W$ give the same image $\operatorname{Im}D$,
which is $E$ by Lemma~\ref{lem:cl-b}(1). Thus $K^TB(x,0)=0$ and
$K^TB(x,z)=K^TB(0,z)=T(z)$, skew by \eqref{eq:cl-setting}. Since
$SS^T=G(x_*,0)=D$, we get $\Xi(x)\Xi(x)^T=|x|^2I$; for square matrices
also $\Xi(x)^T\Xi(x)=|x|^2I$. Polarizing at $x_*+y$ and $y+y'$ gives the
relations for $\Gamma_y$.

(2) Fix also a nonzero complex $x_0\in W_{\mathbb C}$ with $|x_0|^2=0$.
As the gradient of $|x|^2$ at $x_0$ is nonzero, there is an analytic
arc $x(t)=x_0+O(t^2)$ with $|x(t)|^2=-t^2|z_0|^2$, so
$a(t)=(x(t),tz_0)\in V(q,\rho)$ and $G(a(0))=0$ by (i). The coefficient
of $t$ in $G(a(t))$ is
$G_1=B(x_0,0)B(0,z_0)^T+B(0,z_0)B(x_0,0)^T$. The three-minors of
$G(a(t))$ vanish by (ii), so their $t^3$ coefficients give
$\rank G_1\le2$. In the splitting $V=E\oplus E^\perp$ the lower
diagonal block of $G_1$ is zero and its off-diagonal block is
$B(x_0,0)T(z_0)^T$. A symmetric block matrix whose lower diagonal
block is zero has rank at least twice the rank of its off-diagonal
block, hence
\begin{equation}\label{eq:cl-null-collapse}
 \rank\bigl(\Xi(x_0)T(z_0)^T\bigr)\le1 .
\end{equation}
Suppose $T(z_0)\ne0$. Then $U=\operatorname{Im}T(z_0)^T$ has positive
even dimension $r$, and by \eqref{eq:cl-null-collapse} $\Xi(x_0)|_U$ has
rank at most one for every null $x_0$. The entries of
$\bigwedge^2\Xi(x)|_{\wedge^2U}$ are quadratic and vanish on the
irreducible quadric $|x|^2=0$, so they are multiples of $|x|^2$;
evaluation at $x_*$ gives
$\bigwedge^2\Xi(x)|_{\wedge^2U}=|x|^2\operatorname{incl}_{\wedge^2U}$.
Differentiating at $x_*$ in a direction $y\perp x_*$ gives
$\Gamma_yu\wedge v+u\wedge\Gamma_yv=0$ for $u,v\in U$, and the
components outside $U$ show $\Gamma_yU\subset U$. If $r\ge3$, the
induced action of $\operatorname{End}(U)$ on $\wedge^2U$ is faithful
(a third basis vector detects each off-diagonal entry, and diagonal
entries with $d_i+d_j=0$ for all pairs vanish), so $\Gamma_y|_U=0$,
contrary to $\Gamma_y^2=-|y|^2I$. Hence $r=2$, and the identity says
$\tr(\Gamma_y|_U)=0$.

(3) If $T(z_0)\ne0$, choose orthonormal $y_1,\dots,y_4\in W$
orthogonal to $x_*$ and put $\Gamma_i=\Gamma_{y_i}$. By (1) and (2),
$\tr\bigl((\Gamma_i|_U)(\Gamma_j|_U)\bigr)=-2\delta_{ij}$, so the four
restrictions are linearly independent; but they lie in the
three-dimensional space of traceless endomorphisms of $U$. Hence
$T(z_0)=0$ for every complex null vector of $\rho$. These span
$Z_{\mathbb C}$ when $\rho$ is nondegenerate and $\dim Z\ge2$, so
$T=0$, $K^TB=0$, and rank eight gives the image.
\end{proof}

\subsection{Small supports and the residue-image incidence}
\label{sec:si-support-incidence}

We use the normalization of Section~\ref{sec:coherent-transpose}:
$\nu\in\{7,8\}$, $k=16-\nu$, and the lower pencil
$P(Y):\R^\nu\to\R^k$ is linear and generically injective for
$Y\in X^\perp$, extended by $P(X)=0$; $N_g$ and $B(a)g=N_ga$ are as in
\eqref{eq:cp-N}. By Lemma~\ref{lem:cp-L20}, for fixed real coefficient
and output subspaces $U,T$,
\begin{equation}\label{eq:si-fixed-output}
 P(Y)U\subset T\text{ for all }Y,\quad U\ne0
 \quad\Longrightarrow\quad T=\R^k.
\end{equation}

\subsubsection{Four- and five-dimensional quadratic supports}

For a simple pole along a real irreducible polynomial $f$ (a quadric or
a quartic), let $W$ be its nonzero skew residue over the fraction field
of $\R[Y]/(f)$. Its \emph{real support} is the smallest constant real
coefficient subspace whose extension to $\mathbb C$ or to the residue
field contains $\operatorname{Im}W$; when $f$ splits over $\mathbb C$, it
contains the residue images on both geometric components.

\begin{lemma}\label{lem:si-small-support}
A simple quadratic pole component with rank-two residue cannot have
real support of dimension at most five, whatever other polar factors
are present.
\end{lemma}
\begin{proof}
Let the support lie in a fixed real $d$-space $U$. At the prime $(Q)$
the kernel of $P|_U$ contains the rank-two residue image, so the
rectangular Smith form has at least two positive valuations and every
maximal $d$-minor of $P|_U$ is divisible by $Q^2$. Some such minor is
nonzero by generic injectivity, and has degree $d$; thus $d\ge4$.

If $d=4$, all maximal minors are constant multiples of $Q^2$, so their
Pl\"ucker vector has a constant direction and $P(Y)U$ is one fixed
real four-space, first generically, and then, the projection to a
complement being polynomial, for every $Y$. This
contradicts \eqref{eq:si-fixed-output}, as $k\ge8$.

If $d=5$, the maximal minors give
\begin{equation}\label{eq:si-linear-plucker}
 \bigwedge\nolimits^5(P(Y)|_U)=Q(Y)^2\ell(Y)
\end{equation}
with $\ell$ a nonzero real linear map into $\bigwedge^5\R^k$. Its
generic values are decomposable, and, the Pl\"ucker relations being
polynomial, so are all its values. Two independent decomposable five-vectors with
decomposable sum span five-spaces meeting in dimension four. Fix two
members, with intersection $T_0$ and sum $T_1$: a third member meeting
both in dimension four contains $T_0$ or lies in $T_1$, and a member
containing $T_0$ but not in $T_1$ meets a member in $T_1$ not
containing $T_0$ in dimension at most three, whereas any two members
meet in dimension four. So the five-spaces are
constant, or all contain the four-space $T_0$, or all lie in the
six-space $T_1$. The first and last contradict
\eqref{eq:si-fixed-output}. In the second, $P|_U$ modulo $T_0$ is a
linear family of matrices of rank at most one, generically and then
everywhere by its two-minors. By Lemma~\ref{lem:cl-j} either all
$P(Y)U$ lie in a fixed five-space, or a fixed four-space $U_0\subset U$
has $P(Y)U_0\subset T_0$ for all $Y$; both violate
\eqref{eq:si-fixed-output}.
\end{proof}

\begin{proposition}[Isolated skew corrections]\label{prop:si-isolated-skew}
Let $U\subset\R^\nu$ be a fixed real coefficient space of dimension at
most five, and write $P_U=P|_U$ in a fixed orthonormal basis of $U$.
If $\Gamma(Y)$ is a rational skew-symmetric endomorphism of $U$ and
$P_U(Y)\Gamma(Y)$ is polynomial, then $\Gamma$ has no pole along an
irreducible real quadratic.
\end{proposition}
\begin{proof}
If $\Gamma$ had a pole of order $e>0$ at a quadratic $Q$, its leading
coefficient $W=(Q^e\Gamma)\bmod Q$ would be nonzero and skew, hence of
rank at least two, and polynomiality of $P_U\Gamma$ gives $P_UW=0$
modulo $Q$. So $P_U$ has corank at least two
there and every maximal minor is divisible by $Q^2$. The degree count,
the constant-output case and the Pl\"ucker argument for $d=5$ in the
proof of Lemma~\ref{lem:si-small-support} then apply unchanged, each
giving a nonzero fixed coefficient subspace mapped by $P$ into a proper
fixed output space, contrary to \eqref{eq:si-fixed-output}.
\end{proof}

\subsubsection{A real-irreducible quartic has full real support}

\begin{lemma}\label{lem:si-quartic-support}
For $\nu=8$, a simple real-irreducible quartic pole has real residue
support of dimension eight, also when it splits into two conjugate
complex quadratics.
\end{lemma}
\begin{proof}
Let the quartic be $f$. Lemma~\ref{lem:cp-dvr-budget} and
$\deg\det P=8$ give $\det P=cf^2$ with $c\ne0$; the nonzero simple skew
residue has positive even rank, and the same budget forces rank two and
Smith exponents $(1,1,0^6)$ at $(f)$. Every seven-minor is divisible
by $f$, so $P^\sharp=\operatorname{adj}P/(cf)$ is a homogeneous cubic
polynomial matrix with $P^\sharp P=PP^\sharp=fI$, and modulo $f$ its
image is the two-dimensional kernel of $P$, which contains the image of
the rank-two residue $W$ and therefore equals it. If a constant real row $b^T$ annihilates the real support
of $W$, it annihilates $P^\sharp$ modulo $f$; the entries of
$b^TP^\sharp$ have degree three $<\deg f$, so $b^TP^\sharp=0$, and
multiplying by $P$ gives $fb^T=0$, so $b=0$.
\end{proof}

\subsubsection{Dimension and rank of the closed image}

From now on $\nu=k=8$ and $H=\Lambda^{-1}$ is indefinite. Put
$h(a)=a^THa$ and $G(a)=B(a)B(a)^T$. Fix one irreducible complex pole
hypersurface $Z\subset\mathbb P(X^\perp_{\mathbb C})=\mathbb P^{14}$
with generic residue rank two, let $\mathcal I$ be the closure of its
projectivized residue-image bundle in $Z\times\mathbb P^7$, and let $A$
be the image of $\mathcal I$ in $\mathbb P^7$. Both are irreducible,
$\dim\mathcal I=13+1=14$ (the fibres over $Z$ are projective lines);
write $\alpha=\dim A$ and let $s$ be the generic
rank of $B(a)$ on $A$; we say that the pole component has \emph{type}
$(\alpha,s)$.

\begin{lemma}\label{lem:si-incidence}
One has $4\le s\le\alpha\le5$. Moreover $A$ has no real point,
$A\subset V(h)$, and $\rank G(a)=2\rank B(a)-8$ for every nonzero
complex $a$.
\end{lemma}
\begin{proof}
The rank identity and $s\ge4$ are Lemma~\ref{lem:cp-complex-ranks}. The
residue identities \eqref{eq:cp-residue} give $A\subset V(h)$, so
$\alpha\le6$, and put every fibre of $\mathcal I\to A$ inside
$L_a=\{[Y]\in\mathbb P^{14}:P(Y)a=0\}$. The map $Y\mapsto P(Y)a$ has
transpose $B(a)$ (as $P(X)=0$), so generically $\dim L_a=14-s$; the
generic fibre has dimension $14-\alpha$, whence $s\le\alpha$. The
minors giving $\rank B\le\alpha$ vanish generically on $A$, hence on
all of $A$; a nonzero real coefficient gives rank eight
(Lemma~\ref{lem:cp-L20}), so $A$ has no real point. If $\alpha=6$, $A$
would be the irreducible sixfold $V(h)$, which has real points since
$h$ is indefinite. Hence $\alpha\le5$.
\end{proof}

\subsubsection{Full real support with \texorpdfstring{$\alpha=5$ and $s=4$}{α = 5 and s = 4}}

\begin{proposition}\label{prop:si-five-four}
Let a simple irreducible real quadratic or quartic pole have total
real residue support eight. If a complex residue-image component has
$\alpha=5$ and $s=4$, then $\operatorname{Im}B(a)=E_X$ for every real
$a\ne0$.
\end{proposition}
\begin{proof}
The rank identity makes $G=0$ on the image $A$. If the real pole
polynomial is geometrically irreducible, conjugation preserves its
unique component, so $A$ is real-defined, and its span, a real-defined
space containing the residue image, is $\mathbb P^7$ by total support
eight. For such $A$ the bound $\deg A\ge1+\operatorname{codim}A$ for
nondegenerate varieties \cite[p.~1, $(*)$]{EGHP2004} gives
$\deg A\ge3$, and a generic transverse real complementary plane meets
the real-pointless $A$ in conjugate pairs, so $\deg A\ge4$. If every
entry of $G$ is a multiple of $h$, evaluation at a nonzero real
$h$-null vector contradicts rank eight. Otherwise choose a real entry
$f$ independent of $h$. The complete intersection $V(h,f)$ has degree
four and contains $A$; being Cohen--Macaulay it is unmixed, and since
$\deg V(h,f)=4\le\deg A$, $A$ is its only component, with multiplicity
one, so $(h,f)$ is generically reduced and unmixed, hence radical, and
its degree-two part is $\Span(h,f)$.
Lemma~\ref{lem:scalar-span-fixed-image} and
Remark~\ref{rem:scalar-span-radial} give the claim.

Otherwise the real pole polynomial, being real irreducible, has exactly
two conjugate irreducible factors, with images $A,\overline A$ spanning
$U,\overline U$; total real support eight means
$U+\overline U=\mathbb C^8$. Both images are fivefolds on which $G$
vanishes. Put $d=\dim_{\mathbb C}U$. If $d\le6$, then, $A$ being a
fivefold, $d=6$ and $A=\mathbb P(U)$, and
$U\cap\overline U$ is conjugation-invariant of dimension at least four,
so it contains a real point of $A$, contrary to
Lemma~\ref{lem:si-incidence}. If $d=7$, $h|_U$ has rank at least
six and its irreducible quadric fivefold is $A$; the spans are distinct
hyperplanes $\ell=0$, $\overline\ell=0$, and the two quadrics exhaust
the degree-four complete intersection $V(h,\ell\overline\ell)$, their
reduced union by unmixedness, whose quadratic ideal has scalar span
two; Lemma~\ref{lem:scalar-span-fixed-image} and
Remark~\ref{rem:scalar-span-radial} apply again. If $d=8$
and $A=\overline A$, the first paragraph applies; if $d=8$ and they are
distinct, each has degree at least three \cite[p.~1, $(*)$]{EGHP2004},
so an entry $f$ independent of $h$ would put a union of degree at least
six inside $V(h,f)$ of degree four, and all entries are multiples of
$h$, already excluded.
\end{proof}

On a nonempty real open set of anchors this gives
\eqref{eq:m03-ck} by Lemma~\ref{rem:m03-scope}, so
Lemma~\ref{lem:m03-closed-kernel} applies, and
Proposition~\ref{prop:gramconditional}(2) makes $R$ Clifford
(Section~\ref{sec:assembly}).

\subsubsection{Saturated fibres}

\begin{lemma}\label{lem:si-saturated-fibres}
For the incidence above, suppose $\alpha=s$. For generic $a\in A$ the
fibre $\mathcal I_a$ is the whole projective linear space $L_a$.
Consequently two distinct complex pole hypersurfaces with this equality
cannot have the same residue image.
\end{lemma}
\begin{proof}
The closed fibre $\mathcal I_a\subset L_a$ has dimension
$14-\alpha=14-s=\dim L_a$ at a generic point, and a proper closed subset
of an irreducible projective linear space has smaller dimension. If two
pole incidences had the same image and satisfied the equality, their
fibres would agree over a common dense open subset of $A$, so their
irreducible closures, and their projections to $\mathbb P^{14}$, would
agree, and the two pole hypersurfaces would coincide.
\end{proof}

\providecommand{\AQisolatedref}{Proposition~\ref{prop:si-isolated-skew}}
\subsection{Aligned quadratic families and two quadratic poles}
\label{sec:aq-two-poles}

We work at Jacobi rank eight and, as in the proof of
Theorem~\ref{thm:conjA} in Section~\ref{sec:assembly}, assume
throughout this subsection and Appendix~\ref{sec:ps-proper-supports} that
$R$ is not Clifford. We consider the eleven patterns with a reduced
eigenvalue of multiplicity seven that Theorems~\ref{thm:A},
\ref{thm:D} and~\ref{thm:E} leave open, namely $(7,5,3)$, $(7,4,4)$,
$(7,4,3,1)$, $(7,4,2,2)$, $(7,4,2,1,1)$, $(7,4,1^4)$, $(7,3,3,2)$,
$(7,3,3,1,1)$, $(7,3,2,2,1)$, $(7,3,2,1^3)$ and $(7,3,1^5)$, where
$\Lambda$ is not a multiple of the identity. At a
regular unit anchor $X$, let $E=\operatorname{Im}\Jac_X$,
$\mathcal K=\ker\Jac_X$, with orthonormal frames $M_X,K_X$; write
$Y=M_Xv+u\in X^\perp$ with $u\in\mathcal K\cap X^\perp$, and
$M_Y=M_XF(Y)+K_XP(Y)$, $H=\Lambda^{-1}$. The lower pencil $P$ is linear
and generically invertible with radial row $-v^T$; the transpose pencil
$B(a)$, $B(a)^TY=P(Y)a$, is as in Appendix~\ref{sec:common-lemmas}. We
use the cross matrix $T(X,Y)$ and its reduced denominator
$D(X,Y)$ of Proposition~\ref{prop:rp-intrinsic-denominator}: $D$ is
bihomogeneous, shear invariant and has no factor in one slot only, and
if $D$ is quadratic in each slot, it is a nonnegative
symmetric biquadratic sectional form $D(X,Y)=\langle A_XY,Y\rangle$
of an auxiliary curvature family $A$. Branch arguments take place on a
nonempty real open anchor region as in Lemma~\ref{lem:asm-partition};
a branch is \emph{sole-quadratic} if its reduced denominator is one real
quadric $Q$ and \emph{two-quadratic} if it is $Q_1Q_2$. Besides an aligned
transpose pencil (Section~\ref{sec:coherent-transpose}), we call a
semidefinite quadric $Q(X,\cdot)$ \emph{aligned} if it vanishes on
$\ker\Jac_X$, and a quadratic family $A$ \emph{aligned} if
$\operatorname{Im}A_X\subset E_X$.

\subsubsection{A single quadratic denominator}

The partners $Y$ of a fixed real anchor $X$ with
$\operatorname{Im}\Jac_X\cap\operatorname{Im}\Jac_Y=0$ (disjoint pairs)
form a nonempty open set:
the proof of \cite[Lemma~2(1), p.~7 of arXiv:math/0204258v2]{Nik2005}
fixes an arbitrary unit $X$ before proving openness and density in $Y$;
and $T$ is regular near such a pair.

\begin{lemma}\label{lem:aq-affine-anchor}
Suppose the intrinsic denominator is quadratic in each slot. Fix a regular unit $X$ and put
$Q(Y)=D(X,Y)$. Suppose $Q$ is unchanged by translations in a real
subspace $U\subset X^\perp$ and the full coherent factor is affine in
those directions. Then $A_V=c(V)A_X$ for $V\in\R X+U$, where $c$ is a
positive definite quadratic form with $c(X)=1$.
\end{lemma}
\begin{proof}
First, no nonzero real $V$ has $D(V,Y)\equiv0$. Otherwise
nonnegativity in the first slot gives $D(V+tZ,Y)=t^2D(Z,Y)$; with the
polynomial matrix $\widetilde T=DT$, at a disjoint pair $(V,Y)$ the
coefficient of $t^2$ in $\widetilde T(V+tZ,Y)$ is $D(Z,Y)T(V,Y)$. An irreducible
factor $p(Y)$ of a reduced denominator of an entry of $T(V,Y)$
then divides $D(Z,Y)$ for $Z$ in a Zariski-dense set; reducing $D$
modulo $p$ over the domain $\R[Y]/(p)$ gives $p\mid D$ in $\R[Z,Y]$, a
factor in one slot only, excluded by
Proposition~\ref{prop:rp-intrinsic-denominator}. So $T(V,Y)$
is polynomial and homogeneous linear in $Y$. Write
$T(V,Y)=M'_Y\Lambda M_V^T$ with a fixed real factor
$\Jac_V=M_V\Lambda M_V^T$, as in the proof of
Proposition~\ref{prop:rp-intrinsic-denominator}. Then
$M'_Y=T(V,Y)M_V(M_V^TM_V)^{-1}\Lambda^{-1}$ is linear in $Y$, and
$\Jac_Y=M'_Y\Lambda M'^T_Y$ on a dense set of $Y$, hence for all $Y$;
$M'_Y$ is injective for real $Y\ne0$ because $\Jac_Y$ has rank eight. So
Proposition~\ref{prop:gramconditional}(1) makes the tensor Clifford, a
contradiction.

For $V\in\R X+U$, affineness gives $M_{Y+tV}=M_Y+tC_V(Y)$ with $C_V$
independent of $t$, invariant under translations in $\R X+U$, and
rational with poles only on $Q$. The quadratic coefficient gives
$C_V\Lambda C_V^T=\Jac_V$. For a fixed real factor $M_V^0$ of $\Jac_V$
write $C_V(Y)=M_V^0R_V(Y)$ with $R_V\Lambda R_V^T=\Lambda$; both $R_V$
and $R_V^{-1}=\Lambda R_V^T\Lambda^{-1}$ have poles only on $Q$, and
$R_V(Y+tV)=R_V(Y)$. So $M'_Y=M_YR_V(Y)^{-1}$ satisfies
$M'_{Y+tV}=M'_Y+tM_V^0$ and $M'_Y\Lambda M'^T_Y=\Jac_Y$, and uniqueness
in Proposition~\ref{prop:rp-intrinsic-denominator} gives
$T(V,Y)=M'_Y\Lambda M_V^{0T}$. The factor $M'$ is coherent at
$V$ with poles only on $Q$, and it has a pole: otherwise $M'_Y$,
homogeneous of degree one without poles, would be linear in $Y$, a
global linear factor of $\Jac$ injective at every real $Y\ne0$, and
Proposition~\ref{prop:gramconditional}(1) would make the tensor Clifford. Its denominator divides the
nonzero quadratic $D(V,Y)$, so $D(V,Y)=c(V)Q(Y)$; nonnegativity gives
$c(V)>0$ for $V\ne0$, and evaluation at a $Y_0$ with $Q(Y_0)>0$ shows
that $c$ is quadratic.
\end{proof}

\begin{proposition}\label{prop:aq-whole-aligned}
Suppose the intrinsic denominator is one quadric with a simple pole,
$D(X,Y)=\langle A_XY,Y\rangle$. Then $A\succeq0$ with
$\operatorname{Im}A_X=E_X$ cannot hold at every anchor $X$ of a
nonempty real open region.
\end{proposition}
\begin{proof}
Fix a generic regular unit $X$ in the region, so that $D(X,\cdot)$ is the reduced denominator. Image inclusion
holds for all $z$ by continuation of the spectral projector identities,
so Lemma~\ref{lem:dq-common-coefficient} gives $A_z=M_zCM_z^T$ with
$C>0$ and $Q(Y)=v^TCv$. The inequality
$\lambda_{\min}(C)\norm{M_z}_F^2\le\tr A_z$ bounds the partner on the
regular real unit sphere. Write $F(v,u)=n(v,u)/Q(v)$ with $n$
homogeneous cubic; under $v\mapsto tv$ its terms of bidegrees $(0,3)$
and $(1,2)$ would give poles of orders two and one, so boundedness
removes them, and $F$ is affine in all seven $u$ directions.

Lemma~\ref{lem:aq-affine-anchor} gives $A_V=c(V)A_X$ on $\mathcal K$. On the
regular locus, Cauchy--Binet and the scaled spectrum give
$e_8(A_z)=\det C\det(M_z^TM_z)=\det C\,\norm z^{16}$, where $e_8$ is the
sum of principal eight-minors; this polynomial identity holds
everywhere, and on $\mathcal K$ it gives $c(V)^8=\norm V^{16}$, so, $c$ being
positive, $c(V)=\norm V^2$. The symmetry
$\langle A_VY,Y\rangle=\langle A_YV,V\rangle$ of the sectional form yields
$P(Y)CP(Y)^T=(v^TCv)I$. At $v=0$ positivity of $C$ gives $P=0$, so
$P=P(v)$, and $P(v)^TP(v)=(v^TCv)C^{-1}$ for $v\ne0$. At $u=0$ the Gram
determinant identity and positivity give
\[
 \norm v^{16}=\det\bigl(F(v)^TF(v)+(v^TCv)C^{-1}\bigr)
 \ge\frac{(v^TCv)^8}{\det C},
\]
so the largest eigenvalue of $C$ is at most their geometric mean,
$C=\gamma I$, and equality gives $F(v)=0$. Affineness writes
$F(v,u)=L_u(v)$ with $L$ linear in $u$ and $L_u(tv)=L_u(v)$. At
$xX+u+tM_Xv$ the upper frame block is $xI+L_u(v)$ and the lower block
is $tP(v)$; the polynomial limit of $A=\gamma MM^T$ as $t\to0$ gives
$(xI+L_u(v))(xI+L_u(v))^T=(x^2+\norm u^2)I$, and the transpose product
is the same. Adding the lower Gram gives the full radial Gram, and
Proposition~\ref{prop:gramconditional}(2) makes $R$ Clifford, a
contradiction.
\end{proof}

\subsubsection{Two quadratic poles and semidefinite families}

\begin{proposition}\label{prop:aq-semidefinite-two}
Suppose the denominator at rank eight is $Q_1Q_2$, with distinct real
irreducible semidefinite quadrics. There is no nonzero quadratic
curvature family $A\succeq0$ with
$\operatorname{Im}A_z\subset\operatorname{Im}\Jac_z$ for every real
$z\ne0$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:dq-common-coefficient} gives $A_z=M_zCM_z^T$ with
$C\succeq0$ of rank $r\ge1$ and $\Omega HC-CH\Omega$ polynomial, so
Lemma~\ref{lem:dq-block-normal-form} applies: with $r'=8-r$ and blocks
$U_1,U_2,U_3,U_4$ of dimensions $r-n_0,n_0,n_0,r'-n_0$,
$n_0\le\min(r,r')\le4$,
the polar part has the form \eqref{eq:dq-whole-blocks}. Write $P_2$ for
the columns of the normalized $P$ on $U_2$; the third block column of
$P\Omega$ is $P_2\Psi$. This skew block has no pole along a real
irreducible quadratic. Indeed, if $S_0$ is the constant, possibly
nonorthogonal, normalizing change of coefficients, then
$P_2(Y)=P(Y)S_0|_{U_2}$, so $P_2$ is $P$ restricted to the fixed real
coefficient space $U'=S_0U_2$, of dimension $n_0\le4$. At such a pole the
leading Laurent coefficient of $\Psi$ is nonzero and skew, hence of
rank at least two, and $P_2$ annihilates it modulo the quadratic; so $P|_{U'}$
has corank at least two there, which the proof of \AQisolatedref{}
excludes: for $n_0\le3$ by the degree count, and for $n_0=4$ because
$P(Y)U'$ would be one fixed four-space, contrary to
\eqref{eq:si-fixed-output}. Subtract the polynomial block. The
remaining polar blocks are $Z$ and the skew block on $U_2+U_4$, of
dimension $r'$. Diagonalizing $H_0$ splits $Z$ into blocks on its nonzero
eigenspaces, each definite for the indefinite $H$ and so of dimension
at most seven; the last block also has dimension at most seven.

These blocks have disjoint supports of total dimension
$(r-n_0)+r'\le8$, and each product with its column subpencil of $P$ is
polynomial. \AQisolatedref{} therefore permits at most
one pole-bearing block, of size six or seven, and both $Q_1,Q_2$ occur
in it. At each prime, skewness requires at least two positive Smith
exponents of that generically injective linear subpencil
(Lemma~\ref{lem:dq-block-degree} with $e=1$), so $Q_1^2Q_2^2$ divides
every maximal minor, of degree at most seven, while $Q_1^2Q_2^2$ has
degree eight and some maximal minor is nonzero: a contradiction.
\end{proof}

\subsubsection{Descent and alignment of the two components}

Work over the field $\R(X)$. Let $\mathcal C$ be a set of geometric
factors of $D$, that is, irreducible factors over an algebraic closure
of $\R(X)$, of total $Y$-degree two, that is invariant under the Galois
group. Their product, normalized so that a chosen nonzero coefficient
equals $1$, is Galois-invariant and so has coefficients in $\R(X)$;
clearing denominators and dividing by the content in $\R[X]$ gives, by
Gauss's lemma, a real polynomial factor $\mathcal Q(X,Y)$ of $D$ of
$Y$-degree two. Every irreducible factor of the
bihomogeneous $D$ is bihomogeneous. Under $Y\mapsto Y+tX$ a factor maps
to a factor of $D$ with the same highest $Y$-degree part; being
bihomogeneous, the image factor equals that part, so the factor is
invariant, and likewise in the other slot. The shears generate
$(X,Y)\mapsto(tX,t^{-1}Y)$, forcing equal degrees, and
$(X,Y)\mapsto(Y,-X)$, giving symmetry in bidegree $(2,2)$; this extends
to descended products, factor by factor. At a generic real anchor $\mathcal Q(X,\cdot)$ is a real
quadratic factor of $D_X$, which is $Q^2$ or $Q_1Q_2$ by
Proposition~\ref{prop:rp-denominator-types}, so $\mathcal Q(X,\cdot)$ is
proportional to a semidefinite quadric; semidefiniteness extends to all
fibres by continuity. If $\mathcal Q(X_0,\cdot)\ge0$ and $\mathcal Q(X_0,Y)>0$, then
$\mathcal Q(Y,X_0)=\mathcal Q(X_0,Y)>0$ by symmetry, so the semidefinite fibre
$\mathcal Q(Y,\cdot)$ is nonnegative; such $Y$ are dense. So
$\mathcal Q$ is the sectional form of a nonnegative curvature family,
which is aligned if its factors are aligned at generic anchors. As in
Remark~\ref{rem:asm-galois}, algebraic invariants of geometric factors
(ranks, degrees, spans) persist under generic specialization.

\begin{proposition}\label{prop:aq-two-structure}
On a two-quadratic branch, both quadrics are aligned, the
intrinsic denominator $D$ is irreducible over
$\R[X,Y]$, and its geometric factors have equal algebraic invariants.
The case in which both quadrics have rank eight is excluded.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:cp-dvr-budget}, $Q_1^2Q_2^2$ divides $\det P$, and
both have degree eight, so $\det P=cQ_1^2Q_2^2$. At $v=0$ the
radial row vanishes, so $Q_1(0,u)Q_2(0,u)=0$ identically. One of the
two restrictions is identically zero, and semidefiniteness puts that
real subspace in its radical, so at least one quadric is aligned. If
exactly one is aligned, the geometric factors vanishing on $\ker\Jac_X$ form
a rational, Galois-invariant collection of total degree two (a
rank-two real semidefinite quadric contributes both conjugate linear
factors or neither, since a complex linear form vanishes on a real
subspace exactly when its conjugate does), and the descent gives a
nonzero nonnegative aligned family, contrary to
Proposition~\ref{prop:aq-semidefinite-two}. So both are aligned.

A proper real factor of $D$ would specialize to a divisor of $Q_1Q_2$
of degree two (factors in one slot only are excluded), and the same shear and
sign argument would give an aligned family excluded by
Proposition~\ref{prop:aq-semidefinite-two}. So $D$ is
irreducible over $\R[X,Y]$, its primitive fibre is irreducible over
$\R(X)[Y]$, and its geometric factors form one Galois orbit, whose
degrees, ranks, support dimensions and incidence invariants are equal;
by Remark~\ref{rem:asm-galois} these equalities persist at generic
anchors of the branch. In particular a geometric
degree list $2,1,1$ is impossible, and so is a geometrically irreducible
quartic, since absolute irreducibility persists on a nonempty
Zariski-open set of specializations meeting the branch, where
$D_X=Q_1Q_2$. This leaves two quadratics or four lines.

Finally, if both aligned quadrics have rank eight, then
$\det P(v,u)=cQ_1(v)^2Q_2(v)^2\ne0$ for real $v\ne0$. For a fixed
nonzero real $a$ the map $v\mapsto P(v,0)a$ is an isomorphism of
eight-spaces; if $P(0,u)a\ne0$, the vector $v\ne0$ with $P(v,0)a=-P(0,u)a$ gives
$P(v,u)a=0$, contradicting the determinant identity. So $P(0,u)=0$, the
full transpose image is $E_X$, and on the real open branch
Lemmas~\ref{rem:m03-scope} and~\ref{lem:m03-closed-kernel} and
Proposition~\ref{prop:gramconditional}(2) make $R$ Clifford, contrary
to our assumption.
\end{proof}

\subsection{Quadratic poles with proper coefficient support}
\label{sec:ps-proper-supports}

Retain the notation of Appendix~\ref{sec:aq-two-poles}, including
sole-quadratic and two-quadratic branches. For a simple real
irreducible quadratic pole $Q$, let $U\subset\R^8$ be the real
support (Appendix~\ref{sec:si-support-incidence}) of its skew residue,
$d=\dim U$. The residue has rank two: it is skew, so its rank is even;
$Q$ raised to that rank divides $\det P$, of degree eight
(Lemma~\ref{lem:cp-dvr-budget}), so the rank is at most four; and rank
four is excluded by Proposition~\ref{prop:sr4-exclusion}. For each
geometric pole component let $A$ now denote the closed projective
residue image,
$\alpha=\dim A$, $s(a)=\rank B(a)$, and $G(a)=B(a)B(a)^T$.
Lemmas~\ref{lem:si-incidence} and~\ref{lem:cp-complex-ranks} give
\[
 4\le s(a)\le\alpha\le5\quad(a\in A),\qquad
 A\subset V(a^THa),\qquad \rank G(a)=2s(a)-8,
\]
and $A$ has no real points. Supports $d\le5$ are excluded by
Lemma~\ref{lem:si-small-support}; this subsection treats $d=6,7$,
including rank-two real quadrics that split over $\mathbb C$.

\subsubsection{Six-dimensional support}

\begin{proposition}\label{prop:ps-six-structure}
If $d=6$, then $H|_U$ is definite, and with $h=\pm H|_U$ chosen
positive definite one has $G(a)=h(a)D$ on $U$ with $D\succeq0$ of rank eight and image $E$.
The pole quadric $Q$ is proportional to $Y^TDY$, has rank eight and has
kernel $\mathcal K\cap X^\perp$. Two distinct quadratic poles cannot both have support
dimension six.
\end{proposition}
\begin{proof}
$H|_U\ne0$, since a nondegenerate eight-form has no totally isotropic
six-space, so its projective null locus in $\mathbb P(U_{\mathbb C})$
has dimension four and each residue image fills a component. If the
restricted rank is at least three this quadric is irreducible, and an
indefinite or degenerate real restriction would give a real point; at
ranks one or two every hyperplane component contains the nonzero real
radical, contrary to the absence of real points in either case. So
$H|_U$ is definite of rank six. The image is its whole null quadric,
$\alpha=s=4$, so $G=0$ there, and, each entry vanishing on the
irreducible quadric $h=0$, quadratic divisibility gives $G=hD$; evaluation at a real
$a\ne0$ makes $D$ positive semidefinite of rank eight. All $B(a)$,
$a\in U\setminus0$, have the image $\operatorname{Im}D$, which is $E$
by Lemma~\ref{lem:cl-b}(1).

Contraction and polarization give $(P(Y)|_U)^T(P(Y)|_U)=(Y^TDY)H_0$
with $H_0>0$ representing $h$. Modulo $Q$ the restricted pencil has
corank at least two, so its Gram determinant vanishes and
$Q\mid(Y^TDY)^6$; equal degrees make $Q$ proportional to $Y^TDY$, and
$\operatorname{Im}D=E$ gives its rank and kernel. For two six-spaces,
evaluating $G=h_iD_i$ at a real nonzero vector of their intersection
(two six-spaces in $\R^8$ meet in dimension at least four) makes $D_1,D_2$, and so the two quadrics, proportional; proportional quadrics define
the same pole.
\end{proof}

\begin{proposition}\label{prop:ps-six-exclusion}
No sole-quadratic or two-quadratic branch has a component of
support dimension six.
\end{proposition}
\begin{proof}
For a sole quadratic, Proposition~\ref{prop:ps-six-structure} gives
an aligned auxiliary family of rank eight on the branch, excluded by
Proposition~\ref{prop:aq-whole-aligned}. For two quadrics there is at
most one six-support component; it has rank eight, so it is
geometrically irreducible. Its support dimension is intrinsic (multiply
the frame-free cross matrix by the pole factor, reduce at its generic
point and take the constant span of the image, which equals the
coefficient support dimension in any eigenframe), so the Galois
automorphisms permuting the geometric factors over $\R(X)$
(Remark~\ref{rem:asm-galois}) preserve it and the degree. A nontrivial
conjugate of this factor would be the other quadric, also of support
six, which is impossible; so the factor descends over $\R(X)$, and
primitive descent and the shear argument of
Appendix~\ref{sec:aq-two-poles} give a nonzero nonnegative aligned
family, excluded by Proposition~\ref{prop:aq-semidefinite-two}.
\end{proof}

\subsubsection{Seven-dimensional support with transpose rank four}

\begin{lemma}\label{lem:ps-seven-rank-four}
Suppose $d=7$ and the generic transpose rank on the residue image
components is four. Then the quadratic entries of $G|_U$ span at most
two scalar forms, $\operatorname{Im}B(a)=E$ for every real nonzero
$a\in U$, and $Q$ has rank eight and kernel $\mathcal K\cap X^\perp$.
\end{lemma}
\begin{proof}
Put $h=H|_U$, of rank at least six; $G=0$ on the residue image. If $Q$
is geometrically irreducible, its image is real, irreducible and spans
$\mathbb P(U_{\mathbb C})=\mathbb P^6$. If $\alpha=5$ it is the whole
$h$-quadric and every entry of $G$ is a multiple of $h$. If $\alpha=4$,
its degree is at least three \cite[p.~1, $(*)$]{EGHP2004}
and even, since a generic real complementary plane meets it in
conjugate pairs; an entry $f$ of $G$ independent of $h$ puts it in the
degree-four complete intersection $(h,f)$, so its degree is four and it
exhausts that intersection with its scheme structure (unmixed, generically reduced), so all entries lie
in $\Span\{h,f\}$. If $Q$ has rank two and both components have the
same image, that image is real-defined and spans $\mathbb P(U_{\mathbb
C})$, as before. Otherwise let $d_1$ be the complex span dimension of
one of the two conjugate images. $d_1\le5$ is impossible: by dimension
the image would be linear, and its intersection with its conjugate would
contain real vectors, that is, real points. If $d_1=6$, the image is the
whole irreducible quadric in its hyperplane, the conjugate hyperplanes
are distinct, and their union is the reduced complete intersection
$(h,\ell\bar\ell)$, so all entries lie in $\Span\{h,\ell\bar\ell\}$. If
$d_1=7$, dimension five gives the whole $h$-quadric; in dimension four a
real image gives $\Span\{h,f\}$ by the parity argument above, while two
distinct nondegenerate conjugate images have total degree at least six,
too much for $V(h,f)$, so then no entry is independent of $h$. In all
cases the entries
span at most two forms.

By Lemma~\ref{lem:scalar-span-fixed-image} (two forms, $n=7$) all
$G(a)$, $a\in U\setminus0$, have one image, which is $E$ by
Lemma~\ref{lem:cl-b}(1). So $P(Y)|_U$ depends only on $v$ and is
injective for real $v\ne0$: $B(a)^TM_Xv=P(v)a\ne0$. Every maximal
seven-minor is divisible by $Q$ and some is nonzero, and it depends
only on $v$, so $Q$ does too; a nonzero real vector in a smaller-rank
semidefinite $Q(v)$ would contradict injectivity. Hence $\rank Q=8$
with kernel $\mathcal K\cap X^\perp$; in particular $Q$ does not have rank two.
\end{proof}

\begin{lemma}\label{lem:ps-seven-scalar}
In the preceding situation $G|_U=h_0D_0$ for a positive definite
quadratic $h_0$ and a fixed rank-eight $D_0\succeq0$, and
$(P|_U)^T(P|_U)=QH_1$ after a constant rescaling, with $H_1$
nondegenerate. Such a component cannot coexist with a distinct quadratic
pole.
\end{lemma}
\begin{proof}
Identify $E$ with the coefficient space $\R^8$ through the orthonormal
frame $M_X$, and put $B_E(a)=M_X^TB(a)$ and $G_E(a)=B_E(a)B_E(a)^T$; for
$a\in U$ the image of $B(a)$ is $E$ (proof of
Lemma~\ref{lem:ps-seven-rank-four}), so $G(a)=M_XG_E(a)M_X^T$. The square matrix $B_E(a)$ is
invertible at real nonzero $a\in U$ and $B_E(a)g_X=-a$ with
$\norm{g_X}=1$, so $a^TG_E(a)^{-1}a=1$. If the scalar span is
two-dimensional, the pencil $G_E$ contains the positive definite
$G_E(a_0)$, and simultaneous congruence gives
$G_E(a)=S\operatorname{diag}(f_j(a)I_{b_j})S^T$, $\sum b_j=8$, with
pairwise nonproportional forms $f_j$ of the span, each positive
definite on the seven-space, hence irreducible and pairwise
nonassociate. The inverse identity reads
$\sum_jn_j(a)/f_j(a)=1$ with $n_j=\norm{\operatorname{pr}_jS^{-1}a}^2$;
clearing denominators and reducing modulo $f_j$ gives $f_j\mid n_j$. A
nonzero $n_j$ has rank seven but a sum-of-squares presentation of rank
at most $b_j$, and some $n_j\ne0$, so the blocks have sizes seven and
one, and $(\det B_E)^2=(\det S)^2f_1^7f_2$, for the forms $f_1,f_2$ of the
blocks of sizes seven and one, has odd valuation, a
contradiction. So the span is one form, contraction gives
$(P|_U)^T(P|_U)=(Y^TD_0Y)H_1$, and its determinant modulo $Q$ makes $Q$
proportional to $Y^TD_0Y$. Modulo $Q$ the image of the eight-by-seven
$P|_U$ is totally isotropic in the standard eight-space, of dimension at
most four; with the last column, $\rank P\le5$ there, so $Q^3\mid\det P$.
A distinct quadratic pole $Q'$ needs $(Q')^2\mid\det P$
(Lemma~\ref{lem:cp-dvr-budget}), and $Q^3(Q')^2$ has degree ten
$>\deg\det P=8$.
\end{proof}

\begin{proposition}\label{prop:ps-two-seven}
A two-quadratic branch has no component of support dimension seven.
\end{proposition}
\begin{proof}
Write $\det P=cQ_1^2Q_2^2$. The Smith exponents at either prime are
$(1,1,0^6)$, so every seven-minor is divisible by both and
$P^\sharp=\operatorname{adj}P/(cQ_1Q_2)$ is cubic with
$P^\sharp P=PP^\sharp=Q_1Q_2I$. If the first residue lies in $U=\ker f$,
then $fP^\sharp=Q_1\ell(Y)^T$ with $\ell$ linear, since the image of
$P^\sharp$ modulo $Q_1$ is the residue kernel plane; multiplying by $P$
gives $P(Y)^T\ell(Y)=Q_2(Y)f^T$. Let $\Theta:Y\mapsto\ell(Y)$ and, for
real nonzero $a\in U$, $P_aY=P(Y)a$. By the last identity, as $fa=0$,
$P_a^T\Theta$ is skew, and
surjectivity of $P_a$ gives it kernel $\ker\Theta$ and even rank
$m=\rank\Theta$, with the same image for every such $a$. For nonzero
real $g\in\operatorname{Im}\Theta$ the vectors $N_ga$, $a\in U$, lie in
that image, and $N_g$ is injective, so $m\ge7$, hence $m=8$ and $\Theta$
is surjective. Over $\mathbb C$, $\rank(P_a^T\Theta)=s(a)$ is then even
for every $a\in U_{\mathbb C}$, so, as $4\le s\le5$
(Lemma~\ref{lem:si-incidence}), $s=4$ on each residue image, and
Lemma~\ref{lem:ps-seven-scalar} gives the degree contradiction. This
covers conjugate geometric factors of a rank-two quadric as well.
\end{proof}

\subsubsection{Seven-dimensional support with transpose rank five}

Here $\alpha=s=5$. As $U$ is a hyperplane, $H|_U$ has rank at least six
and its null quadric in $\mathbb P^6$ is irreducible and filled by the
residue image; absence of real points makes $H|_U$ definite of rank
seven. Reversing the curvature sign if necessary, $h=H|_U>0$ and $H$
has signature $(7,1)$.

\begin{lemma}\label{lem:ps-seven-normal-form}
In this rank-five case, either $\operatorname{Im}B(a)=E$ for all real
$a\in U\setminus0$, or
\begin{equation}\label{eq:ps-seven-balanced}
 G=hD+uu^T-vv^T
\end{equation}
on $U$, with $D$ constant symmetric and $u,v$ real linear columns.
\end{lemma}
\begin{proof}
The cone ring $S=\mathbb C[U]/(h)$ is factorial by the Klein--Nagata
theorem \cite[Theorem~8.2, p.~26]{Samuel1964}, $h$ being nondegenerate
in seven variables. By Lemma~\ref{lem:cl-k} the induced pairing of $G$
is hyperbolic over the real function field, and the saturated
isotropic line modules are rank-one reflexive, hence principal. So
Lemma~\ref{lem:cl-c} applies over $\R[U]/(h)$; lifting its columns to
real polynomials gives \eqref{eq:ps-seven-balanced} or
$G=hD+cb^T+bc^T$ with $c\ne0$ constant and $b$ quadratic. In the second
case, compression to $c^\perp$ is $hD_0$, and positivity puts the cross
block in $\operatorname{Im}D_0$, so all images lie in a fixed space of
dimension at most nine and Lemma~\ref{lem:cl-b}(2) gives the first
alternative.
\end{proof}

\begin{lemma}\label{lem:ps-seven-balanced-rank}
If the first alternative of Lemma~\ref{lem:ps-seven-normal-form}
fails, then $D\succeq0$ in \eqref{eq:ps-seven-balanced} has
rank exactly eight. A constant hyperbolic change of the two columns
gives
\begin{equation}\label{eq:ps-seven-reduced}
 G=hD-ww^T+zz^T,\qquad
 w\in \mathcal F:=\operatorname{Im}D,\qquad w^TD^+w=h,
\end{equation}
where the projection of $z$ to $\mathcal F^\perp$ has rank at least two.
\end{lemma}
\begin{proof}
For a fixed real vector $b\in V$ choose nonzero $a\in U$ with
$b^Tu(a)=b^Tv(a)=0$; positivity gives $b^TDb\ge0$. Put $r=\rank D$ and
$G_+=hD+uu^T$. Positivity of $G=G_+-vv^T$ gives
$v\in\operatorname{Im}G_+$, and rank eight gives $\rank G_+\in\{8,9\}$,
so $7\le r\le9$. If $r=9$, $u,v$ lie in $\mathcal F$ and
Lemma~\ref{lem:cl-b}(2) aligns the image.

Suppose $r=7$. The quotient map $\bar u:U\to V/\mathcal F$ is injective and
$\operatorname{Im}B(a)=\mathcal F+\R u(a)$ for real $a\ne0$, a space containing
the radial vector $M_Xa$. Two pointwise proportional linear maps, one of
rank at least two, have constant ratio (compare two independent images
and their sum), so $\overline{M_Xa}=c\,\bar u(a)$ for a constant $c$. If
$c=0$, then $\mathcal F=M_XU\subset E$, each lower image has dimension at most
one and, being skew, it is zero; then the injective $\bar u(U)$ would lie in
the one-dimensional $E/\mathcal F$, which is impossible. If $c\ne0$, the lower
skew pencil has one fixed image $K_X^T\mathcal F$ at all nonzero real
coefficients, of even rank $0,2,4$ or $6$. Ranks two and four are impossible, as their
skew-operator spaces have dimensions one and six, less than seven; rank
six would give a cubic Pfaffian, an odd function, nowhere zero on the
connected real unit sphere, which is impossible; rank zero puts
$\mathcal F\subset E$, contradicting
the rank of the quotient radial map. So $r\ne7$.

Thus $r=8$. If $\rank\bar u\le1$, all images lie in a fixed nine-space
and Lemma~\ref{lem:cl-b}(2) aligns them. Otherwise positivity gives
$\bar v=c\bar u$ with a constant $c$, so $v=cu+w_0$ with $w_0\in \mathcal F$, and where $\bar u\ne0$
the rank drop from nine to eight reads $c^2+h^{-1}w_0^TD^+w_0=1$:
write $G_+=M_+M_+^T$ with $M_+=[\sqrt h\,S,\ u]$, where $SS^T=D$ and $S$
maps $\R^8$ isomorphically onto $\mathcal F$; $M_+$ is injective since
$u\notin\mathcal F$, $v=M_+\xi$ with $\xi=(S^{-1}w_0/\sqrt h,\ c)$, and
$G_+-vv^T=M_+(I-\xi\xi^T)M_+^T$ has rank eight exactly when
$\norm\xi^2=1$. Multiplied by $h$, this is a polynomial identity valid
everywhere. As $h>0$ on $U\setminus0$ and
$D^+\succeq0$ on $\mathcal F$, $c^2\le1$. If $|c|=1$, then $w_0=0$ and the image
is fixed and aligned. Otherwise put $\delta=1-c^2>0$,
$w=w_0/\sqrt\delta$, $z=\sqrt\delta\,u-cw$; expanding gives
\eqref{eq:ps-seven-reduced}, and the quotient column keeps rank at
least two.
\end{proof}

\begin{proposition}\label{prop:ps-seven-spectral}
If the first alternative of Lemma~\ref{lem:ps-seven-normal-form}
fails on a branch with $d=7$ and generic transpose rank five, then
there is a positive Jacobi eigenvalue of multiplicity at least five.
\end{proposition}
\begin{proof}
Project $B$ to $\mathcal F^\perp$ in \eqref{eq:ps-seven-reduced}, writing the
projection as $B_\perp$ and that of $z$ as $b$; then
$B_\perp B_\perp^T=bb^T$. Every row
of $B_\perp$ has squared norm $b_i^2$, so it vanishes on the real hyperplane
$b_i=0$ and is $b_ie_i^T$ for a constant unit vector $e_i$; the
cross-row identities give $e_i^Te_j=1$, so all $e_i$ equal one unit
vector $e$ and $B_\perp=be^T$. The mixed block gives
$B(a)e=z(a)$. In orthonormal input coordinates beginning with $e$,
$B=[z,B_0]$ with $B_0$ valued in $\mathcal F$ and $B_0B_0^T=hD-ww^T$. Choose
$S:\R^8\to \mathcal F$ with $SS^T=D$, put $\Xi_0=S^{-1}B_0$ and
$\eta_0=S^{-1}w$; then $\norm{\eta_0}^2=w^TD^+w=h$ by
\eqref{eq:ps-seven-reduced}, and the seven nonzero eigenvalues of
$\Xi_0\Xi_0^T=hI-\eta_0\eta_0^T$ are $h$, so $\Xi_0^T\Xi_0=hI_7$.

For $g\in e^\perp$, using $B(a)g=N_ga$ and an $h$-orthonormal basis of
$U$, the eight-by-seven matrix $\Xi(g)$, linear in the seven variables
$g$, satisfies $\Xi(g)^T\Xi(g)=q(g)I_7$ with $q(g)=\norm g^2$. At the
prime $(q)$ its image is isotropic in the standard eight-space, of
dimension at most four, so each maximal seven-minor is divisible by
$q^3$; the signed cofactor vector is $q^3\eta(g)$ with $\eta$ linear,
Cauchy--Binet gives $\norm\eta^2=q$, and the normal-vector identity gives
$\Xi(g)\Xi(g)^T=q(g)I_8-\eta(g)\eta(g)^T$.

Complete the $h$-orthonormal basis of $U$ by its $H$-orthogonal
negative unit vector; in these coefficient coordinates
$H=\Lambda=\operatorname{diag}(I_7,-1)$, the reciprocal congruence on
the factors leaving the Jacobi family unchanged. With $n(g)$ the last
column of $N_g$ in this basis and $p(g)=S\eta(g)$,
\begin{equation}\label{eq:ps-two-negative-squares}
 \Jac_{K_Xg}=q(g)D-p(g)p(g)^T-n(g)n(g)^T,
 \qquad p(g)^TD^+p(g)=q(g).
\end{equation}
In $\operatorname{Frac}(\R[g]/(q))$ the left side is nilpotent, and the
determinant identity makes the symmetric $2\times2$ matrix
$[p,n]^T[p,n]$ nilpotent, of the form
$\left[\begin{smallmatrix}a&b\\b&-a\end{smallmatrix}\right]$ with
$a^2+b^2=0$. The rank-seven quadric is geometrically integral over $\R$,
so its function field has no square root of $-1$; hence
$[p,n]^T[p,n]=0$ there, and quadratic divisibility gives $p^Tp=\beta q$
with $\beta>0$.

The image $W_0=\operatorname{Im}p$ is a seven-space in $\mathcal F$, and the two
norm identities in \eqref{eq:ps-two-negative-squares} give
$D^+|_{W_0}=\beta^{-1}I$ as a quadratic compression. A symmetric matrix with
scalar compression on a hyperplane has that eigenvalue on the
intersection of the hyperplane with the orthogonal complement of its
cross-block vector, so $D$ has eigenvalue $\beta$ on a space
$L_\beta$ of dimension at least six. If this dimension is at least
seven, subtracting the two rank-one terms leaves multiplicity at least
five. If it is six, choose nonzero $g$ in the kernel of
$g\mapsto\operatorname{pr}_{L_\beta}p(g)$, from seven variables to
six; the vectors of $L_\beta$ orthogonal to $n(g)$ give a
$\beta q(g)$-eigenspace of dimension at least five. Constancy of the
real Osserman spectrum proves the claim.
\end{proof}

\begin{proposition}\label{prop:ps-seven-sole}
No sole-quadratic branch whose simple pole has a rank-two residue has
support dimension seven.
\end{proposition}
\begin{proof}
For generic transpose rank four, Lemma~\ref{lem:ps-seven-rank-four}
makes the pencil aligned on $U$ and the pole of rank eight, which
Proposition~\ref{prop:aq-whole-aligned} excludes. For rank five,
Lemma~\ref{lem:ps-seven-normal-form} gives either the same alignment,
whose pole has rank eight by the maximal-minor argument of
Lemma~\ref{lem:ps-seven-rank-four} (which uses alignment only), or the
form \eqref{eq:ps-seven-reduced}, with signature $(7,1)$, where
Proposition~\ref{prop:ps-seven-spectral} forces a positive eigenvalue
of multiplicity at least five. Among the eleven patterns listed at the
start of Appendix~\ref{sec:aq-two-poles}, only $(7,5,3)$ gives $\Lambda$
an eigenvalue of multiplicity five, and then $\Lambda$ has no simple
eigenvalue, so $H=\Lambda^{-1}$ cannot have signature $(7,1)$ up to
sign; in every other pattern each eigenvalue of $\Lambda$ has
multiplicity at most four: a contradiction in every case.
\end{proof}

\section{Alignment for full support}\label{app:alignment}

We prove the remaining results used in (L5)--(L8) of Section~\ref{sec:assembly}.

\subsection{Four-dimensional residue images}
\label{sec:real-fourfold-images}\label{sec:u4-images}

We work in Setting~(T) of Appendix~\ref{sec:common-lemmas}, with $\nu=8$
and $\Lambda$ indefinite, and let $h(a)=a^THa$, $H=\Lambda^{-1}$, be the
nondegenerate indefinite coefficient form.  So $G(a)$ is positive
semidefinite of rank eight at every nonzero real $a$.  Let $\mathcal H$
be the real span of $h$ and the entries $G_{ij}$, and let
$V(h,G)\subset\mathbb P^7_{\mathbb C}$ be their common zero locus; it has
no real point, since $G(a)$ has rank eight at every nonzero real $a$.
A maximal isotropic subspace of the complex form $h$ has
dimension four, so $V(h)$ contains no linear $\mathbb P^4$.  Complex
varieties carry their reduced structure unless a scheme is specified.
By Lemma~\ref{lem:scalar-span-fixed-image} and
Remark~\ref{rem:scalar-span-radial} (the scalar-span criterion), if the
real span of the quadratic entries of $G$ has dimension at most three,
then
\begin{equation}\label{eq:r4-alignment}
 \operatorname{Im}B(a)=E\qquad(a\in\R^8\setminus\{0\}).
\end{equation}

\subsubsection{The quadratic base}

\begin{lemma}\label{lem:u4-union-height}
Let $A_1,\ldots,A_k\subset V(h,G)$ be irreducible fourfolds whose
union spans $\mathbb P^7_{\mathbb C}$.  Then either
\eqref{eq:r4-alignment} holds, or the ideal generated by $\mathcal H$
has height three and $\mathcal H$ contains a real regular sequence of
three quadrics whose degree-eight complete intersection contains every
$A_i$.
\end{lemma}
\begin{proof}
The locus $Z=V(h,G)$ contains the $A_i$, so it has dimension at least
four.  A six-dimensional
component would be the irreducible quadric $V(h)$, which has real points.
Some real entry $f$ of $G$ is independent of $h$: otherwise every entry
is a multiple of $h$, against rank eight at a nonzero real $h$-null
vector.  Let $Y$ be a five-dimensional component.  It is not a linear
$\mathbb P^5$, since $V(h)$ contains no linear $\mathbb P^4$, so it
spans either $\mathbb P^7$ or a hyperplane.

If $Y$ spans $\mathbb P^7$, then $\deg Y\geq3$ by the nondegenerate
degree bound \cite[p.~1, $(*)$]{EGHP2004}, and $Y$ lies in the complete
intersection $V(h,f)$, of pure dimension five and degree four.  If
$Y\ne\overline Y$, the two conjugate components would have total degree
at least six, more than $\deg V(h,f)=4$; so $Y$ is real-defined; a generic transverse real complementary plane meets it
only in conjugate nonreal pairs, so $\deg Y$ is even, hence four.  Thus
$Y$ exhausts $V(h,f)$ with multiplicity one.  A complete intersection
has no embedded associated primes, so generic reducedness makes
$V(h,f)$ the reduced scheme $Y$; its homogeneous ideal, a
complete-intersection ideal of positive dimension, is saturated, so
every quadratic entry of $G$ lies in $\Span_{\R}\{h,f\}$, and the scalar-span
criterion gives \eqref{eq:r4-alignment}.

If $Y$ spans a hyperplane $\ell=0$, the restriction of $h$ to it has
rank at least six, so $Y=V(h,\ell)$ is an irreducible quadric and every
quadratic entry of $G$ is $g=c_gh+\ell m_g$ with $m_g$ linear.  Since
the union of the $A_i$ spans $\mathbb P^7$, some $A_j$ is not contained
in $\ell=0$; as $g$ and $h$ vanish on $A_j$, so does $\ell m_g$, and
integrality gives $m_g|_{A_j}=0$ for every $g$.  The vector span of $A_j$ has dimension at least six,
since $V(h)$ contains no linear $\mathbb P^4$, so the linear forms
vanishing on $A_j$ span at most two dimensions.  All entries
$g=c_gh+\ell m_g$ therefore lie in one complex space of quadrics of dimension at most three; real linearly
independent vectors stay complex linearly independent, so their real
span has the same bound, and the scalar-span criterion gives
\eqref{eq:r4-alignment}.

In the remaining case $\dim Z=4$, so the ideal generated by
$\mathcal H$ has height three.  Begin with $h$ and a real element of
$\mathcal H$ independent of it, and choose a third real element of $\mathcal H$
outside the finitely many height-two associated primes of their
complete intersection.  None of these primes contains $\mathcal H$, and
over the infinite field $\R$ a finite union of proper linear subspaces
cannot cover $\mathcal H$.  This gives the regular sequence; its
degree-eight complete intersection contains every $A_i$.
\end{proof}

\begin{proposition}\label{prop:u4-degree-budget}
Under the hypotheses of Lemma~\ref{lem:u4-union-height}, assume the
$A_i$ are distinct and $\sum_i\deg A_i\geq8$.  Then
\eqref{eq:r4-alignment} holds.
\end{proposition}
\begin{proof}
Otherwise the degree-eight complete intersection of
Lemma~\ref{lem:u4-union-height} contains the distinct $A_i$, so the
degree sum is eight and the $A_i$ are exactly its components, each of
multiplicity one.  Unmixedness and generic reducedness make it their
reduced union, and its homogeneous ideal, a complete-intersection ideal
of positive dimension, is saturated.  Every entry of
$G$ therefore lies in its degree-two part, spanned by the three defining
quadrics, and the scalar-span criterion applies.
\end{proof}

In particular, the proposition applies to two distinct fourfolds in
$V(h,G)$ that each span $\mathbb P^7$ (each then has degree at least
four), and to four distinct fourfolds in $V(h,G)$ whose union spans
$\mathbb P^7$ (each has degree at least two, since $V(h)$ contains no
linear $\mathbb P^4$).  In the two-quadratic pole case these are the
images of the two geometric quadratics and of the four geometric lines;
Proposition~\ref{prop:aq-two-structure} supplies these alternatives,
Lemma~\ref{lem:si-saturated-fibres} the distinctness of the images, and
Remark~\ref{rem:r4-generic-finish} the vanishing of $G$ on them and
their combined span.

\subsubsection{A real integral image}

\begin{proposition}\label{prop:r4-real-image}
Suppose that a geometrically integral real-defined fourfold
$A\subset\mathbb P^7_{\mathbb C}$ spans $\mathbb P^7_{\mathbb C}$ and
is contained in $V(h,G)$.  Then \eqref{eq:r4-alignment} holds.
\end{proposition}

\begin{lemma}\label{lem:r4-base-height}
Under the hypotheses of Proposition~\ref{prop:r4-real-image}, either
\eqref{eq:r4-alignment} holds, or the ideal generated by $\mathcal H$
has height three and $\deg A\in\{4,6\}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:u4-union-height} with $k=1$.  In its second
alternative, $A$ is nondegenerate of codimension three, so
$\deg A\geq4$.  As $A$ is real-defined and has no real point, a generic
transverse real complementary plane meets it only in conjugate nonreal
pairs, so $\deg A$ is even.  The degree is at most eight, since $A$
lies in the degree-eight complete intersection of that lemma, and
$\deg A=8$ gives \eqref{eq:r4-alignment} by
Proposition~\ref{prop:u4-degree-budget} with $k=1$.
\end{proof}

\begin{lemma}\label{lem:r4-degree-four}
If $\deg A=4$, then \eqref{eq:r4-alignment} holds.
\end{lemma}
\begin{proof}
The variety $A$ has minimal degree, so by the Del Pezzo--Bertini
classification \cite[Theorem~0.1]{EGHP2004} it is a rational normal
scroll or a cone over the Veronese surface.  A singular variety in
this list has a nonempty intrinsic linear vertex, which, since $A$ is
real-defined, would be real-defined and contain a real point; but $A$
has no real point.  So $A$ is smooth, its four positive scroll integers
sum to $\deg A=4$, so all are one, and $A$ is the Segre variety
$\mathbb P^1\times\mathbb P^3\subset\mathbb P(\mathbb C^2\otimes\mathbb C^4)$.

Conjugation preserves the two rulings, which have different dimensions,
so it lifts, up to a scalar absorbed into one factor, to
$\sigma_1\otimes\sigma_2$ with conjugate-linear maps on the two factors.
Then $(\sigma_1\otimes\sigma_2)^2=I$ forces $\sigma_1^2=\alpha I$ and
$\sigma_2^2=\beta I$ with
$\alpha\beta=1$.  Each map commutes with its square, so these scalars
are real; rescaling makes them signs, and they agree because the
ambient real structure has square one.  Positive signs would give fixed
vectors in both factors, hence a real Segre point; so both signs are
negative.

The standard $\mathrm{SU}(2)$-action on the first factor commutes with
its quaternionic real structure $\sigma_1$, so it acts on the real coefficient
eight-space, and its three quaternion units make that space a left
$\mathbb H$-module.  The quadratic ideal of the Segre embedding, the
kernel of restricting quadratic polynomials to rank-one tensors, is
$\bigwedge^2(\mathbb C^2)^*\otimes\bigwedge^2(\mathbb C^4)^*$, on which
the first $\mathrm{SL}(2,\mathbb C)$ acts trivially.  So every entry of
$G$ is $\mathrm{SU}(2)$-invariant, and by homogeneity
$G(ba)=|b|^2G(a)$ for $b\in\mathbb H$.  For every nonzero real $a$, the
space $U=\mathbb Ha$ has real dimension four, since nonzero quaternions
act invertibly, and this identity makes
$\operatorname{Im}G$, hence $\operatorname{Im}B$, one fixed eight-space
on $U\setminus\{0\}$;
Lemma~\ref{lem:cl-b}(1) identifies it with $E$.  Since $a$ was
arbitrary, \eqref{eq:r4-alignment} holds.
\end{proof}

\begin{lemma}\label{lem:r4-residual-quadric}
If $\deg A=6$ and the ideal generated by $\mathcal H$ has height three,
there is a reduced real complete intersection $C=A\cup Q$ of three
quadrics, where $Q$ is a real-defined quadric fourfold spanning
$\mathbb P(U_{\mathbb C})$ for a real six-space $U$ on which $h$ is
definite.
\end{lemma}
\begin{proof}
The quadratic form $t=\tr G\in\mathcal H$ is positive definite, so it
is independent of the indefinite form $h$.  By height three, prime
avoidance as in Lemma~\ref{lem:u4-union-height} gives a real
$f\in\mathcal H$ such that $(h,t,f)$ is a regular sequence.  Its
complete intersection $C$ has degree eight and no real point.  A
four-dimensional component of degree one would be a linear
$\mathbb P^4$ in $V(h)$, so every component has degree at least two.
The component $A$ takes degree six with multiplicity one, so the rest
is exactly one component $Q$ of degree two and multiplicity one,
preserved by conjugation as the unique residual component.
Unmixedness and generic reducedness make $C=A\cup Q$ reduced.

A fourfold of degree two spans at most a projective five-space, and
$Q$ is not linear, so it spans exactly a projective five-space
$\mathbb P(U_{\mathbb C})$, for a real six-space $U$ since $Q$ is
conjugation-invariant.  Its
equation is proportional to $h|_U$, which is nonzero because $V(h)$
contains no linear $\mathbb P^5$.  Since $Q$ has no real point, this
real form is definite.
\end{proof}

\begin{lemma}\label{lem:r4-four-quadrics}
In Lemma~\ref{lem:r4-residual-quadric}, choose real independent linear
forms $u,v$ with $U=\ker u\cap\ker v$.  There are real quadrics
$s,r,\Delta$ such that
\[
 I_{C}=(h,s,r),\qquad
 (I_A)_2\subset\Span_{\R}\{h,s,r,\Delta\},\qquad s|_U=r|_U=0,
\]
where $(I_A)_2$ is the real degree-two part of the homogeneous ideal.
\end{lemma}
\begin{proof}
Since $I_Q=(h,u,v)$, subtracting constant multiples of $h$ from $t,f$
gives
\[
 s=u a_0+v b_0,\qquad r=u c_0+v d_0,\qquad
 \Delta=a_0d_0-b_0c_0,
\]
with real linear forms $a_0,b_0,c_0,d_0$.  Work in the graded domain
$S=\R[x_1,\ldots,x_8]/(h)$ in coefficient coordinates $x_i$.  Both
$(s,r)$ and $(u,v)$ are regular sequences in $S$; the latter follows
from $h|_U\ne0$ and the Cohen--Macaulay property of the polynomial
ring.  For $g\in(I_A)_2$, reducedness gives
$ug,vg\in I_A\cap I_Q=I_C$, so modulo $h$
\[
 ug=a_1s+b_1r,\qquad vg=c_1s+d_1r
\]
with real linear coefficients.  The Koszul syzygies of $(s,r)$, with
degrees taken into account, give a real constant $k$ with
\[
 va_1-uc_1=kr,\qquad vb_1-ud_1=-ks.
\]
Substituting the expressions for $s,r$ and using the Koszul syzygies of
$(u,v)$ gives real constants $e_1,e_2$ with
\[
 a_1-kd_0=e_1u,\quad c_1+kc_0=e_1v,\qquad
 b_1+kb_0=e_2u,\quad d_1-ka_0=e_2v.
\]
Hence $ug=k(d_0s-b_0r)+u(e_1s+e_2r)=u(k\Delta+e_1s+e_2r)$.  Cancelling
$u$ in the domain $S$ and lifting back, which adds a constant multiple
of $h$, proves the assertion.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:r4-real-image}]
By Lemmas~\ref{lem:r4-base-height} and~\ref{lem:r4-degree-four}, only
$\deg A=6$ remains, with height three, and
Lemma~\ref{lem:r4-residual-quadric} applies.  Every entry of $G$
vanishes on $A$, so it lies in $(I_A)_2$; as $s|_U=r|_U=0$,
Lemma~\ref{lem:r4-four-quadrics} gives constant real symmetric matrices
$D_1,D_2$ with $G(b)=h(b)D_1+\Delta(b)D_2$ for $b\in U$.  So the entries
of $G|_U$ span at most two forms, and, $G(b)$ being positive
semidefinite of rank eight for real $b\ne0$,
Lemma~\ref{lem:scalar-span-fixed-image} (with $n=\dim U=6$) makes
$\operatorname{Im}G(b)$, hence $\operatorname{Im}B(b)$, one fixed
eight-space for nonzero $b\in U$.  As $\dim U=6$, Lemma~\ref{lem:cl-b}(1) shows that it is $E$,
so $K^TB(b)=0$ for $b\in U$.

By linearity, $K^TB(a)=u(a)\Theta_1+v(a)\Theta_2$ with constant real
matrices $\Theta_1,\Theta_2$.  Hence the form
$\mathcal Q(a)=\tr\bigl(K^TB(a)B(a)^TK\bigr)=\tr\bigl(K^TG(a)K\bigr)$
is a binary quadratic form in $u,v$, and it vanishes on $A$, where
$G=0$.  If $\mathcal Q\ne0$, it factors over $\mathbb C$ into
two linear forms, and the integral coordinate ring of $A$ forces one of
them to vanish on $A$, contrary to full complex span.  So
$\mathcal Q=0$; on real coefficients it is a sum of squares of real
entries, so $K^TB(a)=0$ for every $a$, and rank eight gives
\eqref{eq:r4-alignment}.
\end{proof}

\subsubsection{A conjugate pair of images}

\begin{proposition}\label{prop:u4-conjugate-pair}
Suppose $A$ and $\overline A$ are distinct irreducible fourfolds in
$V(h,G)$ whose combined complex span is $\mathbb P^7$.  Then
\eqref{eq:r4-alignment} holds.
\end{proposition}
\begin{proof}
Let $U$ be the vector span of $A$ and $d=\dim_{\mathbb C}U$; as in
Lemma~\ref{lem:u4-union-height}, $6\leq d\leq8$.  If $d=8$, both images
have degree at least four and Proposition~\ref{prop:u4-degree-budget}
applies.  If $d=7$, the restriction $h|_U$ has rank at least six, and
the affine coordinate ring of its quadric is factorial by the
Klein--Nagata theorem \cite[Theorem~8.2, p.~26]{Samuel1964}, with a
polynomial extension for a possible one-dimensional radical.  The cone
over $A$ is a height-one homogeneous prime, hence generated modulo
$h|_U$ by one homogeneous element $f$; full span in $U$ excludes
$\deg f=1$, so $\deg A=2\deg f\geq4$ and
Proposition~\ref{prop:u4-degree-budget} applies again.

Suppose $d=6$.  Then $h|_U$ has rank at least four, so its null locus
is an irreducible quadric fourfold and equals $A$; so the quadratic
entries of $G$ restricted to $U$, which vanish on $A$, are constant
multiples of $h|_U$:
$G(a)=h(a)D$ for $a\in U$ and one constant complex symmetric matrix
$D$.  Since $U+\overline U=\mathbb C^8$, the conjugation-invariant space
$U\cap\overline U$ has complex dimension four and contains a nonzero
real vector $w$.  Real rank eight of $G(w)$ forces $h(w)\ne0$, so
$D=G(w)/h(w)$ is real of rank eight; put $T=\operatorname{Im}_{\R}D$.
For complex $a\in U$ with $h(a)\ne0$ the Gram has image
$T_{\mathbb C}$ and rank eight, and since $B(a)$ has eight columns, its
image is $T_{\mathbb C}$ as well.  So the projection of the linear
pencil $B|_U$ to $V_{\mathbb C}/T_{\mathbb C}$ vanishes on a dense open
set, hence everywhere, and conjugation gives the same on
$\overline U$.  As $U+\overline U=\mathbb C^8$, every $B(a)$ maps into
this fixed eight-space, and the radial columns identify its real form
with $E$.
\end{proof}

\begin{remark}\label{rem:r4-generic-finish}
For a residue image of type $(\alpha,s)=(4,4)$, the rank identity
$\rank G=2s-8$ gives the vanishing of $G$ on the image, as required
above; full real support becomes full complex span when the image is
geometrically integral and real-defined.  For a simple real-irreducible
quadratic or quartic pole that splits over $\mathbb C$ with
$\alpha=s=4$, Lemma~\ref{lem:si-saturated-fibres} makes the two
geometric components give distinct images, and full real residue support gives
their combined span.
\end{remark}

\subsection{The divisor budget for five-dimensional residue images}
\label{sec:db}

Throughout this subsection $\nu=8$, the anchor is regular, $B(a)$ is the
transpose pencil of Setting~(T), with coefficients
$a=(a_1,\ldots,a_8)$, and
$h(a)=a^THa$ is the nondegenerate indefinite coefficient form.  By the
isotropy in \eqref{eq:cp-residue}, every residue image lies in the
quadric $V(h)\subset\mathbb P^7_{\mathbb C}$.  A pole has type
$(\alpha,s)=(5,5)$ when each geometric pole component has an
irreducible closed residue image $A$ of dimension five on which $B$ has
generic rank five; distinct geometric pole components have distinct
images (Lemma~\ref{lem:si-saturated-fibres}).  Since rank is lower
semicontinuous, $\rank B(a)\le5$ at \emph{every} point of $A$, so $A$
has no real point.

The real residue support (as in Appendix~\ref{sec:si-support-incidence})
is the smallest real subspace $U\subset\R^8$
whose complexification contains every residue image.  A real-defined
image in a complex hyperplane $\{c\cdot a=0\}$ also lies in
$\{\overline c\cdot a=0\}$, hence in a real hyperplane; so a real-defined
image of a component with real support $8$ spans $\mathbb P^7$.

\subsubsection{The budget}

Let $S=\mathbb C[a_1,\ldots,a_8]/(h)$ with its standard grading.  By the
Klein--Nagata theorem \cite[Theorem~8.2, p.~26]{Samuel1964}, a
nondegenerate quadratic form in at least five variables over a field of
characteristic not two gives a factorial quotient, so $S$ is a UFD.  The
affine cone over a five-dimensional irreducible $A\subset V(h)$ is a
height-one prime of $S$, so its ideal is generated by a homogeneous
irreducible $f_A$ of some degree $e_A\ge1$; if $A$ spans
$\mathbb P^7$, then $e_A\ge2$.

\begin{lemma}[Divisor budget]\label{lem:db-budget}
Let $A_1,\ldots,A_k$ be distinct residue images of type $(5,5)$. Then
$e_{A_1}+\cdots+e_{A_k}\le2$.
\end{lemma}

\begin{proof}
Over the fraction field of $S$ the matrix $B$ has rank $8$: the real
cone of $h$ contains nonzero points, where $B$ has rank $8$, so some
maximal minor of $B$ is nonzero in $S$.  For each $i$, localizing $S$
at the height-one prime $(f_{A_i})$ gives a discrete valuation ring.  The
reduction of $B$ has rank five at the generic point of $A_i$, so in the
local Smith form of the $15\times8$ matrix $B$ (its image lies in
$X^\perp$) at least three of the eight invariant factors lie in the
maximal ideal, and every maximal minor of $B$ is divisible in $S$ by
$f_{A_i}^3$.  The $f_{A_i}$ are pairwise nonassociate primes, so every
maximal minor is divisible by $\prod_if_{A_i}^3$, of degree
$3\sum_ie_{A_i}$.  A maximal minor has degree $8$ and some maximal minor
is nonzero in $S$, so $3\sum_ie_{A_i}\le8$.
\end{proof}

\subsubsection{Consequences}

\begin{proposition}[Two quadratic poles]\label{prop:db-twoQ}
Suppose that the reduced denominator is $Q_1Q_2$ with two distinct real
quadratic factors, that every real residue support is $8$, and that all
geometric pole components have type $(5,5)$.  This configuration does
not occur.
\end{proposition}

\begin{proof}
Each real quadratic factor contributes at least two to the sum of the
degrees $e$.  If it is geometrically irreducible, its single image is
real-defined of full span, so $e\ge2$; if it splits, its two conjugate
geometric components have distinct images, each with $e\ge1$.  Images
of different pole components are distinct by
Lemma~\ref{lem:si-saturated-fibres}.  So the two factors, of either
kind, contribute at least four, contrary to Lemma~\ref{lem:db-budget}.
\end{proof}

\begin{proposition}[A single real pole]\label{prop:db-single}
Suppose that the pole has one real component, with full real support and
type $(5,5)$.
\begin{enumerate}
\item If its image $A$ is real-defined and geometrically integral, then
 $A=V(h,f)$ for a real quadric $f$; it is a complete intersection of
 degree four with no real point.
\item Otherwise there are exactly two images, $A$ and $\overline A$, and
 $A=V(h,\ell)$, $\overline A=V(h,\overline\ell)$ for a complex linear
 form $\ell$ that is not proportional to a real form.
\end{enumerate}
\end{proposition}

\begin{proof}
A real irreducible polynomial is geometrically irreducible or splits
into one pair of complex conjugate factors.

(1) Full real support gives full complex span (as shown above), so
$e_A\ge2$, and
Lemma~\ref{lem:db-budget} gives $e_A=2$: $A=V(h,f_A)$ with $f_A$ of
degree two.  Since $A$ is real-defined, $\overline{f_A}$ generates the
same prime, so $\overline{f_A}=cf_A$ with $c$ a nonzero constant (the
only units of $S$ in degree zero).  Conjugating twice gives $|c|=1$;
writing $c=\omega/\overline\omega$, the class $\omega f_A$ is fixed by
conjugation, and any real lift $f$ of it defines the same complete
intersection, of degree $2\cdot2=4$; like every image, it has no real
point.

(2) The two images are distinct by Lemma~\ref{lem:si-saturated-fibres}
and conjugate, so $e_A=e_{\overline A}$, and Lemma~\ref{lem:db-budget}
gives $e_A=e_{\overline A}=1$, so $A=V(h,\ell)$ with $\ell$ linear.  If
$\ell$ were proportional to a real form, $A$ would be real-defined and
equal to $\overline A$.
\end{proof}

\subsubsection{The conjugate pair: definiteness and the positive model}

In case~(2) of Proposition~\ref{prop:db-single} write
$\ell=\ell_1+i\ell_2$ with real linear forms $\ell_1,\ell_2$, linearly
independent because $\ell$ is not proportional to a real form, and put
\[
 W=\{a\in\R^8:\ell_1(a)=\ell_2(a)=0\},\qquad
 r=\ell_1^2+\ell_2^2=\ell\,\overline\ell .
\]
Then $\dim W=6$, and $r$ is a real positive semidefinite form of rank two.

\begin{lemma}\label{lem:db-definite}
The restriction $h|_W$ is definite.  Consequently the signature of $h$
is $(6,2)$ or $(7,1)$, up to an overall sign.
\end{lemma}

\begin{proof}
A real point of $A=V(h,\ell)$ is a real $a\ne0$ with $h(a)=0$ and
$\ell_1(a)=\ell_2(a)=0$, that is, a real zero of $h$ on $W$.  As $A$ has
no real point, $h|_W$ has no nonzero real zero, so it is definite.  A
nondegenerate form that is definite on a six-dimensional subspace has at
least six squares of one sign; since $h$ is indefinite, its signature is
$(6,2)$ or $(7,1)$ up to sign.
\end{proof}

\begin{proposition}[Positive model of the conjugate pair]\label{prop:db-positive-model}
There are a positive definite real quadratic form $q$ and a real constant
$\lambda\ne0$ such that $\rho=h-\lambda q$ is a semidefinite form of
rank two with radical $W$, whose restriction to $W^{\perp_q}$ is
definite.  In $q$-orthonormal coordinates $a=(x,z)$ with $x\in W$
and $z\in W^{\perp_q}$,
\[
 q=|x|^2+|z|^2,\qquad h=\lambda q+\rho(z),\qquad
 A\cup\overline A=V(h,r)=V(h,q)=V(q,\rho).
\]
In particular the pencil spanned by $h$ and $q$ contains the rank-two
member $\rho$, and $\lambda$ is a relative eigenvalue of $h$ with respect
to $q$ of multiplicity six.
\end{proposition}

\begin{proof}
The forms $h$ and $r$ have no common nonzero real zero: such a zero
would lie in $W$ and be a real zero of $h$ there, which
Lemma~\ref{lem:db-definite} excludes.  As they are forms in $8\ge3$
variables, the theorem of Finsler and Calabi \cite{Finsler1937,Calabi1964}
gives a positive definite combination $q=c_1h+c_2r$.
Here $c_1\ne0$ because $r$ has rank two, and $c_2\ne0$ because $h$
is indefinite.  Put $\lambda=1/c_1$ and
$\rho=-(c_2/c_1)r=h-\lambda q$, a nonzero multiple of $r$; so $\rho$
is semidefinite of rank two with radical $W$, and definite on
$W^{\perp_q}$.

In $q$-orthonormal coordinates $x$ on $W$ and $z$ on $W^{\perp_q}$, the
forms $\ell_1,\ell_2$ vanish on $W$, so they, and hence $\rho$, depend
on $z$ alone; this gives the model.  Since $c_2\ne0$,
$V(h,q)=V(h,r)=V(h,\ell\overline\ell)=V(h,\ell)\cup V(h,\overline\ell)$,
and $V(h,q)=V(q,h-\lambda q)=V(q,\rho)$.  On $W$ the relative eigenvalue
of $h$ with respect to $q$ is $\lambda$, and on $W^{\perp_q}$ the form
$h-\lambda q=\rho$ is nondegenerate, so $\lambda$ has multiplicity
exactly six.
\end{proof}

\begin{remark}\label{rem:db-scope}
Each component $V(h,\ell)$ is a quadric of rank six or seven in its
hyperplane, since restricting the rank-eight form $h$ to a hyperplane
lowers its rank by at most two; in particular it is irreducible and
spans its hyperplane.  Proposition~\ref{prop:db-positive-model} gives
the normal form \eqref{eq:m6-positive-model} used in
Appendices~\ref{sec:m6-preliminary} and~\ref{sec:conjugate-gluing}, where
the conjugate pair, a reducible complete intersection, is treated.
\end{remark}

\subsection{Alignment criteria for quadratic normal forms}
\label{sec:balanced-alignment}\label{sec:zs-tools}

We work in Setting~(T) of Appendix~\ref{sec:common-lemmas}, with all
eight coefficient directions; over $\mathbb C$, the transpose is that of
the complex-bilinear extension.  As in
Section~\ref{sec:coherent-transpose}, write $B(a)g=N_ga$.  Since
$\rank B(a)=8$ for $a\ne0$,
\begin{equation}\label{eq:balanced-nonsingular}
 N_g:\R^8\longrightarrow V\quad\text{is injective for every }g\ne0.
\end{equation}
Put $x_0=Kg_0$.  As $K^TB(a)g_0=-K^TLa=0$, skewness makes $g_0$
orthogonal to the image of $K^TB(a)$, so
\begin{equation}\label{eq:balanced-tangency}
 \operatorname{Im}B(a)\subset x_0^\perp,
 \qquad \langle Kg,B(a)g\rangle=0.
\end{equation}

\subsubsection{Balanced normal forms}

\begin{proposition}\label{prop:balanced-alignment}
Suppose that $q$ is a positive definite quadratic form on $\R^8$ and $h$
is a real quadratic form, with eigenvalues
$\lambda_1\le\cdots\le\lambda_8$ relative to $q$.  Assume there are
constant symmetric endomorphisms $D_0,D_1$ of $V$ and real linear maps
$u,v:\R^8\to V$ such that
\begin{equation}\label{eq:balanced-normal-form}
 G(a)=h(a)D_0+q(a)D_1+u(a)u(a)^T-v(a)v(a)^T
\end{equation}
(a \emph{balanced normal form}).  If $\lambda_2<\lambda_7$, then $\operatorname{Im}B(a)=E$ for every
nonzero real $a$.
\end{proposition}
\begin{proof}
Write $D(t)=D_1+tD_0$.  Fix $b\in V$; the solution space
$A_b\subset\R^8$ of $\langle b,u(a)\rangle=0$ has codimension at most
one, and on $A_b\setminus\{0\}$ positivity of
\eqref{eq:balanced-normal-form} gives
$q(a)\langle D(h(a)/q(a))b,b\rangle\ge\langle b,v(a)\rangle^2\ge0$.
By the min--max principle the minimum of $h/q$ on $A_b$ is at most
$\lambda_2$ and its maximum is at least $\lambda_7$, and its range is an
interval; as $b$ was arbitrary, $D(t)\succeq0$ for every
$t\in[\lambda_2,\lambda_7]$ (the test vector $a$ may depend on $b$).  By Lemma~\ref{lem:cl-a}, $D(t)$ has
one image $\mathcal F$ for all interior $t$; let $r=\dim\mathcal F$.  The set
$\mathcal S=\{a\ne0:\lambda_2<h(a)/q(a)<\lambda_7\}$ is nonempty and open.
For $a\in\mathcal S$ put $G_+(a)=q(a)D(h(a)/q(a))+u(a)u(a)^T$.  Both $G_+(a)$ and
$G(a)=G_+(a)-v(a)v(a)^T$ are positive semidefinite; testing a vector in
$\ker G_+(a)$ shows $v(a)\in\operatorname{Im}G_+(a)$.  As $G(a)$ has rank eight,
$\rank G_+(a)$ is eight or nine, and $r\le\rank G_+(a)\le r+1$, so $7\le r\le9$.

If $r=9$, then $u(a)\in\mathcal F$ for $a\in\mathcal S$, since otherwise $G_+(a)$ would
have rank ten and subtracting a rank-one matrix could not give rank
eight.  So $v(a)\in\mathcal F$ and $\operatorname{Im}G(a)\subset\mathcal F$; over the
reals $\operatorname{Im}G(a)=\operatorname{Im}B(a)$, and since $B$ is
linear its image lies in $\mathcal F$ for every $a$.
Lemma~\ref{lem:cl-b}(2) with $U=\R^8$ applies.

Suppose $r\in\{7,8\}$, and let $\pi:V\to\mathcal F^\perp$ be the orthogonal
projection.  For $a\in\mathcal S$,
\[
 (\pi B(a))(\pi B(a))^T
   =(\pi u(a))(\pi u(a))^T-(\pi v(a))(\pi v(a))^T\succeq0 .
\]
A positive semidefinite difference of two matrices of rank at most one
has rank at most one, since a vector orthogonal to $\pi u(a)$ is then
orthogonal to $\pi v(a)$.  So every two-minor of the linear matrix
$\pi B(a)$ vanishes on $\mathcal S$, hence identically, and by
Lemma~\ref{lem:cl-j} the matrices $\pi B(a)$ have a common image line or
a common row line.

In the common-image case the images of $B$ lie in $\mathcal F$ plus one fixed
line, a space of dimension at most nine, and Lemma~\ref{lem:cl-b}(2)
applies again.  In the common-row case there is a fixed nonzero
covector $e^*$ on the $g$-space $\R^8$ (the domain of $B(a)$) with
$\pi B(a)=w(a)e^*$, so
$N_g(\R^8)\subset\mathcal F$ for every nonzero $g\in\ker e^*$.  Injectivity
\eqref{eq:balanced-nonsingular} excludes $r=7$ and gives
$N_g(\R^8)=\mathcal F$ when $r=8$, and \eqref{eq:balanced-tangency} gives
$\mathcal F\perp K(\ker e^*)$ and $\mathcal F\perp x_0$.  If $g_0\notin\ker e^*$, these
spaces span $E^\perp$, so $\mathcal F=E$; if $g_0\in\ker e^*$, the identity
$N_{g_0}=-L$ gives $\mathcal F=E$ directly.  In either case $\pi=KK^T$, so the
skew map $K^TB(a)$ has rank at most one and is therefore zero, and rank
eight gives the result.
\end{proof}

\begin{proposition}\label{prop:balanced-spectral-applications}
Let $q,h$ be as in Proposition~\ref{prop:balanced-alignment} and
suppose that \eqref{eq:balanced-normal-form} holds.  Then
$\operatorname{Im}B(a)=E$ for every nonzero real $a$ in either of the
following situations:
\begin{enumerate}
\item Every eigenvalue of $h$ relative to $q$ has multiplicity at most five.
\item There is a $q$-orthogonal decomposition $\R^8=W\oplus Z$, with
$\dim W=6$, $\dim Z=2$, such that
$h=\lambda q+\rho$, where $\rho$ vanishes on $W$ and its restriction
to $Z$ is definite.
\end{enumerate}
\end{proposition}
\begin{proof}
Equality $\lambda_2=\lambda_7$ would require an eigenvalue of
multiplicity at least six, which the first situation excludes.  In the
second, $\lambda$ is an extreme eigenvalue of multiplicity six: if
$\rho|_Z$ is positive definite, $\lambda_2=\lambda<\lambda_7$, and if it
is negative definite, $\lambda_2<\lambda=\lambda_7$.  In both situations
$\lambda_2<\lambda_7$, and Proposition~\ref{prop:balanced-alignment}
applies.
\end{proof}

\subsubsection{Unbalanced forms and vanishing on a stratum}

\begin{proposition}[Unbalanced normal form]\label{prop:zs-unbalanced}
Let $h,q$ be independent real quadratic forms on $\R^8$, with $q$
positive definite.  Suppose that $D_0,D_1$ are constant symmetric
endomorphisms of $V$, $u\in V$ is a fixed nonzero vector, and
$b:\R^8\to V$ is quadratic, such that
\[
 G(a)=h(a)D_0+q(a)D_1+u\,b(a)^T+b(a)u^T
\]
(an \emph{unbalanced normal form}).  Then $\operatorname{Im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Compress to $u^\perp$: the term $ub^T+bu^T$ compresses to zero, so the
compression is $G_\perp(a)=h(a)D_0^\perp+q(a)D_1^\perp$, where
$D_i^\perp$ are the compressions of $D_i$; it is positive semidefinite
of rank at most eight.  On $q=1$ the quotient $h/q$ ranges over a
nondegenerate closed interval $I$, so $D_1^\perp+tD_0^\perp\succeq0$ for
$t\in I$, and by Lemma~\ref{lem:cl-a} its image for interior $t$ is
$\mathcal F=\operatorname{Im}D_0^\perp+\operatorname{Im}D_1^\perp$, of dimension
at most eight.  Hence $\operatorname{Im}G_\perp(a)\subset\mathcal F$ for every
$a$, endpoint values included.  Positivity of $G(a)$ puts its cross
block in $\operatorname{Im}G_\perp(a)$, since a vector in the kernel of
a positive semidefinite principal block is annihilated by the
corresponding cross block; so $\operatorname{Im}G(a)\subset\R u+\mathcal F$.  Over
the reals $\operatorname{Im}G(a)=\operatorname{Im}B(a)$, and
$\dim(\R u+\mathcal F)\le9$, so Lemma~\ref{lem:cl-b}(2) with $U=\R^8$ applies.
\end{proof}

For the stratum statement, choose coefficient coordinates
$\R^8=W\oplus Z$ with $\dim W=m\in\{4,5\}$ and
\[
 q(x,z)=|x|^2+|z|^2,\qquad h(x,z)=\lambda q(x,z)+\rho(z),
\]
where $\rho$ is a nondegenerate real quadratic form on $Z$ of any
signature.  Let
\[
 \mathcal A=\{(x,z)\in\mathbb C^8:q(x,z)=\rho(z)=0\},
 \qquad
 \Sigma=\{(x,0):|x|^2=0\},
\]
and assume $\rank G\le2$ at every point of $\mathcal A$, singular points
included.  In the residue construction
this follows from the generic rank bound on every component, since the
three-minors are polynomials.

\begin{proposition}[Vanishing on a multiplicity-four or -five stratum]
\label{prop:zs-vanishing}
In this setting, if $G$ vanishes on $\Sigma$, then
$\operatorname{Im}B(a)=E$ for every nonzero real $a$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:cl-g} applies with $w=m$: its hypotheses (i) and (ii)
are the vanishing on $\Sigma$ and the rank bound on
$\mathcal A=V(q,\rho)$.  If $m=5$, then $\dim Z=3$ and
Lemma~\ref{lem:cl-g}(3) gives the result.

Let $m=4$, let $T$ be the skew linear map of Lemma~\ref{lem:cl-g}(1),
with $K^TB(x,z)=T(z)$, and let $\Gamma_1,\Gamma_2,\Gamma_3$ be its
operators for an orthonormal basis of the orthogonal complement of
$x_*$ in $W$.  For a complex null vector $z_0$ of $\rho$
with $T(z_0)\ne0$, Lemma~\ref{lem:cl-g}(2) gives a two-dimensional image
$U=\operatorname{Im}T(z_0)^T$, invariant under each $\Gamma_i$, with
$\tr(\Gamma_i|_U)=0$.  A skew map with image $U$ corresponds to a
bivector in $\bigwedge^2U$, on which $\Gamma_i$ acts by its trace, that
is, by zero; in matrix terms
\[
 \Gamma_iT(z_0)+T(z_0)\Gamma_i^T=\Gamma_iT(z_0)-T(z_0)\Gamma_i=0 .
\]
This also holds when $T(z_0)=0$.  Each commutator is linear in $z$, and
the null cone of the nondegenerate rank-four form $\rho$ spans
$Z_{\mathbb C}$, so $T(z)$ commutes with all three $\Gamma_i$ for every
$z$.

The radial identity in \eqref{eq:cl-setting} gives $T(z)g_0=0$, and
commutation with $\Gamma_1,\Gamma_2$ makes $T(z)$ vanish on the real
four-space
$\mathcal X_0=\operatorname{span}_{\R}\{g_0,\Gamma_1g_0,\Gamma_2g_0,\Gamma_1\Gamma_2g_0\}$,
whose spanning vectors divided by $\norm{g_0}$ are orthonormal by the
relations of Lemma~\ref{lem:cl-g}(1).  The spaces $\mathcal X_0$ and $\mathcal X_0^\perp$
are invariant under $\Gamma_1,\Gamma_2$, and skewness makes $T$ preserve
$\mathcal X_0^\perp$.  On this four-dimensional complement $\Gamma_1,\Gamma_2$
give the left action of the quaternions on a quaternionic line; a
commuting real endomorphism is right multiplication by a quaternion,
and skew-adjointness makes the quaternion imaginary.  Explicitly, for a
unit $v\in \mathcal X_0^\perp$ a commuting map is determined by its value at $v$
in the basis $v,\Gamma_1v,\Gamma_2v,\Gamma_1\Gamma_2v$, and skewness
removes its $v$ coefficient.  Hence there are real linear forms
$t_1,t_2,t_3$ on $Z$ with
\begin{equation}\label{eq:zs-quaternion-square}
 \left.T(z)^2\right|_{\mathcal X_0^\perp}=-\tau(z)I,\qquad \tau=t_1^2+t_2^2+t_3^2.
\end{equation}

By Lemma~\ref{lem:cl-g}(2), $\rank T(z)\le2$ whenever $\rho(z)=0$ over
$\mathbb C$.  If $\tau(z)\ne0$ at such a point,
\eqref{eq:zs-quaternion-square} would make $T(z)$ invertible on
$\mathcal X_0^\perp$, of rank four.  So $\tau$ vanishes on the irreducible
rank-four quadric $\rho=0$; both have degree two, so $\tau=c\rho$ with
$c$ real, and $\rank\tau\le3<4=\rank\rho$ forces $c=0$.  A real sum of
three squares vanishes identically only if each $t_i$ is zero, so
$T=0$.  The lower projection of $B$ is therefore zero, and rank eight
gives $\operatorname{Im}B(a)=E$.
\end{proof}

\subsection{Positive quadratic models and the factorial case}
\label{sec:positive-factorial}

Throughout, $\nu=8$ and the anchor is regular (Section~\ref{sec:coherent-transpose}).
By Proposition~\ref{prop:db-single}(1), a real-defined, geometrically
integral, full-span residue fivefold is a complete intersection
$A=V(h,f)\subset\mathbb P^7_{\mathbb C}$ of two real quadrics, with $h$
nondegenerate and indefinite, and $A$ has no real point.

\begin{proposition}\label{prop:pf-positive-model}
There is a positive definite real quadric $q$ with
$\operatorname{span}_{\R}\{h,f\}=\operatorname{span}_{\R}\{h,q\}$.
Every eigenvalue of $h$ relative to $q$ has multiplicity at most five.
Both $A$ and its affine cone are normal.
\end{proposition}
\begin{proof}
The forms $h$ and $f$ have no common nonzero real zero, since $A$ has
no real point. As they are forms in $8\ge3$ variables, the theorem of
Finsler and Calabi \cite{Finsler1937,Calabi1964} gives a positive
definite combination $q=c_1h+c_2f$. Indefiniteness of $h$ forces
$c_2\ne0$.

In real coordinates with $q=\sum_{i=1}^8a_i^2$ and
$h=\sum_{i=1}^8\lambda_ia_i^2$, the $\lambda_i$ are real and nonzero.
If an eigenvalue $\lambda$ had multiplicity at least six, the nonzero
quadric $h-\lambda q$ would have rank at most two, hence would factor
over $\mathbb C$ into two linear forms, possibly equal; as
$(h,f)=(h,f_A)$ is the prime ideal of the affine cone of $A$
(Appendix~\ref{sec:db}), one factor would lie in it, contradicting full
span. By the Jacobian criterion the projective singular locus is the
union of the sets $\mathbb P(W_\lambda)\cap V(q)$ over the relative
eigenspaces $W_\lambda$; an eigenspace of dimension $m\ge2$ contributes
dimension $m-2$, and one of dimension one contributes nothing.
So the projective singular locus has dimension at most three, and that
of the six-dimensional affine cone, vertex included, at most four. Both
spaces are therefore regular in codimension one; as integral complete
intersections they are Cohen--Macaulay, hence satisfy Serre's second
condition, and Serre's normality criterion applies.
\end{proof}

\begin{proposition}\label{prop:pf-factorial-cone}
If every relative eigenspace has dimension at most three, the standard
graded cone ring $S=\mathbb C[a_1,\ldots,a_8]/(h,q)$ is a unique
factorization domain.
\end{proposition}
\begin{proof}
The calculation above now bounds the singular locus of the affine cone
by dimension two. As $\dim S=6$, every localization at a prime of height
at most three is regular, hence factorial
\cite[Ch.~2, Theorem~1.6, p.~40]{Samuel1964}. The local
complete-intersection factoriality theorem (Grothendieck's theorem, in
the form \cite[\S8, Remark~3 following Theorem~8.2, p.~27]{Samuel1964})
applies to $S_{\mathfrak m}$, $\mathfrak m=S_{>0}$ the vertex maximal
ideal: its localizations at primes of height at most three are
factorial. Finally, for the divisor class groups,
$\operatorname{Cl}(S)\to\operatorname{Cl}(S_{\mathfrak m})$
is an isomorphism for this positively graded normal domain
\cite[Proposition~7.4, p.~21]{Samuel1964}; the target is zero, so the
normal Noetherian domain $S$ is factorial.
\end{proof}

\begin{proposition}\label{prop:pf-factorial-normal-form}
In the factorial case of Proposition~\ref{prop:pf-factorial-cone},
suppose the quadratic transpose Gram $G=B(a)B(a)^T$ of
Lemma~\ref{lem:si-incidence} has generic rank two on $A$ (so that, by
Lemma~\ref{lem:cl-k}, its generic transpose kernel is a totally
isotropic three-space for the standard eight-form). Then, as an ambient real quadratic matrix,
$G=hD_0+qD_1+uu^T-vv^T$ (balanced) or $G=hD_0+qD_1+cb^T+bc^T$ with
$c\ne0$ (unbalanced), where $D_0,D_1$ are constant real symmetric
matrices and the columns have the degrees of
Lemma~\ref{lem:cl-c}.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:cl-k}, applied to $A$ and to its affine cone, the
pairing $\langle Gx,Gx'\rangle=x^TGx'$ induced by $G$ on its image is
hyperbolic over the real function field, and its two isotropic lines
are individually real-defined.

The saturated modules of the two isotropic lines are rank-one reflexive
modules over the normal domain $S$ (the intersections of their
height-one localizations inside their fraction-field lines).
Factoriality makes their divisor classes zero, so they are principal.
As $S$ is normal, so is its conjugation-fixed subring $S_\R$, and
Lemma~\ref{lem:cl-c} applies. Lift its homogeneous
columns to ambient real polynomials; the difference between $G$ and the
lift has degree two and lies in $(h,q)$, so it is $hD_0+qD_1$ with
constant real symmetric $D_0,D_1$.
\end{proof}

For the full eight-coefficient pencil, Proposition~\ref{prop:zs-unbalanced},
on the eight-dimensional coefficient space, applies to the unbalanced
form, and Proposition~\ref{prop:balanced-alignment} applies to the
balanced form, since relative multiplicities at most three imply
$\lambda_2<\lambda_7$. Thus $\operatorname{Im}B(a)=E_X$ for every real
$a\ne0$ at every anchor of this case; on a real open set of such anchors
Lemmas~\ref{rem:m03-scope} and~\ref{lem:m03-closed-kernel}
and Proposition~\ref{prop:gramconditional}(2) make $R$ Clifford
(Section~\ref{sec:assembly}).

\subsection{Extraction at the singular integral residue images}
\label{sec:sie-extraction}

In the situation of Proposition~\ref{prop:db-single}(1), let $q$ be the
positive definite form of Proposition~\ref{prop:pf-positive-model}, and
suppose that $h$ has a relative eigenvalue $\lambda$ with respect to $q$
of multiplicity $m\in\{4,5\}$. Let $W$ be its eigenspace and $Z$ the
$q$-orthogonal complement, so that $\dim W=m$ and $\dim Z=8-m$; write
$a=(w,z)$ and $q(w,z)=q_W(w)+q_Z(z)$, and put $\rho=h-\lambda q$, a form
in $z$ alone that is nondegenerate on $Z$. The residue image is the real
geometrically integral variety $A=V(h,q)=V(q,\rho)\subset\mathbb P^7$,
and Proposition~\ref{prop:pf-positive-model} gives normality of the
standard graded complex cone ring $S=\mathbb C[w,z]/(q_W+q_Z,\rho)$. Let $G$ be the real symmetric
quadratic transpose Gram matrix. For type $(\alpha,s)=(5,5)$,
Lemmas~\ref{lem:si-incidence} and~\ref{lem:cp-complex-ranks} give it
rank zero or two on $A$ and generic rank two. Hence, by
Lemma~\ref{lem:cl-k}, its generic transpose kernel is a totally
isotropic three-space in the standard eight-form, and the binary pairing
induced by $G$ on its image is hyperbolic over the real function field,
with its two isotropic lines individually real-defined. The singular
locus of $A$ contains the stratum $\{z=0,\ q_W(w)=0\}$, and, when the
relative spectrum is $(4,4)$, also the stratum $\{w=0,\ q_Z(z)=0\}$;
these are the singular strata used below
(Remark~\ref{rem:sie-assembly}). If $G$ vanishes on one of these strata,
Proposition~\ref{prop:zs-vanishing} applies; we extract a real normal
form in the remaining case, where $G$ has rank two at the generic points
of those strata.

We use divisor classes of affine normal rings. Localization of a normal
domain induces a surjection on divisor class groups whose kernel is
generated by the height-one primes removed
\cite[Theorem~6.3 and formula~(6.4), p.~17]{Samuel1964}; its
factoriality corollary is Nagata's criterion
\cite[Corollary to Theorem~6.3$'$, p.~18]{Samuel1964}.

\begin{lemma}\label{lem:sie-node}
Let $F$ be a field of characteristic zero,
$\mathcal N=F[z_1,z_2,z_3,z_4]/(z_1z_2-z_3z_4)$,
$\mathfrak m=(z_1,z_2,z_3,z_4)$ and $P=(z_1,z_3)$. The ring
$\mathcal N\cong F[su,sv,tu,tv]$ is a normal domain (a quadric of rank
four), so its divisor classes are defined, and the class of
$P\mathcal N_{\mathfrak m}$ has infinite order in
$\operatorname{Cl}(\mathcal N_{\mathfrak m})$.
\end{lemma}
\begin{proof}
In the Segre presentation $z_1=su$, $z_3=sv$, $z_4=tu$, $z_2=tv$, the
valuation at $P$ is the exponent of $s$. A homogeneous element of
standard degree $d$ has bidegree $(d,d)$ in $(s,t)$ and $(u,v)$, so its
$s$-order is at most $d$. Hence the symbolic power $P^{(n)}$ has no
nonzero homogeneous element of degree less than $n$, and its degree-$n$
part contains the $n+1$ independent monomials $z_1^{n-i}z_3^i$,
$0\le i\le n$. Localization at $\mathfrak m$ only introduces
denominators with nonzero constant term, so it preserves initial
degree, and every element of $\mathfrak mP^{(n)}\mathcal N_{\mathfrak m}$
has initial degree at least $n+1$. So these monomials remain independent
modulo $\mathfrak mP^{(n)}\mathcal N_{\mathfrak m}$, and
$P^{(n)}\mathcal N_{\mathfrak m}$
needs at least $n+1$ generators; it is not principal for any $n\ge1$.
In a normal domain, $n[P]=0$ would make this divisorial symbolic power
principal. Hence $[P]$ has infinite order.
\end{proof}

\begin{lemma}\label{lem:sie-five}
For $m=5$, let $\eta$, the singular-stratum prime, be the prime of $S$
generated by the coordinates of $z$. Then $\operatorname{Cl}(S)\cong\mathbb Z/2$, and
$\operatorname{Cl}(S)\to\operatorname{Cl}(S_\eta)$ is injective.
\end{lemma}
\begin{proof}
Choose complex coordinates with $\rho=z_1z_2-z_3^2$ and
$q_W=w_1w_2+w_3^2+w_4^2+w_5^2$. Inverting $z_1$ and eliminating $z_2$
gives $S[z_1^{-1}]=\mathcal R[w_1,\ldots,w_5]/(w_1w_2+g)$ with
$\mathcal R=\mathbb C[z_1,z_1^{-1},z_3]$ and
$g=w_3^2+w_4^2+w_5^2+q_Z(z_1,z_3^2/z_1,z_3)$. Over
$\operatorname{Frac}(\mathcal R)$ the quadratic leading part of $g$ in
the three $w$ variables has rank three, whereas a product of affine
linear factors would have leading rank at most two; so $g$ is
irreducible, and it is primitive over the factorial ring $\mathcal R$. Thus $w_1$ is prime in
$S[z_1^{-1}]$. Inverting $w_1$ also eliminates $w_2$ and gives a Laurent
polynomial ring, so $S[z_1^{-1}]$ is factorial by Nagata's criterion.

The only height-one prime above $z_1$ is $P=(z_1,z_3)$: the relation
modulo $z_1$ is $z_3^2=0$, and the reduced quotient has a rank-five
$w$-quadratic part and is a domain. At $P$, $z_2$ is a unit and
$z_1=z_3^2/z_2$. Hence $\operatorname{div}(z_1)=2P$, and localization
shows that $\operatorname{Cl}(S)$ is generated by $[P]$ with $2[P]=0$.

At $\eta$, $w_2$ is invertible, and eliminating $w_1$ identifies
$S_\eta$ exactly with the vertex local ring of $z_1z_2=z_3^2$ over
$F=\mathbb C(w_2,w_3,w_4,w_5)$. The three $z$ variables are independent
in its cotangent space, where $(z_1,z_3)$ has a two-dimensional image,
so $(z_1,z_3)$ is not principal. Being a height-one prime of a normal
local domain, it is divisorial, so its class is nonzero locally. A cyclic group of
order dividing two whose generator has nonzero image maps injectively.
This proves both assertions.
\end{proof}

\begin{lemma}\label{lem:sie-four}
Suppose $m=4$ and $q_Z$ is not proportional to $\rho$. For the prime
$\eta$ of $S$ generated by the coordinates of $z$, the map
$\operatorname{Cl}(S)\to\operatorname{Cl}(S_\eta)$ is injective, and
$\operatorname{Cl}(S)\cong\mathbb Z$.
\end{lemma}
\begin{proof}
In complex coordinates with $\rho=z_1z_2-z_3z_4$ and
$q_W=w_1w_2+w_3w_4$, inverting $z_1$ gives
$S[z_1^{-1}]=\mathcal R[w_1,\ldots,w_4]/(w_1w_2+w_3w_4+\psi)$ with
$\mathcal R=\mathbb C[z_1,z_1^{-1},z_3,z_4]$ and
$\psi=q_Z(z_1,z_3z_4/z_1,z_3,z_4)$. Our hypothesis gives $\psi\ne0$:
otherwise $q_Z$
would vanish on the irreducible $\rho$-quadric and, being quadratic,
would be proportional to $\rho$. The polynomial $w_3w_4+\psi$ is
irreducible over $\operatorname{Frac}(\mathcal R)$ and primitive over
$\mathcal R$, so
$w_1$ is prime; inverting it produces a Laurent polynomial ring, and as
before $S[z_1^{-1}]$ is factorial.

The two height-one primes above $z_1$ are $P=(z_1,z_3)$ and
$P'=(z_1,z_4)$; their quotients are domains because the $w$-quadratic
has rank four. The equation $z_1z_2=z_3z_4$ gives $z_1$ valuation one at
each, so $\operatorname{div}(z_1)=P+P'$, and consequently
$\operatorname{Cl}(S)$ is cyclic, generated by $[P]$. At $\eta$, invert $w_2$ and eliminate
$w_1=-(w_3w_4+q_Z(z))/w_2$: the local ring is exactly
$\bigl(F[z_1,z_2,z_3,z_4]/(z_1z_2-z_3z_4)\bigr)_{(z_1,z_2,z_3,z_4)}$
with $F=\mathbb C(w_2,w_3,w_4)$. There $P$ maps to the plane prime of
Lemma~\ref{lem:sie-node}, of infinite order, so the map from the cyclic
global class group is injective, which proves the claim.
\end{proof}

When $q_Z$ is proportional to $\rho$, the relative spectrum has two
four-dimensional eigenspaces, and the two defining equations give a
product of two rank-four quadric cones.

\begin{lemma}\label{lem:sie-four-four}
Let $S=\mathbb C[w_1,\ldots,w_4,z_1,\ldots,z_4]/(w_1w_2-w_3w_4,\
z_1z_2-z_3z_4)$, $\eta_W=(w_1,\ldots,w_4)$ and $\eta_Z=(z_1,\ldots,z_4)$.
Then $\operatorname{Cl}(S)\cong\mathbb Z^2$, and
$\operatorname{Cl}(S)\to\operatorname{Cl}(S_{\eta_W})\oplus
\operatorname{Cl}(S_{\eta_Z})$ is injective.
\end{lemma}
\begin{proof}
Inverting $w_1$ and $z_1$ eliminates $w_2,z_2$ and gives a Laurent
polynomial ring. The removed height-one primes are $P_W=(w_1,w_3)$,
$P_W'=(w_1,w_4)$, $P_Z=(z_1,z_3)$ and $P_Z'=(z_1,z_4)$, and the
principal divisors of $w_1,z_1$ give $[P_W']=-[P_W]$ and
$[P_Z']=-[P_Z]$; so $[P_W],[P_Z]$ generate the class group. At $\eta_W$
the local ring is that of the cone $w_1w_2=w_3w_4$ at its vertex, over
the function field of the
$z$-quadric; the class of $P_W$ has infinite order by
Lemma~\ref{lem:sie-node}, while $P_Z$ becomes the unit ideal since
$z_1\notin\eta_W$. At $\eta_Z$ the roles reverse. So $n[P_W]+k[P_Z]$
vanishes in both local groups only if $n=k=0$, which proves injectivity
and excludes every relation between the two global generators.
\end{proof}

\begin{lemma}[Local splitting]\label{lem:sie-local-splitting}
Let $T$ be a normal local domain in which $2$ is invertible. A
unimodular symmetric bilinear form on a free $T$-module of rank two
which is hyperbolic over $\operatorname{Frac}(T)$ splits over $T$ into
two free isotropic lines.
\end{lemma}
\begin{proof}
There is a vector whose norm is a unit of $T$: otherwise all diagonal entries and, by
evaluation on sums of basis vectors, all matrix entries would lie in
the maximal ideal. Splitting it off gives $\operatorname{diag}(a,b)$
with units $a,b$. Generic hyperbolicity gives $r^2=-b/a$ in the
fraction field; $r$ is integral over $T$, hence in $T$ by normality, and
a unit. The isotropic vectors $(r,1),(-r,1)$ form a basis, since $2r$ is
a unit.
\end{proof}

\begin{proposition}\label{prop:sie-extraction}
In the setup of this subsection, suppose $G$ has rank two at the generic
singular-stratum prime in Lemma~\ref{lem:sie-five} or
Lemma~\ref{lem:sie-four}, or at \emph{both} primes in
Lemma~\ref{lem:sie-four-four}, as applicable. Then, in ambient real
coefficient coordinates, $G=qD_0+\rho D_1+uu^T-vv^T$ (balanced) or
$G=qD_0+\rho D_1+cb^T+bc^T$ (unbalanced), where $D_0,D_1$ are constant
real symmetric matrices, $u,v$ are real linear columns, $c$ is a nonzero constant real column, and $b$ is a
real quadratic column. No primitivity of $G$ is assumed: common
divisorial factors are allowed.
\end{proposition}
\begin{proof}
Over $\operatorname{Frac}(S)$ the hyperbolic binary pairing defines two
isotropic image lines of $G$. For each such line $L$ let
$\mathcal L=L\cap S^N\subset\operatorname{Frac}(S)^N$ be its saturated
closure, $N$ the matrix size. It is a rank-one reflexive module: its
height-one localizations are saturated line lattices, and normality
identifies their intersection with $\mathcal L$.

At each prime $\eta$ of Lemmas~\ref{lem:sie-five}--\ref{lem:sie-four-four} at which $G$ has
rank two by hypothesis, a unit two-minor and vanishing
three-minors of $G$ make its image a free rank-two direct summand, and
the induced symmetric pairing is unimodular: viewing $G$ as a symmetric
map from the dual free module, it is an isomorphism onto its image after
quotienting its kernel, and its inverse defines the pairing. By the
isometry $K_0^\perp/K_0\to\operatorname{Im}G$ induced by $B$
(Lemma~\ref{lem:cl-k}), this is the pairing whose generic isotropic
lines were used above. Lemma~\ref{lem:sie-local-splitting} makes each
line closure free at $\eta$. The injectivity in
Lemmas~\ref{lem:sie-five}--\ref{lem:sie-four-four} therefore makes each
global class zero; in the case of Lemma~\ref{lem:sie-four-four} this uses both primes
$\eta_W$ and $\eta_Z$.

A class-zero rank-one reflexive module is free, so both closures are
principal. As $S$ is normal, so is its conjugation-fixed subring
$S_\R=\R[w,z]/(q,\rho)$, and the pairing is hyperbolic over
$\operatorname{Frac}(S_\R)$; so Lemma~\ref{lem:cl-c} applies and gives,
modulo the defining ideal, the balanced form with real linear columns
$u,v$ or the unbalanced form with a nonzero constant real column $c$ and
a real quadratic column $b$. Real homogeneous elements lift to real ambient polynomials, and the degree-two part of
the ideal of $A$ is precisely $\operatorname{span}_{\R}\{q,\rho\}$, so
the remainders are $qD_0+\rho D_1$ with real symmetric $D_0,D_1$.
\end{proof}

\begin{remark}\label{rem:sie-assembly}
For a single multiplicity-four or multiplicity-five block the relevant
stratum is $z=0$, $q_W(w)=0$. For relative spectrum $(4,4)$ there are
two strata, one for each cone vertex; for the stratum $w=0$,
$q_Z(z)=0$, apply Proposition~\ref{prop:zs-vanishing} with $W$ and $Z$
exchanged, with $h=\lambda'q+\rho'$, where $\lambda'$ is the relative
eigenvalue on $Z$ and $\rho'=(\lambda-\lambda')q_W$ is nondegenerate on
$W$. If the Gram vanishes identically on a required
stratum, Proposition~\ref{prop:zs-vanishing} applies. Otherwise its
pointwise ranks zero or two give rank two at every required generic
point, and Proposition~\ref{prop:sie-extraction} applies. The balanced
and unbalanced alignment results,
Propositions~\ref{prop:balanced-spectral-applications}
and~\ref{prop:zs-unbalanced}, then give $\operatorname{Im}B(a)=E_X$ for
every real $a\ne0$ at this anchor, and Section~\ref{sec:assembly}
concludes (Lemmas~\ref{rem:m03-scope} and~\ref{lem:m03-closed-kernel}
on a real open set of anchors).
\end{remark}

\subsection{A fixed ten-dimensional image}\label{sec:ten-space}

Let $\nu=8$. As in Section~\ref{sec:m03-closed-kernels}, $M_e$ and $K_e$ are
orthonormal frames of $E_e=\operatorname{Im}\Jac_e$ and $\ker\Jac_e$ at
a regular real unit anchor $e$; the unit vector $g_e$ satisfies
$K_eg_e=e$.

\begin{lemma}[Fixed ten-dimensional image]\label{lem:m03-ten-space}
At a regular real anchor $e$, let $B(a)$ be the transpose pencil and
$G(a)=B(a)B(a)^T$, positive semidefinite of rank eight for real
$a\ne0$. Suppose that all images of $B(a)$ lie in a fixed real
subspace $T$ with $\dim T\le10$, that a possibly reducible projective
variety $A\subset\mathbb P^7_{\mathbb C}$ is
a reduced complete intersection $A=V(h,q_0)$
of independent real quadrics with $q_0$ positive definite, that $G$ has
generic rank two on each component of $A$, and that no nonzero real
linear form vanishes on any component. Then $\operatorname{Im}B(a)=E_e$
for every real $a\ne0$.
\end{lemma}

\begin{proof}
The radial column $B(a)g_e=-M_ea$ gives $E_e\subset T$, so the lower
projection $\Gamma(a)=K_e^TB(a)$ is skew with image in a fixed real
space $\mathcal W$, $\dim\mathcal W\le2$. If $\dim\mathcal W\le1$, then
skewness gives $\Gamma=0$, and rank eight gives the claim. Otherwise
$\Gamma(a)=\ell(a)J$ for a fixed rank-two skew $J$ and a real linear
form $\ell$; if $\ell=0$, rank eight gives the claim as before, so let
$\ell\ne0$. On $E_e\oplus\mathcal W$,
\[
 G(a)=\begin{bmatrix}
 A_0(a)&\ell(a)\Theta(a)\\
 \ell(a)\Theta(a)^T&\ell(a)^2D
 \end{bmatrix}
\]
with $D$ constant positive definite of size two and $\Theta$ linear (the
degrees follow from the linearity of $B$ and $\Gamma=\ell J$). By
the component hypothesis $\ell\ne0$ generically on each component of
$A$, where the lower block has rank two; rank two of $G$ makes the
Schur complement $\Psi=A_0-\Theta D^{-1}\Theta^T$ vanish there. The
degree-two ideal of the reduced complete intersection is spanned by
$h,q_0$, so $\Psi=h\Psi_0+q_0\Psi_1$ with constant real symmetric
$\Psi_0,\Psi_1$.

At real points with $\ell\ne0$ the Schur complement is positive
semidefinite of rank six; by continuity $\Psi\succeq0$ of rank at most
six everywhere. At real nonzero points of $\ker\ell$ the image of $B$
lies in $E_e$, so $A_0$ is positive definite and, as
$\Theta D^{-1}\Theta^T$ has rank at most two, $\Psi$ has rank at least
six. Thus $\Psi$ has rank six at every real $a\ne0$. Normalize
$q_0=1$: the range of $h$ is a nontrivial closed interval, on which
$t\Psi_0+\Psi_1\succeq0$ has rank six, so by Lemma~\ref{lem:cl-a} all
$\Psi(a)$ have one image $\mathcal F\subset E_e$ of dimension six.

On the seven-dimensional real space $\ker\ell$, compressing
$A_0=\Psi+\Theta D^{-1}\Theta^T$ to the two-dimensional space
$\mathcal F^\perp\cap E_e$ gives $\Theta_2(a)D^{-1}\Theta_2(a)^T$,
positive definite for every nonzero $a\in\ker\ell$. So the real
$2\times2$ matrix $\Theta_2(a)$ is invertible there; but $\Theta_2$ is
linear from a seven-dimensional space to a four-dimensional matrix space
and has a nonzero kernel. So $\dim\mathcal W=2$ is impossible; hence
$\Gamma=0$, and rank eight proves the
claim.
\end{proof}

The lemma is applied in Proposition~\ref{prop:m6-constant-column}, with
$A$ the union of the two conjugate residue images of
Appendix~\ref{sec:m6-preliminary}.

\subsection{The conjugate five-dimensional images: first reductions}
\label{sec:m6-preliminary}

We work in Setting~(T) of Appendix~\ref{sec:common-lemmas}, with the
transpose pencil $B(a)$ at a regular anchor with $\nu=8$ and $G=BB^T$.
Proposition~\ref{prop:db-positive-model} gives real coordinates
$a=(x,z)\in W\oplus Z$, $\dim W=6$, $\dim Z=2$, with
\begin{equation}\label{eq:m6-positive-model}
 q(x,z)=|x|^2+|z|^2,\qquad h(x,z)=\lambda q(x,z)+\rho(z),
\end{equation}
where the definite binary form $\rho$ is a nonzero real multiple of
$\ell\overline\ell$ for the complex linear form $\ell$ of
Proposition~\ref{prop:db-single}(2). Over $\mathbb C$ the two null lines
of $\rho$ give distinct conjugate components $A_+=V(h,\ell)$,
$A_-=V(h,\overline\ell)$, and $A_+\cup A_-=V(h,q)=V(q,\rho)$ is a reduced
complete intersection with ideal $(q,\rho)=(h,q)$: $(q,\ell)$ and
$(q,\overline\ell)$ are prime, and in the factorial ring
$\mathbb C[a]/(q)$ \cite[Theorem~8.2, p.~26]{Samuel1964} the
nonassociate primes $\ell,\overline\ell$ satisfy
$(\ell)\cap(\overline\ell)=(\ell\overline\ell)$. By
Proposition~\ref{prop:db-single}, Remark~\ref{rem:db-scope} and
Lemmas~\ref{lem:si-incidence}, \ref{lem:si-saturated-fibres}
and~\ref{lem:cp-complex-ranks} in type $(\alpha,s)=(5,5)$, each
component spans its nonreal hyperplane and is a quadric of rank six or
seven, and the Gram has rank at most two at every point of the union,
generically two on each component; by Lemma~\ref{lem:cp-complex-ranks} its rank is even
at every point. On complex vectors $|\cdot|^2$ denotes the
complex-bilinear extension of the real form. Set
$\Sigma=A_+\cap A_-=\{z=0,\ |x|^2=0\}$.

\begin{proposition}\label{prop:m6-zero-intersection}
If $G$ vanishes identically on $\Sigma$, then
$\operatorname{Im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:cl-g} applies with $\dim W=6$: its hypothesis~(i) is our
assumption, and~(ii) holds because the Gram has rank at most two at
every point of $V(q,\rho)=A_+\cup A_-$. As $\dim Z=2$ and $\rho$ is
definite, hence nondegenerate, part~(3) of that lemma gives the claim.
\end{proof}

\begin{proposition}\label{prop:m6-constant-column}
Suppose that on $A_+$ one has $G=ub^T+bu^T$, where $u=u_1+iu_2$, with
$u_1,u_2\in V$, is a fixed nonzero complex vector and $b$ is a
homogeneous quadratic vector in the component coordinate ring. Then
$\operatorname{Im}B(a)=E$ for every nonzero real $a$.
\end{proposition}
\begin{proof}
Let $\mathcal F=\Span_{\R}\{u_1,u_2\}$, so
$\dim\mathcal F\le2$, and let $\mathcal P$ be real orthogonal projection to
$\mathcal F^\perp$. Then $\mathcal PG\mathcal P$ vanishes on $A_+$, and by reality
on $A_-$. As the reduced union has degree-two ideal $\Span\{h,q\}$,
$\mathcal PG\mathcal P=hD_0+qD_1$ with constant real symmetric $D_0,D_1$; it is
positive semidefinite of rank at most eight at every real point. On
$q=1$ the Rayleigh range of $h$ is a nontrivial interval
$[t_0,t_1]$, and every $D_1+tD_0$ with $t\in[t_0,t_1]$ is
positive semidefinite, so by Lemma~\ref{lem:cl-a} all of them with
interior $t$ have one image $V_0$, of dimension at most eight. On the
nonempty real open set of interior Rayleigh values,
$(\mathcal PB)(\mathcal PB)^T$ has image $V_0$, so the projection of the
linear pencil $\mathcal PB$ to $V_0^\perp$ vanishes there, hence identically. Thus
all images of $B$ lie in the fixed real space $\mathcal F+V_0$ of dimension at
most ten, and Lemma~\ref{lem:m03-ten-space} applies to the reduced
union. For its component hypothesis, a nonzero real linear form
vanishing on $A_+$ would vanish on its span $\ker\ell$, hence would be a
complex multiple of $\ell$ and, being real, also of $\overline\ell$,
which is impossible as $\ell,\overline\ell$ are independent; likewise for $A_-$.
\end{proof}

By Lemma~\ref{lem:cl-k}, applied to $A_+$, the rank-two symmetric
pairing induced by $G$ on its image is hyperbolic over the function
field of $A_+$.

\begin{proposition}\label{prop:m6-linear-extraction}
If $\operatorname{Im}B(a)\ne E$ for some nonzero real $a$, then
$G=pr^T+rp^T$ on $A_+$ with complex homogeneous
linear columns $p,r$; on $A_-$ the factorization is their conjugate.
\end{proposition}
\begin{proof}
The ring $S_+=\mathbb C[a_1,\ldots,a_8]/(h,\ell)$ is a UFD by
Klein--Nagata \cite[Theorem~8.2, p.~26]{Samuel1964}, as the restricted
quadric has rank six or seven (with a polynomial extension if there is a
radical variable). So the saturated rank-one reflexive modules of the
two isotropic lines of the generic rank-two pairing are principal over
the UFD, and Lemma~\ref{lem:cl-c} applies: $G=t(pr^T+rp^T)$ on $A_+$
with homogeneous $t\in S_+$ and homogeneous columns $p,r$ of nonnegative
degrees, and $\deg t+\deg p+\deg r=2$. If a column has degree zero,
absorb $t$ and the other column into the quadratic vector of
Proposition~\ref{prop:m6-constant-column}; that proposition then gives
$\operatorname{Im}B(a)=E$ for every nonzero real $a$, contrary to the
hypothesis. Otherwise both columns are
linear and $t$ is a nonzero complex constant, which we absorb into one
column.
\end{proof}

\subsection{Gluing the conjugate residue components}
\label{sec:conjugate-gluing}

We keep Setting~(T) of Appendix~\ref{sec:common-lemmas} and the notation
of Appendix~\ref{sec:m6-preliminary}; the radial isomorphism $L$ need
not be an isometry.

\begin{lemma}\label{lem:cg-two-losses}
Let $W\subset\R^8$ have dimension six, and let $q_W$ be positive
definite on $W$. There do not exist constant real symmetric operators
$D,D'$ on $V$ and a nonzero real quadratic form $s$ on $W$ such that
\begin{equation}\label{eq:cg-two-forms}
 G(x)=q_W(x)D+s(x)D'\quad(x\in W),
\end{equation}
where $\rank s\le2$ and $D'$ has rank two and signature $(1,1)$.
\end{lemma}
\begin{proof}
As $s,q_W$ are independent, the range of $s$ on the ellipsoid $q_W=1$ is
a nondegenerate closed interval, and every $D+tD'$ on it is positive
semidefinite of rank eight. By Lemma~\ref{lem:cl-a}, equality of the
ranks gives these matrices a common kernel, endpoints included, so
$B(x)$ has a fixed image $\mathcal F$ of dimension eight for every real
$x\in W\setminus0$, and Lemma~\ref{lem:cl-b}(1) gives $\mathcal F=E$.

By independence of $q_W,s$, the operators $D,D'$ are supported on $E$.
The radical of $s$ has dimension at least four, and at a nonzero vector
in it \eqref{eq:cg-two-forms} shows that $D|_E$ is positive definite. So
the two nonzero eigenvalues of $D^{-1/2}D'D^{-1/2}|_E$ are
$\alpha>0>\beta$, and determinants on $E$ give
\[
 \det(G(x)|_E)=\det(D|_E)\,q_W(x)^6
   \bigl(q_W(x)+\alpha s(x)\bigr)\bigl(q_W(x)+\beta s(x)\bigr).
\]
The last two factors are positive on the radical of $s$, and neither
vanishes on the connected set $W\setminus0$, because their product is
positive there; so they are positive definite, irreducible real
quadratics of rank six. Independence of $q_W,s$ and $\alpha\ne\beta$
make the three quadratic factors pairwise nonassociate, so the last two
occur to odd multiplicity. But in orthonormal coordinates on $E$ the
matrix $B(x)$ is square and $\det(G(x)|_E)=(\det B(x))^2$, contradicting
unique factorization in the real polynomial ring on $W$.
\end{proof}

Keep the coordinates $a=(x,z)\in W\oplus Z$, the forms $q,\rho,\ell$ and
the sets $A_\pm,\Sigma$ of Appendix~\ref{sec:m6-preliminary}, and put
$q_W(x)=|x|^2$, $U_+=\ker\ell$, $U_-=\ker\bar\ell$. As $\rho$ vanishes on
$U_\pm$, $A_\pm=V(q)\cap\mathbb P(U_\pm)$, and
$\Sigma=V(q_W)\subset\mathbb P(W_{\mathbb C})$. These quadrics have rank
at least six, so their homogeneous coordinate rings are factorial
\cite[Theorem~8.2, p.~26]{Samuel1964}, also with the additional
transverse variable on either component.

\begin{proposition}\label{prop:cg-real-gluing}
Assume that on $A_+$ there are complex linear columns $p,r$ with
$G=pr^T+rp^T$, that $G$ has generic rank two on $\Sigma$, and that its
induced binary pairing there is hyperbolic over $\R(\Sigma)$. Then there
exist real linear columns $\hat p,\hat r$ on $\R^8$ and constant real
symmetric operators $D_0,D_1$ such that
\begin{equation}\label{eq:cg-glued}
 G=qD_0+\rho D_1+\hat p\hat r^T+\hat r\hat p^T.
\end{equation}
\end{proposition}
\begin{proof}
Write $p_0=p|_W$, $r_0=r|_W$. As $G$ has rank two on $\Sigma$, they are
nonzero and independent over $\mathbb C(\Sigma)$ and span the two
isotropic lines of the induced binary pairing; hyperbolicity over
$\R(\Sigma)$ makes each line invariant under conjugation.

Let $S_0=\mathbb C[W]/(q_W)$, and suppose first that $p_0$ is primitive
over this factorial ring. Its conjugate is primitive and spans the same
fraction-field line; the proportionality factor and its inverse have
nonnegative valuation at every height-one prime, so the factor is a unit
of $S_0$, hence a nonzero constant, of modulus one by conjugating twice.
Rescale $p$ by a constant and $r$ inversely so that $p_0$ is real.
Reality of $G$ on $\Sigma$ gives
$p_0(r_0-\bar r_0)^T+(r_0-\bar r_0)p_0^T=0$, and $v\mapsto p_0v^T+vp_0^T$
is injective (a nonzero coordinate of $p_0$, its diagonal entry and its
row force $v=0$, as in the proof of Lemma~\ref{lem:cl-c}); so $r_0=\bar r_0$ in $S_0$. As the ideal $(q_W)$
has no degree-one part, both restrictions are real linear columns on
$W$. The argument is symmetric if $r_0$ is primitive.

If neither restriction is primitive, homogeneity gives $p_0=fc$ and
$r_0=gd$ with nonzero complex linear forms $f,g$ and independent
constant vectors $c,d$, which conjugation invariance of each constant
line lets us take real by rescaling $f,g$. Then $D'=cd^T+dc^T$ is real
symmetric of rank two and signature $(1,1)$. Reality of $G$ on $\Sigma$
implies $fg-\overline{fg}\in\mathbb Cq_W$; the left side has rank at
most four and $q_W$ has rank six, so $s=fg$ is a real polynomial,
nonzero and of rank at most two. Lifting the quadratic identity on
$\Sigma$ gives $G(x,0)=q_W(x)D+s(x)D'$ with $D$ constant real symmetric,
contrary to Lemma~\ref{lem:cg-two-losses}. So at least one restriction
is primitive, and both are real.

Choose a nonzero $\zeta\in U_+\cap Z_{\mathbb C}$. As $\zeta,\bar\zeta$
are independent and the prescriptions commute with conjugation, there is
a unique real linear column $\hat p$ with $\hat p|_W=p_0$,
$\hat p(\zeta)=p(\zeta)$ and $\hat p(\bar\zeta)=\overline{p(\zeta)}$;
define $\hat r$ similarly. These restrict
to $p,r$ on $U_+$ and to their conjugates on $U_-$, so $G-\hat p\hat r^T-\hat r\hat p^T$
vanishes on both component quadrics. In the factorial ring
$\mathbb C[a]/(q)$ the distinct primes $\ell,\bar\ell$ satisfy
$(\ell)\cap(\bar\ell)=(\ell\bar\ell)$, so the reduced union has
quadratic ideal $\operatorname{span}_{\mathbb C}\{q,\rho\}$, and reality
and symmetry give \eqref{eq:cg-glued} with real symmetric coefficients.
\end{proof}

For the transpose pencil the first hypothesis is
Proposition~\ref{prop:m6-linear-extraction}, and the last two hold
unless $G$ vanishes identically on $\Sigma$. By
Lemma~\ref{lem:cp-complex-ranks}, $\rank G=2\rank B-8$ is even and at
most two at every point of $\Sigma\subset A_+$. As $\Sigma$ is
irreducible, either $G$ vanishes identically on $\Sigma$, the case of
Proposition~\ref{prop:m6-zero-intersection}, or $G$ has generic rank two
on $\Sigma$. In the latter case Lemma~\ref{lem:cl-k}, applied to the
real-defined quadric $\Sigma$, makes the induced binary pairing
hyperbolic over $\R(\Sigma)$.

Finally, $u=(\hat p+\hat r)/\sqrt2$ and $v=(\hat p-\hat r)/\sqrt2$ turn the last term of
\eqref{eq:cg-glued} into $uu^T-vv^T$. As
$\operatorname{span}\{q,\rho\}=\operatorname{span}\{q,h\}$, this is the
real balanced form required by Proposition~\ref{prop:balanced-alignment},
whose Setting~(T) survives the real change of coefficient coordinates to
$(x,z)$ (Appendix~\ref{sec:common-lemmas}). The sixfold relative
eigenvalue is extreme in this conjugate configuration, so
Proposition~\ref{prop:balanced-spectral-applications} supplies
$\lambda_2<\lambda_7$, and Proposition~\ref{prop:balanced-alignment}
gives $\operatorname{Im}B(a)=E$ for every nonzero real $a$.

\end{appendices}

\section*{Acknowledgments}\addcontentsline{toc}{section}{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\urlstyle{same}
\bibitem{And2022}
V.~Andreji\'c, \emph{The proportionality principle for Osserman manifolds},
J. Geom. Phys. \textbf{176} (2022), 104516.
\href{https://doi.org/10.1016/j.geomphys.2022.104516}{doi:10.1016/j.geomphys.2022.104516}.

\bibitem{AndTwoRoot}
V.~Andreji\'c, \emph{Two-root Riemannian manifolds},
Mediterr. J. Math. \textbf{20} (2023), article 100.
\href{https://doi.org/10.1007/s00009-023-02340-2}{doi:10.1007/s00009-023-02340-2};
\href{https://arxiv.org/abs/2009.12834}{arXiv:2009.12834v4}.

\bibitem{AL2023}
V.~Andreji\'c and K.~Luki\'c, \emph{On the existence of a curvature
tensor for given Jacobi operators}, Filomat \textbf{37}:25 (2023),
8465--8471.
\href{https://doi.org/10.2298/FIL2325465A}{doi:10.2298/FIL2325465A}.

\bibitem{BCR1998}
J.~Bochnak, M.~Coste and M.-F.~Roy, \emph{Real Algebraic Geometry},
Ergeb. Math. Grenzgeb. (3) \textbf{36}, Springer, Berlin, 1998.
\href{https://doi.org/10.1007/978-3-662-03718-8}{doi:10.1007/978-3-662-03718-8}.

\bibitem{BochnakKucharz}
J.~Bochnak and W.~Kucharz, \emph{On homology classes represented by
real algebraic varieties}, Banach Center Publ. \textbf{44} (1998), 21--35.
\url{https://eudml.org/doc/208886}.

\bibitem{BG}
R.~B. Brown and A.~Gray, \emph{Riemannian manifolds with holonomy
group $\operatorname{Spin}(9)$}, in \emph{Differential Geometry
(in Honor of Kentaro Yano)}, Kinokuniya, Tokyo, 1972, 41--59.

\bibitem{Calabi1964}
E.~Calabi, \emph{Linear systems of real quadratic forms}, Proc. Amer.
Math. Soc. \textbf{15} (1964), 844--846.
\href{https://doi.org/10.1090/S0002-9939-1964-0166203-7}{doi:10.1090/S0002-9939-1964-0166203-7}.

\bibitem{Chi1988}
Q.-S. Chi, \emph{A curvature characterization of certain locally
rank-one symmetric spaces}, J. Differential Geom. \textbf{28} (1988),
187--202.
\href{https://doi.org/10.4310/jdg/1214442277}{doi:10.4310/jdg/1214442277}.

\bibitem{Chi}
Q.-S. Chi, \emph{Isoparametric hypersurfaces with four principal
curvatures, IV}, J. Differential Geom. \textbf{115} (2020), 225--301.
\href{https://doi.org/10.4310/JDG/1589853626}{doi:10.4310/JDG/1589853626};
\href{https://arxiv.org/abs/1605.00976}{arXiv:1605.00976}.


\bibitem{EGHP2004}
D.~Eisenbud, M.~Green, K.~Hulek and S.~Popescu,
\emph{Small schemes and varieties of minimal degree},
Amer. J. Math. \textbf{128} (2006), 1363--1389.
\href{https://doi.org/10.1353/ajm.2006.0043}{doi:10.1353/ajm.2006.0043};
page numbers refer to \href{https://arxiv.org/abs/math/0404517}{arXiv:math/0404517}.

\bibitem{FKM}
D.~Ferus, H.~Karcher and H.-F. M\"unzner,
\emph{Cliffordalgebren und neue isoparametrische Hyperfl\"achen},
Math. Z. \textbf{177} (1981), 479--502.
\href{https://doi.org/10.1007/BF01219082}{doi:10.1007/BF01219082}.
English translation by T.~E. Cecil, \emph{Clifford algebras and new
isoparametric hypersurfaces},
\href{https://arxiv.org/abs/1112.2780}{arXiv:1112.2780}.

\bibitem{Finsler1937}
P.~Finsler, \emph{\"Uber das Vorkommen definiter und semidefiniter
Formen in Scharen quadratischer Formen}, Comment. Math. Helv. \textbf{9}
(1937), 188--192.
\href{https://doi.org/10.1007/BF01258188}{doi:10.1007/BF01258188}.

\bibitem{GKV2002}
E.~Garc\'ia-R\'io, D.~N. Kupeli and R.~V\'azquez-Lorenzo,
\emph{Osserman Manifolds in Semi-Riemannian Geometry}, Lecture Notes
in Math. \textbf{1777}, Springer, Berlin, 2002.
\href{https://doi.org/10.1007/b83213}{doi:10.1007/b83213}.

\bibitem{Gilkey1994}
P.~B. Gilkey, \emph{Manifolds whose curvature operator has constant eigenvalues at the basepoint},
J. Geom. Anal. \textbf{4} (1994), no.~2, 155--158.
\href{https://doi.org/10.1007/BF02921544}{doi:10.1007/BF02921544}.

\bibitem{Gilkey2001}
P.~B. Gilkey, \emph{Geometric Properties of Natural Operators Defined
by the Riemann Curvature Tensor}, World Scientific, River Edge, NJ,
2001.

\bibitem{GSV1995}
P.~Gilkey, A.~Swann and L.~Vanhecke, \emph{Isoparametric geodesic spheres and a conjecture of
Osserman concerning the Jacobi operator}, Quart. J. Math. Oxford Ser.~(2) \textbf{46} (1995), no.~3, 299--320.
\href{https://doi.org/10.1093/qmath/46.3.299}{doi:10.1093/qmath/46.3.299}.

\bibitem{Gexp}
D.~Goel, \emph{The Osserman (1990) conjecture is fully resolved, and other miscellanea}, expanded
version, 2026.
\href{https://hexagonmath.org/2611.00546}{Hexagon 2611.00546};
\href{https://doi.org/10.5281/zenodo.23603278}{doi:10.5281/zenodo.23603278}.

\bibitem{EGAIV3}
A.~Grothendieck, \emph{\'El\'ements de g\'eom\'etrie alg\'ebrique. IV. \'Etude
locale des sch\'emas et des morphismes de sch\'emas, troisi\`eme partie},
Publ. Math. IH\'ES \textbf{28} (1966), 5--255.
\href{https://doi.org/10.1007/BF02684343}{doi:10.1007/BF02684343}.

\bibitem{Kryszewski}
W.~Kryszewski, \emph{Remarks to the Vietoris theorem},
Topol. Methods Nonlinear Anal. \textbf{8} (1996), 383--405.
\href{https://doi.org/10.12775/TMNA.1996.041}{doi:10.12775/TMNA.1996.041}.

\bibitem{MartinezLegaz2005}
J.~E.~Mart\'inez-Legaz, \emph{On Brickman's theorem},
J. Convex Anal. \textbf{12} (2005), 139--143.
\url{https://www.heldermann-verlag.de/jca/jca12/jca0474_b.pdf}.

\bibitem{Munzner}
H.-F. M\"unzner, \emph{Isoparametrische Hyperfl\"achen in Sph\"aren. I},
Math. Ann. \textbf{251} (1980), 57--71.
\href{https://doi.org/10.1007/BF01420281}{doi:10.1007/BF01420281}.

\bibitem{Nik2004}
Y.~Nikolayevsky, \emph{Osserman manifolds of dimension 8},
Manuscripta Math. \textbf{115} (2004), 31--53.
\href{https://doi.org/10.1007/s00229-004-0480-y}{doi:10.1007/s00229-004-0480-y};
\href{https://arxiv.org/abs/math/0310387}{arXiv:math/0310387}.

\bibitem{Nik2005}
Y.~Nikolayevsky, \emph{Osserman conjecture in dimension $n\ne8,16$},
Math. Ann. \textbf{331} (2005), 505--522.
\href{https://doi.org/10.1007/s00208-004-0580-8}{doi:10.1007/s00208-004-0580-8};
\href{https://arxiv.org/abs/math/0204258v2}{arXiv:math/0204258v2}; page numbers cited
from the arXiv version refer to v2.

\bibitem{Nik2006}
Y.~Nikolayevsky, \emph{On Osserman manifolds of dimension 16},
in \emph{Contemporary Geometry and Related Topics} (N.~Bokan et al.,
eds.), Proceedings of the Conference, Belgrade, June 26--July 2, 2005,
Faculty of Mathematics, University of Belgrade, 2006, 379--398.
\url{https://www.maths.tcd.ie/EMIS/proceedings/CGRT2005/Articles/cgrt24.pdf}.

\bibitem{Nik2010}
Y.~Nikolayevsky, \emph{Conformally Osserman manifolds},
Pacific J. Math. \textbf{245} (2010), 315--358.
\href{https://doi.org/10.2140/pjm.2010.245.315}{doi:10.2140/pjm.2010.245.315};
\href{https://arxiv.org/abs/0810.5621}{arXiv:0810.5621}.

\bibitem{Nik2012}
Y.~Nikolayevsky, \emph{Conformally Osserman manifolds of dimension 16
and a Weyl--Schouten theorem for rank-one symmetric spaces},
Ann. Mat. Pura Appl. \textbf{191} (2012), 677--709
(published online 2011).
\href{https://doi.org/10.1007/s10231-011-0201-6}{doi:10.1007/s10231-011-0201-6}.
Preprint: \emph{Osserman manifolds and the Weyl--Schouten theorem for
rank-one symmetric spaces},
\href{https://arxiv.org/abs/0910.1645v1}{arXiv:0910.1645v1}.

\bibitem{NR2013}
Y.~Nikolayevsky and Z.~Raki\'c, \emph{A note on Raki\'c duality
principle for Osserman manifolds},
Publ. Inst. Math. (Beograd) (N.S.) \textbf{94}(108) (2013), 43--45.
\href{https://doi.org/10.2298/PIM1308043N}{doi:10.2298/PIM1308043N};
\href{https://arxiv.org/abs/1204.1600}{arXiv:1204.1600}.

\bibitem{Oss1990}
R.~Osserman, \emph{Curvature in the eighties}, Amer. Math. Monthly
\textbf{97} (1990), 731--756.
\href{https://doi.org/10.1080/00029890.1990.11995659}{doi:10.1080/00029890.1990.11995659}.

\bibitem{Samuel1964}
P.~Samuel, \emph{Lectures on Unique Factorization Domains},
Tata Institute of Fundamental Research, Bombay, 1964.
\url{https://mathweb.tifr.res.in/Documents/Publications/Lectures/tifr30.pdf}.

\bibitem{Shapiro}
D.~B. Shapiro, \emph{Compositions of Quadratic Forms},
de Gruyter Expositions in Mathematics \textbf{33},
Walter de Gruyter, Berlin--New York, 2000.

\bibitem{Wood}
R.~Wood, \emph{Polynomial maps from spheres to spheres},
Invent. Math. \textbf{5} (1968), 163--168.
\href{https://doi.org/10.1007/BF01425547}{doi:10.1007/BF01425547}.

\end{thebibliography}
\end{document}